\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[hmargin=1in,vmargin=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{xurl}
\usepackage{bookmark}
\hypersetup{pdftitle={The backbone exponent of planar random-cluster models},pdfauthor={Yan Ru Pei},pdfkeywords={backbone exponent, random-cluster model, monochromatic arm exponents, conformal loop ensemble, FK percolation, critical exponents, bond percolation}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{inp}[lemma]{Input}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\hC}{\widehat{\mathbb{C}}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\Hb}{\mathbb{H}}
\newcommand{\Pp}{\mathbb{P}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\1}{\mathbf 1}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\Fill}{\operatorname{fill}}
\newcommand{\inter}{\operatorname{int}}
\newcommand{\ext}{\operatorname{ext}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\wind}{\operatorname{wind}}
\newcommand{\CR}{\operatorname{CR}}
\newcommand{\CLE}{\mathrm{CLE}}

\newcommand{\ff}[1]{\overline{\overline{#1}}}
\newcommand{\Elat}{E^{\mathrm{lat}}}
\newcommand{\Erel}{E^{\mathrm{rel}}}
\newcommand{\Ebox}{E^{\square}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\Lam}{\Lambda}
\newcommand{\pc}{p_c}
\newcommand{\up}{\mathrm{up}}
\newcommand{\low}{\mathrm{low}}
\newcommand{\DMT}{\mathrm{DMT}}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\title{The backbone exponent of planar random-cluster models}
\author{Yan Ru Pei\\[-1pt]{\small Independent researcher}}
\date{December 4, 2026. DOI: \href{https://doi.org/10.5281/zenodo.24840545}{10.5281/zenodo.24840545}} 

\begin{document}
\maketitle

\begin{abstract}
The backbone exponent measures how unlikely a point is to be joined to distance $R$ by two disjoint paths of its critical cluster. Nolin, Qian, Sun and Zhuang computed it for site percolation on the triangular lattice, where it equals the SLE$_6$ bubble exponent $0.3566668367\ldots$, and expected their argument to extend to random-cluster models with cluster weight $q\in[1,4)$. We carry out this extension for the critical random-cluster model on $\Z^2$, conditionally on one input: convergence of its plane loop collection to nested whole-plane CLE$_\kappa$, Theorem~1.1(ii) of an AI-produced, unrefereed manuscript of the OpenAI Math Release, used as stated without checking its proof. Under this input, for every $q\in[1,4)$ the probability $\pi(r,R)$ of two edge-disjoint open paths from the box of radius $r$ to distance $R$ is $(r/R)^{\xi(\kappa)+o(1)}$ as $R/r\to\infty$, uniformly in $r\ge1$, where $\kappa=\kappa(q)$ and $\xi(\kappa)$ is their bubble exponent. The same holds for dual arms and for arms from a vertex. The values are $0.3566668367\ldots$ for bond percolation on $\Z^2$, $0.2678678166\ldots$ for FK-Ising clusters and $0.2059232891\ldots$ for FK clusters of the three-state Potts model. The proof replaces their box with monochromatic boundary conditions by a random reference loop whose interior has an exact wired or free law, and the outer boundary of a continuum loop by the frontier of a lattice loop, obtained by closing its bridges. Edge-disjoint six-arm bounds and a comparison of lattice and continuum shields transfer the continuum exponent to the lattice.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The question}

A point lies on the \emph{backbone} of a critical cluster, seen at scale $R$, if it is joined to distance $R$ by two disjoint paths of its cluster. The probability of this event is expected to decay like $R^{-\xi}$, and $\xi$ is called the backbone, or monochromatic two-arm, exponent. Nolin, Qian, Sun and Zhuang \cite{nqs-2023} proved that for critical site percolation on the triangular lattice the exponent is $\xi(6)=0.3566668367\ldots$, a root of an elementary transcendental equation. Their proof has two parts. A continuum computation, through the SLE$_\kappa$ bubble measure, defines an exponent $\xi(\kappa)$ for every $\kappa\in(4,8)$ and computes the decay of the probability that the outer boundary of the outermost CLE$_\kappa$ loop around a point comes close to it \cite[Proposition~2.5]{nqs-2023}. A lattice argument \cite[Section~2.2]{nqs-2023} transfers the value at $\kappa=6$ to the lattice. In their Remark~2.2 they expect ``similar reasonings to be applicable for all $q\in[1,4)$, as long as the convergence of the discrete process to CLE$_\kappa$ is known rigorously''. This paper carries out that extension for the bond random-cluster model on $\Z^2$.

\subsection{Setting}

Fix $q\in[1,4)$ and put
\begin{equation}\label{eq:parameters}
 \pc=\pc(q)=\frac{\sqrt q}{1+\sqrt q},\qquad
 \kappa=\kappa(q)=\frac{4\pi}{\arccos(-\sqrt q/2)}\in(4,6].
\end{equation}
Let $\phi$ be the critical random-cluster measure on $\Z^2$ with cluster weight $q$ and edge weight $\pc$. It is the unique infinite-volume measure at $\pc$, and all its primal and dual clusters are finite \cite{dst-2017}, \cite[p.~5]{duminil-copin-manolescu-2022}. For $q=1$ it is bond percolation with parameter $1/2$. For real $r\ge0$ write $\Lam_r=[-r,r]^2\cap\Z^2$; for $r<1$ this is $\{0\}$. For real $0\le r<R$ let
\begin{equation}\label{eq:pi}
 \pi(r,R)=\phi\bigl[\text{there are two edge-disjoint open paths from }\Lam_r\text{ to }\Z^2\setminus\Lam_R\bigr].
\end{equation}
No order, non-crossing or vertex-disjointness condition is imposed. The dual version $\pi_{00}(r,R)$ asks for two edge-disjoint dual-open paths from $\Lam^*_r=(\Z^2)^*\cap[-r,r]^2$ to $(\Z^2)^*\setminus\Lam^*_R$, where $(\Z^2)^*=\Z^2+(\frac12,\frac12)$.

\paragraph{The exponent.} For $\kappa\in(4,8)$, Nolin, Qian, Sun and Zhuang define $\xi(\kappa)$ as the unique number in $(0,1-2/\kappa)$ such that $\nu_\kappa[|\psi'(i)|^{-\xi(\kappa)}-1]=1$, where $\nu_\kappa$ is the measure on SLE$_\kappa$ bubbles in the upper half-plane and $\psi$ the associated conformal map \cite[(1.6) and Theorems~1.3--1.4]{nqs-2023}. They also characterize it by an elementary equation \cite[Theorem~1.5]{nqs-2023}: the equation
\begin{equation}\label{eq:xi-equation}
 \sin\Bigl(\frac{8\pi}{\kappa}\Bigr)\sqrt{\frac{\kappa x}{2}+\Bigl(1-\frac\kappa4\Bigr)^2}
 -\sin\Bigl(\frac{8\pi}{\kappa}\sqrt{\frac{\kappa x}{2}+\Bigl(1-\frac\kappa4\Bigr)^2}\Bigr)=0
\end{equation}
has at most two solutions in $(0,1-2/\kappa)$, namely $1-\kappa/8$ and $\xi(\kappa)$, and these coincide exactly at the point $\kappa_0\in(4,8)$ with $\tan(8\pi/\kappa_0)=8\pi/\kappa_0$.

\paragraph{The input.} Our only unproved input is the plane loop convergence of the OpenAI Math Release manuscripts of family~223 \cite{openai-2026-223a,openai-2026-223f}. Let $\Gamma_\delta$ be the collection of all interface loops of the critical random-cluster configuration on $\delta\Z^2$ (Section~\ref{ssec:loops}), under $\phi$. Loops are unrooted, unoriented continuous maps of the circle into the Riemann sphere $\hC$; their distance is the infimum of the uniform spherical distance over reparametrizations and reversal. For two collections, an \emph{$\epsilon$-matching} is a partial bijection that covers all loops of spherical diameter greater than $\epsilon$ in both collections and has matched-loop distance at most $\epsilon$; collections converge if such matchings exist with $\epsilon\downarrow0$ \cite[§1.2, p.~5]{openai-2026-223a}.

\begin{inp}[{\cite[Theorem~1.1(ii)]{openai-2026-223a}, \cite[Theorem~1.1(ii)]{openai-2026-223f}}]\label{inp:D1}
For every fixed $q\in[1,4)$, under the free infinite-volume law, which is $\phi$, the collection $\Gamma_\delta$ converges in law as $\delta\downarrow0$ to the nested whole-plane CLE$_{\kappa(q)}$, in the spherical collection topology just described, along every mesh sequence.
\end{inp}

Theorem~1.1 of \cite{openai-2026-223a} is stated for $1\le q<4$, and the identical statement in \cite{openai-2026-223f} for $1\le q\le4$. We use only part~(ii), the plane statement for the unoriented loop collection.

\subsection{Main results}\label{ssec:main}

\begin{theorem}[Backbone exponent]\label{thm:main}
Let $q\in[1,4)$, $\kappa=\kappa(q)$, and let $\xi(\kappa)$ be the exponent of \cite[(1.6)]{nqs-2023}. Assume Input~\ref{inp:D1}.
\begin{itemize}[leftmargin=2.2em]
\item[\textup{(B-up)}] For every $\eta>0$ there is $K_\up(q,\eta)<\infty$ such that
\[
 \pi(r,R)\le(r/R)^{\xi(\kappa)-\eta}\quad\text{for all real }r\ge1\text{ and }R\ge K_\up r.
\]
\item[\textup{(B-low)}] For every $\eta>0$ there is $K_\low(q,\eta)<\infty$ such that
\[
 \pi(r,R)\ge(r/R)^{\xi(\kappa)+\eta}\quad\text{for all real }r\ge1\text{ and }R\ge K_\low r.
\]
\end{itemize}
Hence $\log\pi(r,R)/\log(r/R)\to\xi(\kappa)$ as $R/r\to\infty$, uniformly in real $r\ge1$; that is, $\pi(r,R)=(r/R)^{\xi(\kappa)+o(1)}$.
\end{theorem}

\begin{corollary}[Dual arms]\label{cor:dual}
Under the hypotheses of Theorem~\ref{thm:main}, the statements \textup{(B-up)} and \textup{(B-low)} hold for $\pi_{00}$ in place of $\pi$, with the same exponent and the same uniformity.
\end{corollary}

\begin{corollary}[Arms from a point]\label{cor:point}
Let $\pi(0,R)$ be the probability that there are two edge-disjoint open paths from $0$ to $\Z^2\setminus\Lam_R$. There is $c=c(q)>0$ such that $c\,\pi(1,R)\le\pi(0,R)\le\pi(1,R)$ for all $R\ge1$. Hence, under the hypotheses of Theorem~\ref{thm:main},
\[
 \lim_{R\to\infty}\frac{\log\pi(0,R)}{\log R}=-\xi(\kappa),
\]
which is the form of \cite[Theorem~2.4, (2.8)]{nqs-2023}.
\end{corollary}

\begin{corollary}[Values]\label{cor:values}
Under the hypotheses of Theorem~\ref{thm:main}, the exponent $\xi(\kappa(q))$ takes the following values:
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Model & $q$ & $\kappa$ & $\xi(\kappa)$\\
\midrule
Bond percolation on $\Z^2$, $p=\frac12$ & $1$ & $6$ & $0.3566668367\ldots$\\
FK-Ising clusters & $2$ & $16/3$ & $0.2678678166\ldots$\\
FK clusters of the three-state Potts model & $3$ & $24/5$ & $0.2059232891\ldots$\\
--- & $2+\sqrt3$ & $48/11$ & $0.1602191369\ldots$\\
\bottomrule
\end{tabular}
\end{center}
\end{corollary}

These are the entries ``Our formula'' of the table on p.~7 of \cite{nqs-2023}; we re-solved \eqref{eq:xi-equation} numerically and they agree (Section~\ref{ssec:corollaries}). The case $q=4$ is not covered.

\begin{remark}[Monochromatic and polychromatic two arms]\label{rem:mono}
Let $\kappa_0\approx5.5932452771$ be the point defined above, and put $q_0=4\cos^2(4\pi/\kappa_0)=1.5655327436\ldots$, which solves $\kappa(q_0)=\kappa_0$. For $q\in[1,4)$:
\begin{itemize}
\item $\xi(\kappa(q))<1-\kappa(q)/8$ if and only if $q\in(q_0,4)$;
\item equality holds if and only if $q=q_0$;
\item $\xi(\kappa(q))>1-\kappa(q)/8$ for $q\in[1,q_0)$.
\end{itemize}
Equality exactly at $\kappa_0$ is \cite[Theorem~1.5]{nqs-2023}. The direction is the sentence of \cite[p.~7]{nqs-2023}: ``the monochromatic 2-arm exponent is smaller than the polychromatic one if and only if $\kappa\in(4,\kappa_0)$''; $\kappa(q)$ is decreasing in $q$. The number $1-\kappa/8$ is the value of the polychromatic two-arm exponent, and \cite[p.~7]{nqs-2023} state its identification for the random-cluster model as an expectation (``should be equal''). This remark compares numbers only; it proves nothing about a lattice polychromatic exponent. For instance, at $q=1$, $0.3567>0.25$; at $q=2$, $0.2679<0.3333$; at $q=3$, $0.2059<0.4$.
\end{remark}

\subsection{Relation to earlier work, and what is assumed}

\paragraph{What is new.} Nolin, Qian, Sun and Zhuang treat Bernoulli site percolation on the triangular lattice, where convergence to CLE$_6$ in domains is known, and they expect the extension to $q\in[1,4)$ \cite[Remark~2.2]{nqs-2023}. Our contribution is to execute that program for bond FK$(q)$ on $\Z^2$. For $q=1$ this gives the backbone exponent of bond percolation on $\Z^2$, and for $q\in(1,4)\setminus\{2\}$ the exponent of FK clusters, in particular for the three-state Potts model. For $q=2$ convergence of the FK-Ising loops to CLE$_{16/3}$ in domains is known from Kemppainen and Smirnov \cite{ks-2016}, and \cite[Remark~2.2]{nqs-2023} already state that all ingredients for that case are available in the literature; we do not derive Input~\ref{inp:D1} from \cite{ks-2016}. Recent related work treats monochromatic arm exponents of triangular-lattice site percolation \cite{cai-2026} and continuum aspects of the bubble computation \cite{miller-werner-2026}; neither concerns the random-cluster model on $\Z^2$.

\paragraph{The conditionality.} Theorem~\ref{thm:main} is conditional on Input~\ref{inp:D1}. That input is Theorem~1.1(ii) of manuscripts posted in the OpenAI Math Release \cite{openai-2026-223a,openai-2026-223f}. They are AI-produced and have not been refereed. We use the statement as given and have not checked its proof. Every other input is a published or posted statement, cited where it is used. Three of them are used as stated with proofs that are sketched or given by reference in their sources: \cite[Proposition~2.5]{nqs-2023} (a preprint), and \cite[Lemma~7.9 and Corollary~6.7]{dmt-2021}. Lemma~7.9 of \cite{dmt-2021} enters under a reading of the word ``disjoint'' that we record in Remark~\ref{rem:Re}; the proofs it refers to support that reading.

\paragraph{Prior infrastructure.} The reference loop, its conditional law and the stability of the plane loop collection under the coupling of Input~\ref{inp:D1} come from our earlier paper on the mixing-rate exponent \cite{pei-2026-thermal}. The arm machinery of the random-cluster model comes from Duminil-Copin, Manolescu and Tassion \cite{dmt-2021} and Duminil-Copin and Manolescu \cite{duminil-copin-manolescu-2022}.

\subsection{Strategy}\label{ssec:strategy}

The lattice part of \cite{nqs-2023} works in a box with monochromatic boundary conditions. There the outermost loop disconnecting the origin is compared, through convergence in the disk, with the outermost CLE$_6$ loop, and its outer boundary coming close to the origin is the event whose probability $f$ is computed in the continuum. Input~\ref{inp:D1} gives no convergence in a fixed domain with boundary conditions, so we replace each ingredient by a plane one.

\emph{The reference loop.} Let $L_R$ be the outermost interface loop surrounding the origin that is contained in $\Lam_R$, and $G_R$ the event that it exists and stays outside $\Lam_{R/2+2}$ \cite{pei-2026-thermal}. Given $L_R$ and its type $T$ (whether its inner side is primal or dual), the configuration inside is exactly wired or free critical FK \cite[Lemma~2.3]{pei-2026-thermal}. Its continuum counterpart $L$ has a Markov property: the loops inside $L$ form, after uniformization, a nested CLE$_\kappa$ in the disk independent of $L$ (Lemma~\ref{lem:markov}). Self-duality makes the type $T$ a fair coin in the limit \cite[Lemma~3.4]{pei-2026-thermal}.

\emph{The frontier.} The continuum event concerns the outer boundary of a CLE loop. Its lattice counterpart is the \emph{frontier} of an interface loop $\Gamma$: close every open edge along which $\Gamma$ runs on both sides (a \emph{bridge}), and take the outer boundary of the enlarged dual cluster (Section~\ref{ssec:frontier}). A point is inside the frontier exactly when it is not joined to infinity by two edge-disjoint lattice paths avoiding the dual cluster (Lemma~\ref{lem:frontier}\,(F3)), which is why edge-disjoint arms are the right notion for bond FK. Let $\Gamma_R$ be the outermost loop strictly inside $L_R$ whose frontier disconnects the origin, and
\[
 \Elat_R(\epsilon)=G_R\cap\{\Gamma_R\text{ exists}\}\cap\{\ff{\Gamma}_R\cap\cl Q_{\epsilon R}\ne\varnothing\}.
\]

\emph{Four ingredients.} The theorem reduces to the following.
\begin{enumerate}[label=(\roman*)]
\item \emph{Inclusions} (Section~\ref{sec:lattice}). On $\{T=P\}$, $\Elat_R(\epsilon)$ forces two edge-disjoint open arms from $\Lam_{\epsilon R+3}$ to distance $R/2$; conversely, two edge-disjoint arms from $\Lam_n$ to $L_R$ force either $\Elat_R$ at some scale, or a three-arm event $1\,00$ at a smaller scale, or a one-arm event to $L_R$ (Lemmas~\ref{lem:inc}, \ref{lem:dec}). Both rest on Menger's theorem.
\item \emph{A-priori bounds} (Section~\ref{sec:apriori}). Quasi-multiplicativity for $\pi$, a three-arm bound, the comparison of arms to $L_R$ with $\pi$, and six-arm bounds of exponent larger than $2$ from \cite{dmt-2021}.
\item \emph{Lattice and continuum} (Section~\ref{sec:comparison}). Up to changes of $\epsilon$ by constant factors, $\phi[\Elat_R(\epsilon)]$ converges to the probability $\Pp[E_\epsilon]$ that the outer boundary of the outermost loop inside $L$ disconnecting the origin meets $\cl B_\epsilon$ (Proposition~\ref{prop:S}).
\item \emph{The value} (Section~\ref{sec:continuum}). $\Pp[G]f(\epsilon/3)\le\Pp[E_\epsilon]\le\Pp[G]f(4\epsilon)$ with the function $f$ of \cite[Proposition~2.5]{nqs-2023}, so $\Pp[E_\epsilon]=\epsilon^{\xi(\kappa)+o(1)}$ (Proposition~\ref{prop:value}, Lemma~\ref{lem:A0}).
\end{enumerate}
Section~\ref{sec:assembly} derives Theorem~\ref{thm:main} from these, following the proof of \cite[Theorem~2.4]{nqs-2023} with mixing in place of independence.

\emph{Where the work is.} Three steps need more than a translation of \cite{nqs-2023}.
\begin{itemize}
\item The comparison (iii) is plane-intrinsic. Both events say that some loop strictly inside the reference loop \emph{shields} the origin and none shields the box. A lattice shield gives a continuum shield by a witness path. A continuum shield gives a lattice shield unless the lattice frontier has a neck: then the Carathéodory kernel theorem and Wolff's length--area estimate produce four crossings of a small annulus by the frontier (Lemma~\ref{lem:S4}).
\item Four frontier crossings force six arms with the word $0\,11\,0\,11$, two edge-disjoint primal arms on each outer side (Lemma~\ref{lem:N}), whose probability is $O((r/R)^{2+c})$ by \cite[Lemma~7.9]{dmt-2021}. Producing the arms in the right cyclic order requires reading their order in the annulus they cross, not in a larger one (Remark~\ref{rem:order}); we do this with lattice cross-cuts (Lemma~\ref{lem:W}) and a pocket surgery for the dual arms (Lemma~\ref{lem:PS}).
\item To use \cite[Proposition~2.5]{nqs-2023} as stated, the outermost loop disconnecting the origin must be the maximum of the loops disconnecting it for inclusion of fills. We prove that this maximum exists and is unique, using non-crossing of CLE \cite{gmq-2021} and the absence of six-strand points, which itself comes from the six-arm bound of \cite[Corollary~6.7]{dmt-2021} (Propositions~\ref{prop:sixstrand}, \ref{prop:N1}).
\end{itemize}

\paragraph{Organisation.} Section~\ref{sec:setting} fixes notation and the reference loop. Section~\ref{sec:assembly} proves Theorem~\ref{thm:main} and the corollaries from statements proved later. Section~\ref{sec:lattice} contains the frontier, the selection of $\Gamma_R$ and the two inclusions. Section~\ref{sec:topology} contains the plane topology and the six-arm inclusions. Section~\ref{sec:apriori} gives the a-priori bounds. Section~\ref{sec:continuum} treats the continuum, and Section~\ref{sec:comparison} the lattice--continuum comparison. Section~\ref{sec:discussion} lists what is not covered. Routine proofs are in the appendices.

\section{Setting and notation}\label{sec:setting}

\subsection{Lattices and measures}\label{ssec:lattice}

$\Z^2$ has edge set $E$; the dual lattice is $(\Z^2)^*=\Z^2+(\frac12,\frac12)$, and $e^*$ is the dual edge crossing $e$. A configuration is $\omega\in\{0,1\}^E$; $e$ is open if $\omega(e)=1$, and $e^*$ is dual-open if $e$ is closed. Clusters are the components of the open (dual-open) subgraph. For a finite subgraph $G$ of $\Z^2$ and a boundary condition $\zeta$, $\phi^\zeta_G$ is the critical random-cluster measure on $G$; $\phi^0_G$ and $\phi^1_G$ are the free and wired measures. We use the FKG inequality, monotonicity in the boundary condition, the domain Markov property \cite[§2, (2.1)]{dmt-2021}, and finite energy. The plane measure $\phi$ is the limit of $\phi^0_{\Lam_N}$ and of $\phi^1_{\Lam_N}$ (uniqueness). Let $v=-(\frac12,\frac12)$ and $\Theta(\omega)=v+\omega^*$, the dual configuration translated onto $\Z^2$. Critical self-duality and uniqueness give $\phi\circ\Theta^{-1}=\phi$ \cite[proof of Lemma~3.4]{pei-2026-thermal}; $\Theta$ exchanges open primal edges and dual-open dual edges, up to the translation by $v$.

$|x|$ is the sup-norm, and $d(x,X)$ the sup-distance. For $z\in\R^2$ and $s\ge0$ put $Q_s(z)=z+(-s,s)^2$, $\cl Q_s(z)$ its closure, $\Lam_s(z)=\Z^2\cap\cl Q_s(z)$ and $\Lam^*_s(z)=(\Z^2)^*\cap\cl Q_s(z)$; for $0<a<b$, $A(z;a,b)=Q_b(z)\setminus\cl Q_a(z)$ is an open annulus. We omit $z$ when $z=0$. For $z\in\Z^2$, $\Lam_s(z)=\Lam_{\lfloor s\rfloor}(z)$.

\subsection{Arm events with at most three arms}\label{ssec:arms}

An \emph{arm of type $1$ across $(z;r,R)$}, $0\le r<R$, is a self-avoiding path $x_0\ldots x_m$ of open edges with $x_0\in\Lam_r(z)$, $x_m\notin\Lam_R(z)$ and $x_1,\ldots,x_{m-1}\in\Lam_R(z)\setminus\Lam_r(z)$. An arm of type $0$ is the same with dual-open dual edges and $\Lam^*$. Two arms of different types never share a vertex and never cross, since an open edge and a dual-open edge do not cross.

For $k\le3$ and $\sigma\in\{0,1\}^k$, $A_\sigma(z;r,R)$ is the event that there are arms of types $\sigma_1,\ldots,\sigma_k$ across $(z;r,R)$, those of the same type pairwise edge-disjoint. No order condition is needed, since for $k\le3$ every cyclic arrangement is a rotation of $\sigma$; in particular $A_{100}=A_1\cap A_{00}$. Put $\pi_\sigma(r,R)=\phi[A_\sigma(0;r,R)]$, which equals $\phi[A_\sigma(z;r,R)]$ for $z\in\Z^2$, $\pi=\pi_{11}$ and $\pi_1(r,R)=\phi[A_1(r,R)]$. Cutting two edge-disjoint open paths from $\Lam_r$ to $\Z^2\setminus\Lam_R$ after their last visit to $\Lam_r$ and at their next exit from $\Lam_R$, and erasing loops, gives two edge-disjoint arms; so \eqref{eq:pi} is $\phi[A_{11}(r,R)]$. Sub-paths of edge-disjoint paths are edge-disjoint, so
\begin{equation}\label{eq:monotone}
 A_{11}(r,R)\subset A_{11}(r',R')\qquad\text{for }r\le r'\le R'\le R.
\end{equation}
For a set $V$ of vertices, $A_{11}(\Lam_n\to V)$ is the event that there are two edge-disjoint open paths from $\Lam_n$ to $V$. Arm events with $k\ge4$ arms need an order and are defined in Section~\ref{ssec:sixarms}.

\subsection{Loops and the reference loop}\label{ssec:loops}

We use the loop representation as in \cite[§2.1]{pei-2026-thermal}, \cite[§2.1, p.~8]{lwz-2025} and \cite[p.~19]{dmt-2021}.
\begin{enumerate}[label=(L\arabic*),leftmargin=2.6em]
\item\label{L1} \emph{Loops and tiles.} The loops of $\omega$ are the medial interfaces: at the midpoint $m_e$ of each edge $e$ the two strands turn so as not to cross $e$ (if open) or $e^*$ (if dual-open); they partition the medial edges. They are drawn with the tile convention of \cite[p.~8]{openai-2026-223f}. The tile $T_e$ is the closed square with corners the endpoints $u,v$ of $e$ and the endpoints $f_1,f_2$ of $e^*$, so it has sup-diameter $1$; its sides are the segments $[x,f]$, $x\in\{u,v\}$, $f\in\{f_1,f_2\}$, and the midpoint of a side is a \emph{port}. The tile carries two disjoint arcs joining ports, and they depend only on $\omega(e)$. If $e$ is open they separate $f_1$ and $f_2$ from the middle region, which contains $e$; if $e$ is closed they separate $u$ and $v$ from the middle region, which contains $e^*$. Loops are pairwise disjoint simple closed curves, avoid all vertices, open edges and dual-open edges, and lie within distance $1/100$ of the straight medial drawing. In a bounded region they are finite unions of segments and circle arcs.
\item\label{L2} \emph{Pieces and walks.} The two arcs of $T_e$ cut it into three \emph{pieces}: two corner pieces and the middle region. If $e$ is closed the corner pieces contain $u$ and $v$ and the middle region contains $f_1,f_2$ and $e^*$; if $e$ is open the corner pieces contain $f_1,f_2$ and the middle region contains $u,v$ and $e$. A piece is \emph{primal} if the lattice points it contains are primal vertices and \emph{dual} otherwise; these points are its \emph{owners}, one for a corner piece and two for a middle region, and the segment joining the two owners of a middle region is its \emph{lattice edge}, an open or dual-open edge. A loop has one primal cluster on one side and one dual cluster on the other; it has \emph{type $P$} if the primal cluster is inside and \emph{type $D$} otherwise. The primal vertices adjacent to a loop on its primal side, in order along the loop, form a closed walk of open edges, the \emph{primal walk along the loop}: consecutive vertices are equal or joined by an edge along which the loop runs \cite[proof of Lemma~2.1]{pei-2026-thermal}. The same holds for the dual side and for sub-arcs.
\item\label{L3} \emph{Faces and territories.} The \emph{face} of a vertex $x$ is the union of the pieces owned by $x$. It is connected, contains no loop point in its interior, and lies in $\cl Q_1(x)$. The components of $\R^2$ minus all loops are the \emph{territories}; each is the union of the faces of the vertices of one cluster and of the middle regions of its open (dual-open) edges. (Adjacent corner pieces of $x$ connect through the side segment between $x$ and the port; the faces of the two endpoints of an open edge connect through its middle region.)
\item\label{L4} \emph{Outer boundaries.} For a finite cluster $K$ with drawn set $S_K$ (its vertices and open edges), let $U(K)$ be the unbounded component of $\R^2\setminus S_K$. The outer boundary loop $\ell_K$ of $K$ lies in $U(K)$, and the vertices of the opposite colour inside $\ell_K$ are exactly those outside $U(K)$ (in a hole of $K$). If a loop $\ell$ has a cluster inside and a cluster $D$ outside, then $\inter\ell$ lies in a bounded component of $\R^2\setminus S_D$: $\ell$ is an inner boundary of $D$.
\item\label{L5} \emph{Cuts and cycles.} Let $X$ be a union of dual vertices and dual edges. Two primal vertices lie in the same component of $\R^2\setminus X$ if and only if they are joined by a primal path no edge of which crosses a dual edge of $X$. (A curve in $\R^2\setminus X$ passes from one primal unit cell to the next through a dual edge not in $X$, or through a dual vertex not in $X$, all four dual edges at which are then not in $X$.) Dually for $X$ a union of primal vertices and edges.
\end{enumerate}

For a loop $\ell$ write $m(\ell)$ and $M(\ell)$ for the minimal and maximal sup-norm of its points. A loop \emph{surrounds} $z$ if it avoids $z$ and has nonzero winding about $z$; the loops surrounding a point are totally ordered by inclusion of the components containing the point \cite[§2.1]{pei-2026-thermal}. A loop $\ell$ is \emph{contained in} $\Lam_s$ if every midpoint it visits is the midpoint of an edge of $\Lam_s$.

\begin{definition}[Reference loop {\cite[§2.1]{pei-2026-thermal}}]\label{def:reference}
$L_R$ is the maximal loop surrounding $0$ contained in $\Lam_R$, when it exists, $T\in\{P,D\}$ is its type, and $G_R=\{L_R\text{ exists},\ m(L_R)>R/2+2\}$. For a loop $\ell$, $G_\ell$ is the graph of the edges strictly inside $\ell$ whose midpoints $\ell$ does not visit. A \emph{child} of $\ell$ is a loop $\Gamma\subset\inter\ell$, $\Gamma\ne\ell$, not contained in the interior of another loop that is itself inside $\ell$.
\end{definition}

\begin{lemma}[{\cite[Lemma~2.3 and (14)]{pei-2026-thermal}}]\label{lem:refloop}
Conditionally on $\{L_R=\ell,\ T=t\}$ and on all edges outside $\ell$ or with midpoint on $\ell$, the configuration on $G_\ell$ has law $\phi^1_{G_\ell}$ for $t=P$ and $\phi^0_{G_\ell}$ for $t=D$, and its loops are exactly the loops of $\omega$ strictly inside $\ell$. On $G_R$, $\Lam_{R/2}\subset G_{L_R}\subset\Lam_R$ as edge sets.
\end{lemma}

On $G_R$, with $\ell=L_R$, every edge with both endpoints in $\Lam_{R/2+1}$ lies in $G_\ell$: its closed segment lies in $\cl Q_{R/2+1}\subset Q_{m(\ell)}\subset\inter\ell$, and $\ell$ visits no midpoint there. When $T=P$, let $V_L=V_\ell$ be the set of primal vertices adjacent to $L_R$ on its inner side. They lie in one open cluster $\cP$ (the primal walk along $L_R$, \ref{L2}), and $|y|>R/2+1$ for $y\in V_L$, since $d(y,L_R)<1$ and $m(L_R)>R/2+2$. Every lattice path from a vertex inside $\ell$ to a vertex outside $\ell$ visits $V_\ell$ \cite[proof of Lemma~2.3]{pei-2026-thermal}. When $T=D$, $V^*_L$ is the dual analogue.

\subsection{The continuum objects}\label{ssec:continuum-setting}

$\Gamma$ denotes the nested whole-plane CLE$_\kappa$, the limit in Input~\ref{inp:D1}. It is the full-plane CLE$_\kappa$ of Miller, Watson and Wilson \cite[Theorem~A.1]{mww-2015} (by \cite[p.~94]{openai-2026-223f}) and the whole-plane CLE$_\kappa$ of Gwynne, Miller and Qian \cite[Remark~2.6]{gmq-2021}. Loops are non-constant continuous maps of the circle into $\C$ modulo reparametrization; we always use a parametrization with no interval of constancy, and write $\lambda$ also for the image. A point $z$ is a \emph{double point} of $\lambda$ if $\lambda(u)=\lambda(u')=z$ for some $u\ne u'$, and a \emph{triple point} if there are three such times.

For compact $K\subset\C$, $U_\infty(K)$ is the unbounded component of $\C\setminus K$, $\Fill(K)=\C\setminus U_\infty(K)$, and the \emph{outer boundary} is $\partial\Fill(K)=\partial U_\infty(K)\subset K$. $K$ \emph{disconnects} $z$ from $\infty$ if $z\in\Fill(K)\setminus K$. A \emph{fill-maximum} of a family $\mathcal A$ of loops is some $\gamma\in\mathcal A$ with $\Fill(\lambda)\subset\Fill(\gamma)$ for all $\lambda\in\mathcal A$. A loop $\lambda$ \emph{shields} a compact set $K$ if $K\subset\inter\Fill(\lambda)$, that is, $K\cap\cl U_\infty(\lambda)=\varnothing$.

As in \cite[§2.2]{pei-2026-thermal}, $L$ is the maximal loop of $\Gamma$ surrounding $0$ with $M(L)<1$, when it exists, and $G=\{L\text{ exists},\ m(L)>\frac12\}$. On $G$: $L\subset Q_1$, $L\cap\cl Q_{1/2}=\varnothing$, and the component $D_L$ of $\C\setminus L$ containing $0$ satisfies $\cl Q_{1/2}\subset D_L\subset Q_1$. $\partial D_L$ is locally connected, since $D_L$ is a complementary component of the Peano continuum $L$ (Torhorst; \cite[§3.1]{pei-2026-thermal}). Let $g_L:\D\to D_L$ be the conformal map with $g_L(0)=0$, $g_L'(0)>0$; it extends continuously to $\cl\D$ \cite[Theorem~2.1]{pommerenke-1992}, and $g_L(\partial\D)=\partial D_L$. By Schwarz's lemma, $\rho_L=g_L'(0)=\CR(0,D_L)\in[\frac12,\sqrt2]$ \cite[(24)]{pei-2026-thermal}. Put
\[
 \Gamma_L=\{\lambda\in\Gamma:\lambda\ne L,\ \lambda\subset\cl D_L\},\qquad
 \cC=\{\lambda\in\Gamma_L:\lambda\text{ disconnects }0\text{ from }\infty\}.
\]
For $s\in(0,\frac1{10}]$ and $s\in(0,\frac12)$ respectively, the continuum events are
\begin{align*}
 E_s&=G\cap\{\cC\text{ has a fill-maximum }\gamma\}\cap\{\partial\Fill(\gamma)\cap\cl B_s\ne\varnothing\},\\
 \Ebox_s&=G\cap\{\text{no loop of }\Gamma_L\text{ shields }\cl Q_s\},
\end{align*}
with $\cl B_s$ the closed Euclidean ball.

\paragraph{The continuum input.} Nolin, Qian, Sun and Zhuang work with nested CLE$_\kappa$ $\Gamma_\D$ in the closed unit disk. Their $\gamma$ is ``the outermost loop in CLE$_\kappa$ that disconnects $0$ from $\infty$'' \cite[p.~15]{nqs-2023} (for $\kappa=6$, ``the outermost loop \ldots{} disconnecting $0$ from $\partial D$'', p.~11), and its outer boundary $\ff\gamma$ is ``the boundary of the connected component of $\C\setminus\gamma$ intersecting $\partial D$'' (p.~12). For loops in $\cl\D$ the two phrasings agree, and the component meeting $\partial\D$ is $U_\infty(\gamma)$ whenever $\partial\D\not\subset\gamma$: $\C\setminus\cl\D$ is connected, unbounded and avoids $\gamma$, and every point of $\partial\D\setminus\gamma$ is adjacent to it. So their $\ff\gamma$ is $\partial\Fill(\gamma)$. With the closed ball $\cl B_r$ (p.~9), let
\[
 f(r)=\Pp\bigl[\partial\Fill(\gamma_\D)\cap\cl B_r\ne\varnothing\bigr],
\]
where $\gamma_\D$ is their $\gamma$ for $\Gamma_\D$; $f$ is non-decreasing.

\begin{inp}[{\cite[Proposition~2.5, (2.14)]{nqs-2023}}]\label{inp:nqsz}
For $\kappa\in(4,8)$, $\lim_{r\downarrow0}\log f(r)/\log r=\xi(\kappa)$.
\end{inp}

Their proof computes $f$ through the exploration of a radial SLE$_\kappa(\kappa-6)$ branch in the upper half-plane and a Poisson description of the bubbles it traces, ``analogous to the one given in'' Miller, Sheffield and Werner \cite[Section~6.1]{msw-2017} (\cite[p.~17]{nqs-2023}); we use the statement only. Proposition~\ref{prop:N1} shows that their $\gamma_\D$ is almost surely the fill-maximum of the loops disconnecting $0$, so no reading of ``outermost'' is involved.

\subsection{Inputs from the mixing-rate paper}\label{ssec:pei}

We use the following statements of \cite{pei-2026-thermal}, for the whole-plane CLE$_\kappa$ $\Gamma$ and the lattice loops.
\begin{enumerate}[label=(P\arabic*),leftmargin=2.6em]
\item\label{P1} \cite[Lemma~3.1]{pei-2026-thermal}. Almost surely: (a) for every compact $K$ and $a>0$ only finitely many loops of diameter at least $a$ meet $K$; (b) no loop passes through $0$; (c) the loops surrounding $0$ are totally ordered, with the order witness \cite[(19)]{pei-2026-thermal}: if $\gamma$ is deeper than $\gamma'$, then $\gamma\subset\cl D_{\gamma'}$ and $\gamma\cap D_{\gamma'}\ne\varnothing$, where $D_{\gamma'}$ is the component of $\C\setminus\gamma'$ containing $0$; if there is a surrounding loop with $M<1$, there is a maximal one.
\item\label{P2} \cite[Lemma~A.3]{pei-2026-thermal}. For every sequence $R_n\to\infty$ there is a coupling of configurations $\omega_n\sim\phi$ and $\Gamma$ such that $R_n^{-1}\Gamma(\omega_n)\to\Gamma$ almost surely in the matching topology: for every $\eta>0$ and all large $n$ there is an $\eta$-matching $\pi_n$. Spherical and Euclidean uniform distances are comparable near bounded loops \cite[App.~A]{pei-2026-thermal}.
\item\label{P3} \cite[Lemmas~3.2 and~3.3(2)]{pei-2026-thermal}. In this coupling, almost surely, for $n\ge n_0(\Gamma)$: $G_{R_n}(\omega_n)=G(\Gamma)$; on $G$, $R_n^{-1}L_{R_n}=\pi_n(L)$; and $\pi_n$ preserves the order of the loops surrounding $0$. (The lemmas are stated with auxiliary thresholds $\epsilon\in(0,\frac1{40})$, $\delta\in(0,\frac12)$; fix any such values. Only the thresholds $\frac12$ and $1$ enter $G$ and $L$.)
\item\label{P4} \cite[Lemma~3.4]{pei-2026-thermal}. $\phi[G_R\cap\{T=P\}]\to\frac12\Pp[G]$ and $\phi[G_R\cap\{T=D\}]\to\frac12\Pp[G]$ as $R\to\infty$.
\item\label{P5} \cite[Lemma~4.2]{pei-2026-thermal}. $\Pp[G]>0$.
\item\label{P6} \cite[§3.1, proof of Proposition~4.1, Lemma~3.3(1)]{pei-2026-thermal}. Let $\Gamma^{(n)}$ be nested CLE$_\kappa$ in $n\D$, $n\ge4$, with loops $L_1,L_2,\ldots$ surrounding $0$, $A_k$ the component of $n\D\setminus L_k$ containing $0$, and $J=\min\{k:M(L_k)<1\}$. Then $J$ is a stopping generation and $L_J$ is the reference loop $L^{(n)}$ of $\Gamma^{(n)}$. Conditionally on $L_1,\ldots,L_J$, the loops of $\Gamma^{(n)}$ inside $A_J$ form a nested CLE$_\kappa$ in $A_J$, defined through the continuous extension of the Riemann map when $A_J$ is not a Jordan domain \cite[Proposition~1]{ssw-2009}. The loops surrounding $0$ are those with nonzero winding \cite[p.~88]{openai-2026-223f}. Moreover $\Gamma$ and $\Gamma^{(n)}$ can be coupled so that, except on an event of probability at most $C(3/n)^\alpha$, there is a conformal map $\varphi_n:V\to V_n$ between simply connected domains $V,V_n\supset B(0,3)$, mapping the loops of $\Gamma$ in $V$ bijectively onto those of $\Gamma^{(n)}$ in $V_n$, with $\varphi_n(0)=0$ and $|\varphi_n(w)-w|\le3\theta_n$ on $B(0,3)$, $\theta_n=C(3/n)^\alpha$ \cite[Theorem~A.1 and its proof, pp.~34--36]{mww-2015}. On this event intersected with $\{\tau(\Gamma)>6\theta_n\}$, where $\tau(\Gamma)>0$ is the almost surely positive margin of \cite[(20)]{pei-2026-thermal}, $G(\Gamma)=G(\Gamma^{(n)})$, on $G$ the reference loops satisfy $L^{(n)}=\varphi_n(L)$, and $\varphi_n(D_L)=D_{\varphi_nL}$. The construction in \cite[p.~35]{mww-2015} also gives $\varphi_n'(0)=1$; Remark~\ref{rem:rotation} explains why this is inessential.
\end{enumerate}

\begin{remark}[The range of $q$]\label{rem:qone}
The paper \cite{pei-2026-thermal} fixes $q\in(1,4)$ throughout. The statements \ref{P1}--\ref{P6} and Lemma~\ref{lem:refloop} hold at $q=1$ ($\kappa=6$) with the same proofs. Those proofs use $q$ only through Input~\ref{inp:D1} (stated for $1\le q\le4$), uniqueness, finiteness of clusters and self-duality of $\phi$, the RSW and one-arm bounds of \cite{duminil-copin-manolescu-2022} (stated for $q\in[1,4]$), the domain Markov property, and the CLE facts of \cite{ssw-2009,mww-2015,openai-2026-223f}, which hold for $\kappa\in(4,8)$. The parity estimate of \cite{lwz-2025}, which needs $\kappa<6$, is not among them.
\end{remark}

\section{Proof of the main theorem}\label{sec:assembly}

This section derives Theorem~\ref{thm:main} and the corollaries from statements proved in Sections~\ref{sec:lattice}--\ref{sec:comparison}. The architecture is that of the proof of \cite[Theorem~2.4]{nqs-2023}; Remark~\ref{rem:nqsz-compare} lists the correspondence.

\subsection{The lattice event and the statements used}\label{ssec:used}

For a loop $\Gamma$ of $\omega$, $\ff\Gamma$ is its \emph{frontier loop} (Definition~\ref{def:frontier}), a simple closed curve with $\inter\Gamma\subset\inter\ff\Gamma$. Among the loops $\Gamma$ strictly inside $L_R$ with $0\in\inter\ff\Gamma$, $\Gamma_R$ is the one with maximal filled frontier, when such a loop exists (Lemma~\ref{lem:selection}). For $\epsilon>0$,
\begin{equation}\label{eq:Elat}
 \Elat_R(\epsilon)=G_R\cap\{\Gamma_R\text{ exists}\}\cap\{\ff\Gamma_R\cap\cl Q_{\epsilon R}\ne\varnothing\}.
\end{equation}
The lattice event uses the box $\cl Q_{\epsilon R}$, the continuum event $E_s$ the Euclidean ball; the shape enters only through constant factors in $\epsilon$. We write $\pi_{100}=\phi[A_1\cap A_{00}]$ and use the following.
\begin{itemize}
\item \emph{Lemma~\ref{lem:Q}} (quasi-multiplicativity and radius shifts), items (Q-a)--(Q-g), with constants $c_0(K),c_1,c_2,C_2,C_3,c_4,C_4$ depending on $q$ only.
\item \emph{Lemma~\ref{lem:inc}.} For $R\ge16$ and $1\le s\le R/2-4$: $\Elat_R(s/R)\cap\{T=P\}\subset A_{11}(s+3,R/2)$ and $\Elat_R(s/R)\cap\{T=D\}\subset A_{00}(s+3,R/2)$.
\item \emph{Lemma~\ref{lem:dec}.} For $\rho>1$, $i,n\ge1$ with $\rho^in\le R/2$ and $\rho n\ge n+4$:
\begin{multline*}
 A_{11}(\Lam_n\to V_L)\cap G_R\cap\{T=P\}\subset\{0\leftrightarrow V_L\}\cup\Elat_R(\rho n/R)\\
 \cup\bigcup_{j=2}^{i}\bigl[A_{100}(n+2,\rho^{j-1}n-1)\cap A_{11}(\rho^{j-1}n,\rho^in)\bigr]\cup A_{100}(n+2,\rho^in-1).
\end{multline*}
\item \emph{Lemma~\ref{lem:three}.} $\pi_{100}(r,R)\le C_\beta(r/R)^\beta\pi(r,R)$ for $1\le r\le R$.
\item \emph{Lemma~\ref{lem:I11}.} For $R\ge16$ and $1\le n\le R/8$: $\phi[A_{11}(\Lam_n\to V_L)\cap G_R\cap\{T=P\}]\ge c_{11}\,\pi(n,R)\,\phi[G_R\cap\{T=P\}]$.
\item \emph{One arm.} $\phi[\{0\leftrightarrow V_L\}\cap G_R]\le\pi_1(1,R/2)\le CR^{-c}$ (Input~\ref{inp:onearm}).
\item \emph{The coin}, \ref{P4}--\ref{P5}: $\phi[G_R\cap\{T=P\}]\to\Pp[G]/2>0$.
\item \emph{Proposition~\ref{prop:S}.} For $0<\epsilon'<\epsilon$ and $\sqrt2\,\epsilon<\epsilon''\le\frac1{10}$: $\Pp[E_{\epsilon'}]-o(1)\le\phi[\Elat_R(\epsilon)]\le\Pp[E_{\epsilon''}]+o(1)$ as $R\to\infty$ along the reals.
\item \emph{Proposition~\ref{prop:value}.} $\Pp[G]f(s/3)\le\Pp[\Erel_s]\le\Pp[G]f(4s)$ for $s\in(0,\frac1{10}]$, with $\Erel_s$ defined below.
\item \emph{Fills.} Almost surely on $G$: plane and relative fills agree for every $\lambda\in\Gamma_L$, and $\cC=g_L(\cC_\D)$ (Proposition~\ref{prop:C5}); $\cC$ has a unique fill-maximum $\gamma$ (Lemma~\ref{lem:nested}); the loop of \cite{nqs-2023} is the fill-maximum (Proposition~\ref{prop:N1}).
\end{itemize}

We also use two inputs of Duminil-Copin and Manolescu, for $q\in[1,4]$ (their standing assumption, \cite[p.~5]{duminil-copin-manolescu-2022}).

\begin{inp}[{Mixing, \cite[Proposition~2.9]{duminil-copin-manolescu-2022}}]\label{inp:mix}
There is $c_{\rm mix}>0$ such that for every $p\in(0,1)$ and every $r\le R$ with $R/r$ large enough, every $G\supset\Lam_R$, every boundary condition $\zeta$ and any two events $A,B$ depending on the edges inside $\Lam_r$ and outside $\Lam_R$ respectively,
\[
 \bigl|\phi^\zeta_{G,p}[A\cap B]-\phi^\zeta_{G,p}[A]\phi^\zeta_{G,p}[B]\bigr|\le(r/R)^{c_{\rm mix}}\phi^\zeta_{G,p}[A]\phi^\zeta_{G,p}[B].
\]
The events need not be increasing.
\end{inp}

\begin{inp}[{One arm, \cite[Proposition~2.2, (2.4)]{duminil-copin-manolescu-2022}}]\label{inp:onearm}
There is $c>0$ such that at $p=\pc$, $\pi_1(r,R)\le C(r/R)^c$ for $1\le r\le R$. (The bound is stated for $1\le r\le R\le L(p)$, and the correlation length $L(\pc)$ is infinite for $q\in[1,4]$; our $A_1(r,R)$ is contained in their one-arm event of the annulus.)
\end{inp}

The continuum events are as in Section~\ref{ssec:continuum-setting}. On $G$, Lemma~\ref{lem:markov} lifts every $\lambda\in\Gamma_L$ to a unique loop $\lambda_\D$ in $\cl\D$ with $g_L\circ\lambda_\D=\lambda$, and the lifted collection $\Gamma_\D=\{\lambda_\D\}$ is a nested CLE$_\kappa$ in $\D$ independent of $L$. Let $\gamma^N_\D$ be the loop $\gamma$ of \cite{nqs-2023} for $\Gamma_\D$, $\gamma_N=g_L(\gamma^N_\D)$, and
\[
 \Erel_s=G\cap\bigl\{g_L(\partial\Fill(\gamma^N_\D))\cap\cl B_s\ne\varnothing\bigr\},\qquad s\in(0,\tfrac1{10}].
\]

\subsection{The continuum envelope}

\begin{lemma}[The fill-maximum and the loop of \cite{nqs-2023}]\label{lem:A0}
Almost surely, for $s\in(0,\frac1{10}]$:
\begin{enumerate}[label=(\alph*)]
\item $\Erel_s=G\cap\{\partial\Fill(\gamma_N)\cap\cl B_s\ne\varnothing\}$;
\item $E_s\subset\Erel_s$; hence $\Pp[E_s]\le\Pp[G]f(4s)$;
\item $\gamma=\gamma_N$, so $E_s=\Erel_s$ and $\Pp[E_s]\ge\Pp[G]f(s/3)$.
\end{enumerate}
Part (b) uses about $\gamma^N_\D$ only that it disconnects $0$ \cite[p.~15]{nqs-2023}.
\end{lemma}

\begin{proof}
(a) On $G$, $\cl B_s\subset\cl Q_{1/2}\subset D_L$ and $g_L(\partial\D)=\partial D_L$, so $g_L(\partial\Fill(\gamma^N_\D))\cap\cl B_s=g_L(\partial\Fill(\gamma^N_\D)\cap\D)\cap\cl B_s=\partial\Fill(\gamma_N)\cap\cl B_s$ by Proposition~\ref{prop:C5}(a).

(b) $\gamma_N\in\cC$ (Proposition~\ref{prop:C5}(b)), so $\Fill(\gamma_N)\subset\Fill(\gamma)$ (Lemma~\ref{lem:nested}). Since $0\notin\gamma_N$ by \ref{P1}(b) and $0\in\Fill(\gamma_N)$, the origin lies in a bounded component of $\C\setminus\gamma_N$, an open subset of $\Fill(\gamma_N)$; so $0\in\inter\Fill(\gamma_N)$. On $E_s$ there is $p\in\partial\Fill(\gamma)\cap\cl B_s$, and $p\notin\inter\Fill(\gamma)\supset\inter\Fill(\gamma_N)$. The connected set $\cl B_s$ meets $\inter\Fill(\gamma_N)$ and its complement, so it meets $\partial(\inter\Fill(\gamma_N))\subset\partial\Fill(\gamma_N)$. By (a) this is $\Erel_s$. The bound is Proposition~\ref{prop:value}.

(c) By Proposition~\ref{prop:N1}, $\gamma^N_\D$ is the fill-maximum of $\cC_\D$. Fill inclusions correspond under $g_L$ (Proposition~\ref{prop:C5}(b)), so $\gamma_N$ is the fill-maximum of $\cC$, which is $\gamma$. Apply (a) and Proposition~\ref{prop:value}.
\end{proof}

\begin{lemma}[Continuum envelope of the lattice event]\label{lem:A1}
For $\epsilon\in(0,\frac1{20}]$,
\[
 \limsup_{R\to\infty}\phi[\Elat_R(\epsilon)]\le\Pp[G]f(8\epsilon),\qquad
 \liminf_{R\to\infty}\phi[\Elat_R(\epsilon)]\ge\Pp[G]f(\epsilon/6).
\]
\end{lemma}

\begin{proof}
Proposition~\ref{prop:S} with $\epsilon''=2\epsilon$ (note $\sqrt2\epsilon<2\epsilon\le\frac1{10}$), then Lemma~\ref{lem:A0}(b) at $s=2\epsilon$. Proposition~\ref{prop:S} with $\epsilon'=\epsilon/2$, then Lemma~\ref{lem:A0}(c) at $s=\epsilon/2$.
\end{proof}

\subsection{Mixing in place of independence}

\begin{lemma}[Buffered product]\label{lem:A2}
There is $M_0=M_0(q)$, a power of $2$ with $M_0\ge8$, such that for $\sigma\in\{1,00,100\}$, $1\le a\le b$, $b'\ge M_0b$ and $R\ge b'$,
\[
 \phi[A_\sigma(a,b)\cap A_{11}(b',R)]\le2\,\phi[A_\sigma(a,b)]\,\pi(b',R).
\]
\end{lemma}

\begin{proof}
Every edge used by a primal arm across $(a,b)$ has both endpoints at sup-norm at most $b+1$. Every dual edge used by a dual arm joins dual vertices of sup-norm at most $b+1$, so the primal edge it crosses has both endpoints in $\Lam_{b+2}$. Hence $A_\sigma(a,b)$ depends on the edges of $\Lam_{b+2}$. An arm across $(b',R)$ runs from $x_0\in\Lam_{b'}$ to $x_1\notin\Lam_{b'}$ and on, so every vertex it visits has sup-norm greater than $b'-1$, and $A_{11}(b',R)$ depends only on edges with both endpoints outside $\Lam_{b'-1}$. The ratio $(b'-1)/(b+2)$ is at least $(M_0-1)/3$. Choose $M_0$ so that $(M_0-1)/3$ exceeds the threshold ``$R/r$ large enough'' of Input~\ref{inp:mix} and makes the factor $(r/R)^{c_{\rm mix}}$ at most $1$. Input~\ref{inp:mix} in $G=\Lam_N$ with free boundary conditions gives $\phi^0_{\Lam_N}[A\cap B]\le2\phi^0_{\Lam_N}[A]\phi^0_{\Lam_N}[B]$. Both events are cylinder events and $\phi^0_{\Lam_N}\to\phi$, so let $N\to\infty$.
\end{proof}

This replaces the sentence of \cite[p.~15]{nqs-2023} that the corresponding events are ``independent, since they involve disjoint subsets of vertices''. The same buffer is used in Lemma~\ref{lem:Q}(Q-e).

\subsection{Fixed-ratio envelopes}

\begin{proposition}[Fixed-ratio lower envelope]\label{prop:A3}
For $R\ge16$ and $3\le\epsilon R\le R/2-4$, $\phi[\Elat_R(\epsilon)]\le(1+C_4)C_3\,\pi(\epsilon R,R)$. Hence, for $\epsilon\in(0,\frac1{20}]$,
\[
 \liminf_{R\to\infty}\pi(\epsilon R,R)\ge c_5\,\Pp[G]\,f(\epsilon/6),\qquad c_5=((1+C_4)C_3)^{-1}.
\]
\end{proposition}

\begin{proof}
$\Elat_R\subset G_R\subset\{T=P\}\cup\{T=D\}$. By Lemma~\ref{lem:inc} with $s=\epsilon R$, $\phi[\Elat_R(\epsilon)]\le\pi(s+3,R/2)+\pi_{00}(s+3,R/2)\le(1+C_4)\pi(s+3,R/2)$ by (Q-g). Then (Q-f) with $r=s$, $r'=s+3\le2s$ and $R'=R/2$ gives $\pi(s+3,R/2)\le C_3\pi(s,R)$. Apply Lemma~\ref{lem:A1}.
\end{proof}

This is the analogue of \cite[(2.12)]{nqs-2023}.

\begin{proposition}[Fixed-ratio upper envelope]\label{prop:A4}
There are $\rho_0=\rho_0(q)\ge16M_0$ and $K_3=K_3(q)$ such that for every integer $i\ge2$, with $\rho=\rho_0$,
\[
 \limsup_{n\to\infty}\pi(n,\rho^in)\le K_3\,\Pp[G]\,f(4\rho^{1-i}).
\]
\end{proposition}

\begin{proof}
Fix $i\ge2$, $\rho\ge16M_0$ with also $\rho\ge10$ and $\rho^\beta\ge2$, real $n\ge2$, and put $R=2\rho^in$ and $\epsilon_i=\rho n/R=\rho^{1-i}/2$. Lemma~\ref{lem:dec} applies, since $\rho^in=R/2$ and $\rho n\ge n+4$; Lemma~\ref{lem:I11} applies, since $R\ge16$ and $n\le R/8$. Write $m_j=\rho^{j-1}n$.

\emph{Left side.} By Lemma~\ref{lem:I11}, $\phi[A_{11}(\Lam_n\to V_L)\cap G_R\cap\{T=P\}]\ge c_{11}\pi(n,R)\phi[G_R\cap\{T=P\}]$. By \ref{P4}, $\phi[G_R\cap\{T=P\}]\ge c_G=\Pp[G]/4$ for $R\ge R_G$; this uses Input~\ref{inp:D1}. By (Q-c), $\pi(n,2\rho^in)\ge c_1\pi(n,\rho^in)$.

\emph{The terms of Lemma~\ref{lem:dec}.}
\begin{itemize}
\item $\phi[\{0\leftrightarrow V_L\}\cap G_R]\le CR^{-c}$ (Input~\ref{inp:onearm}).
\item $\phi[\Elat_R(\epsilon_i)]$.
\item For $2\le j\le i$, $T_j=\phi[A_{100}(n+2,m_j-1)\cap A_{11}(m_j,\rho^in)]$. Monotonicity gives $A_{100}(n+2,m_j-1)\subset A_{100}(n+2,m_j/M_0)$, since $n+2\le\rho n/M_0\le m_j/M_0\le m_j-1$. Lemma~\ref{lem:A2} with $b=m_j/M_0$ and $b'=m_j$ gives $T_j\le2\pi_{100}(n+2,m_j/M_0)\pi(m_j,\rho^in)$. Lemma~\ref{lem:three} gives $\pi_{100}(n+2,m_j/M_0)\le C_\beta(3M_0n/m_j)^\beta\pi(n+2,m_j/M_0)$. Monotonicity and (Q-b) ($m_j/M_0\ge16n$) give $\pi(n+2,m_j/M_0)\le\pi(2n,m_j/M_0)\le c_1^{-1}\pi(n,m_j/M_0)$. Then $\log_2M_0$ applications of (Q-c), with all outer radii at least $2m_j/M_0\ge32n$, give $\pi(n,m_j/M_0)\le c_1^{-\log_2M_0}\pi(n,m_j)$. Finally (Q-d) ($4n\le m_j\le\rho^in/4$) gives $\pi(n,m_j)\pi(m_j,\rho^in)\le c_2^{-1}\pi(n,\rho^in)$. Together,
\[
 T_j\le K_1\rho^{-(j-1)\beta}\pi(n,\rho^in),\qquad K_1=2C_\beta(3M_0)^\beta c_1^{-1-\log_2M_0}c_2^{-1}.
\]
\item $T_{i+1}=\pi_{100}(n+2,\rho^in-1)$. By Lemma~\ref{lem:three}, then monotonicity and (Q-b), then (Q-f),
\[
 T_{i+1}\le C_\beta(6/\rho^i)^\beta\pi(n+2,\rho^in-1)\le C_\beta6^\beta\rho^{-i\beta}c_1^{-1}C_3\,\pi(n,\rho^in)=K_2\rho^{-i\beta}\pi(n,\rho^in).
\]
\end{itemize}

\emph{Combination.} $\sum_{j=2}^{i+1}\rho^{-(j-1)\beta}\le2\rho^{-\beta}$, so
\[
 c_{11}c_Gc_1\,\pi(n,\rho^in)\le CR^{-c}+\phi[\Elat_R(\epsilon_i)]+2(K_1+K_2)\rho^{-\beta}\pi(n,\rho^in).
\]
Choose $\rho_0\ge16M_0$, with $\rho_0\ge10$ and $\rho_0^\beta\ge2$, such that $2(K_1+K_2)\rho_0^{-\beta}\le\frac12c_{11}c_Gc_1$. With $K_3=2/(c_{11}c_Gc_1)$,
\[
 \pi(n,\rho_0^in)\le K_3\bigl[\phi[\Elat_{2\rho_0^in}(\epsilon_i)]+C(2\rho_0^in)^{-c}\bigr].
\]
Let $n\to\infty$; then $R\to\infty$ along the reals, which Proposition~\ref{prop:S} allows. Lemma~\ref{lem:A1} applies with $\epsilon=\epsilon_i\le\frac1{20}$ and gives the bound $K_3\Pp[G]f(8\epsilon_i)=K_3\Pp[G]f(4\rho_0^{1-i})$.
\end{proof}

\begin{remark}[Comparison with {\cite[proof of Theorem~2.4]{nqs-2023}}]\label{rem:nqsz-compare}
Proposition~\ref{prop:A4} is the upper-bound part of the proof of \cite[Theorem~2.4]{nqs-2023}, pp.~14--15. Their union bound becomes Lemma~\ref{lem:dec}; their term $\tilde f(Rn,R^in)$ becomes $\phi[\Elat_R(\epsilon_i)]$; their a-priori bounds (2.3) and (2.2) become Lemmas~\ref{lem:three} and~\ref{lem:Q}; and their independence becomes Lemma~\ref{lem:A2}. The term $\{0\leftrightarrow V_L\}$ is new: under $T=P$, $\Gamma_R$ need not exist. It is negligible because the ratio is fixed while $R\to\infty$.

In Lemma~\ref{lem:dec} the $j$-th term carries the two-arm event from radius $\rho^{j-1}n$, not from $\rho^jn$. This matters: in the chain of inequalities on p.~15 of \cite{nqs-2023}, the $j$-th product $\pi(n,R^{j-1}n)\,\pi(R^jn,R^in)$ is by quasi-multiplicativity of order $\pi(n,R^in)/\pi(R^{j-1}n,R^jn)=R^{\xi(6)+o(1)}\pi(n,R^in)$, so the third inequality there does not follow from their (2.2) as printed unless $\beta>\xi(6)$. Bounding the corresponding event by $\pi(R^{j-1}n,R^in)$ instead restores it, with a constant depending only on $c_2$ and $\beta$. The slip is harmless and Lemma~\ref{lem:dec} has the corrected form.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:main}}\label{ssec:proof-main}

The passage from fixed-ratio bounds to an exponent, uniformly in the inner radius, is the quasi-multiplicativity iteration of \cite[§5]{pei-2026-thermal}. The proof of \cite[Theorem~2.4]{nqs-2023} ends with ``applying repeatedly Lemma~2.1, combined with (2.10), (2.12) and (2.13)'' (p.~15); we write this step out. Fix $\eta\in(0,\xi/4)$, $\xi=\xi(\kappa)$. By Input~\ref{inp:nqsz} there is $r_\eta>0$ with $r^{\xi+\eta/4}\le f(r)\le r^{\xi-\eta/4}$ for $r\le r_\eta$.

\paragraph{(B-up).} Put $M=\rho_0^i$ with $i$ so large that $4\rho_0/M\le r_\eta$, $K_3(4\rho_0)^\xi M^{-\xi+\eta/4}\le\frac12M^{-\xi+\eta/2}$ and $C_2\le M^{\eta/4}$. By Proposition~\ref{prop:A4} (with $\Pp[G]\le1$) there is $n_0=n_0(M)$ with $\pi(n,Mn)\le M^{-\xi+\eta/2}$ for all real $n\ge n_0$; the strict slack makes the inequality eventual.

\emph{Large $r$.} For $r\ge n_0$ and $L\ge1$, (Q-e) applied $L-1$ times gives
\[
 \pi(r,M^Lr)\le C_2^{L-1}\prod_{l=1}^{L}\pi(M^{l-1}r,M^lr)\le(C_2M^{-\xi+\eta/2})^L\le M^{-(\xi-3\eta/4)L}.
\]
For $M^Lr\le R<M^{L+1}r$, monotonicity gives $\pi(r,R)\le\pi(r,M^Lr)\le M^{-(\xi-3\eta/4)L}$. This is at most $M^{-(\xi-\eta)(L+1)}\le(r/R)^{\xi-\eta}$ once $L\eta/4\ge\xi-\eta$, that is, for $R/r\ge M^{L_0+1}$ with $L_0=\lceil4\xi/\eta\rceil$.

\emph{Small $r$.} For $1\le r<n_0$ and $R\ge M^{L_0+1}n_0$, (Q-e) with intermediate radius $n_0$ gives
\[
 \pi(r,R)\le C_2\,\pi(r,n_0)\,\pi(n_0,R)\le C_2(n_0/R)^{\xi-\eta}.
\]
Since $r\ge1$, this is at most $(r/R)^{\xi-2\eta}$ as soon as $R^\eta\ge C_2n_0^\xi$.

Replacing $\eta$ by $\eta/2$ gives (B-up) with $K_\up=\max(M^{L_0+1}n_0,(C_2n_0^\xi)^{1/\eta})$ (for the halved $\eta$), uniformly in $r\ge1$.

\paragraph{(B-low).} By Proposition~\ref{prop:A3} with $\epsilon=1/M$, $\liminf_R\pi(R/M,R)\ge c_5\Pp[G](6M)^{-\xi-\eta/4}$ once $1/(6M)\le r_\eta$ and $1/M\le\frac1{20}$. Choose the integer $M\ge4$ so large that $c_5\Pp[G]6^{-\xi-\eta/4}M^{-\xi-\eta/4}\ge2M^{-\xi-\eta/2}$ and $c_2\ge M^{-\eta/4}$; this uses $\Pp[G]>0$ \ref{P5}. Then $\pi(n,Mn)\ge M^{-\xi-\eta/2}$ for all real $n\ge n_0'(M)$.

\emph{Large $r$.} For $r\ge n_0'$, (Q-d) applies at every intermediate radius, since $M\ge4$ gives $4M^{l-1}r\le M^lr\le M^Lr/4$ for $l<L$. So $\pi(r,M^Lr)\ge(c_2M^{-\xi-\eta/2})^L\ge M^{-(\xi+3\eta/4)L}$. For $M^Lr\le R<M^{L+1}r$,
\[
 \pi(r,R)\ge\pi(r,M^{L+1}r)\ge M^{-(\xi+3\eta/4)(L+1)}\ge M^{-(\xi+\eta)L}\ge(r/R)^{\xi+\eta}
\]
once $L\ge(4\xi+3\eta)/\eta$.

\emph{Small $r$.} For $1\le r<n_0'$ and $R\ge16n_0'$, use (Q-d) with intermediate radius $4n_0'$, monotonicity in $r$ and (Q-a) (with $r=1$, $K=4n_0'$):
\[
 \pi(r,R)\ge c_2\,\pi(1,4n_0')\,\pi(4n_0',R)\ge c_2c_0(4n_0')\,\pi(4n_0',R).
\]
The large-$r$ bound at $4n_0'$ then gives at least $(r/R)^{\xi+2\eta}$ for $R$ large.

Replacing $\eta$ by $\eta/2$ gives (B-low), uniformly in $r\ge1$. \qed

\subsection{Proofs of the corollaries}\label{ssec:corollaries}

\begin{proof}[Proof of Corollary~\ref{cor:dual}]
By (Q-g), $c_4\pi\le\pi_{00}\le C_4\pi$ with constants depending on $q$ only, and $\log c_4/\log(r/R)\to0$ uniformly.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:point}]
For $r\in[0,1)$, $\Lam_r=\{0\}$, so $\pi(0,R)$ is $\pi(r,R)$ at such $r$, and $\pi(0,R)\le\pi(1,R)$ by \eqref{eq:monotone}. Let $F$ be the event that all $12$ edges of $\Lam_1$ are open. On $A_{11}(1,R)\cap F$, let $U$ be the union of the edges of $\Lam_1$ and two edge-disjoint arms $\gamma_1,\gamma_2$ across $(1,R)$. Arm edges are not edges of $\Lam_1$, since $x_1\notin\Lam_1$. For every edge $e$, $U-e$ joins $0$ to $\Z^2\setminus\Lam_R$: if $e$ is an edge of $\Lam_1$, the $3\times3$ grid minus one edge is connected (every edge lies on a $4$-cycle) and $\gamma_1$ remains; if $e\in\gamma_k$, then $\Lam_1$ and $\gamma_{3-k}$ remain. Menger's theorem (Lemma~\ref{lem:menger}), applied in $\Lam_{R+1}$ with the outside contracted, gives two edge-disjoint open paths from $0$. Both events are increasing, so FKG and finite energy ($\phi[F]\ge c(q)>0$) give $\pi(0,R)\ge c\,\pi(1,R)$. Hence $\log\pi(0,R)/\log R=\log\pi(1,R)/\log R+o(1)\to-\xi(\kappa)$ by Theorem~\ref{thm:main} with $r=1$.
\end{proof}

This is the gluing step of Lemma~\ref{lem:Q}(Q-b), the technique of \cite[App.~A, p.~48]{nqs-2023} with the edge form of Menger's theorem.

\begin{proof}[Proof of Corollary~\ref{cor:values}]
$\kappa(1)=6$, $\kappa(2)=16/3$, $\kappa(3)=24/5$ and $\kappa(2+\sqrt3)=48/11$. Bisecting \eqref{eq:xi-equation} on $(0,1-2/\kappa)$ gives, for each of these $\kappa$, the two roots $1-\kappa/8$ and $\xi(\kappa)$: $0.25$ and $0.3566668367$ at $\kappa=6$; $0.2678678166$ and $1/3$ at $\kappa=16/3$; $0.2059232891$ and $0.4$ at $\kappa=24/5$; $0.1602191370$ (rounded; the table of \cite[p.~7]{nqs-2023} truncates, $0.1602191369\ldots$) and $0.4545\ldots$ at $\kappa=48/11$. These are the entries ``Our formula'' of that table.
\end{proof}

\begin{proof}[Check of Remark~\ref{rem:mono}]
The equation $\tan u=u$ on $(\pi,3\pi/2)$ has the root $u_0=4.493409457909$, so $\kappa_0=8\pi/u_0=5.5932452771$, and $q_0=4\cos^2(4\pi/\kappa_0)=1.5655327436$. Since $\kappa(q)$ is decreasing, $\kappa<\kappa_0$ if and only if $q>q_0$. Sample values of $\xi$ against $1-\kappa/8$ are consistent with the direction stated on p.~7 of \cite{nqs-2023}: $0.144$ against $0.475$ at $\kappa=4.2$; $0.289$ against $0.3125$ at $\kappa=5.5$; $0.30042$ against $0.30125$ at $\kappa=5.59$; $0.30173$ against $0.3$ at $\kappa=5.6$; $0.3567$ against $0.25$ at $\kappa=6$.
\end{proof}

\section{The frontier, the selection of \texorpdfstring{$\Gamma_R$}{Gamma\_R}, and the two inclusions}\label{sec:lattice}

This section is deterministic. It defines the frontier of a loop, selects $\Gamma_R$, and proves the inclusions Lemma~\ref{lem:inc} and Lemma~\ref{lem:dec}. The main tool is the edge form of Menger's theorem.

\begin{lemma}[Menger's theorem, edge form]\label{lem:menger}
Let $G$ be a finite multigraph and $a\ne z$ two vertices. The maximal number of pairwise edge-disjoint $a$--$z$ paths equals the minimal number of edges whose removal disconnects $a$ from $z$.
\end{lemma}

This is the max-flow min-cut theorem with unit capacities \cite[§3.1, p.~76]{lyons-peres-2026}, together with the integrality of a maximal flow \cite[Exercise~3.15, p.~93]{lyons-peres-2026} and the decomposition of an integral unit-capacity flow into edge-disjoint paths. For finite sets $A,Z$ of vertices we apply it after contracting $A$ to $a$ and $Z$ to $z$.

\subsection{Cut duality}

\begin{lemma}[Cut duality]\label{lem:cutdual}
Let $\omega$ be a configuration, $s\ge0$, $K_0=\Lam_{s+2}$ and $Y\subset\Z^2\setminus K_0$. Assume that there are no two edge-disjoint open paths from $K_0$ to $Y$, and that every open path starting in $K_0$ and not visiting $Y$ stays in a fixed finite set (this holds if $Y$ contains all vertices outside a box, or if $K_0\subset\inter\ell$ and $Y\supset V_\ell$ for a type-$P$ loop $\ell$). Then there are a dual cluster $C^\circ$ of $\omega$ and a closed dual walk $W^*$ such that:
\begin{enumerate}[label=(\alph*)]
\item every edge of $W^*$ is an edge of $C^\circ$, except possibly one dual edge $g^*$, traversed once, where $g$ is open and both endpoints of $g^*$ lie in $C^\circ$;
\item $\wind(W^*,x)\ne0$ for every $x\in\cl Q_s$; hence every $x\in\cl Q_s$ lies in a bounded component of $\R^2\setminus(S_{C^\circ}\cup g^*)$;
\item the vertices of $W^*$ lie on the outer side of, and adjacent to, the outer boundary loop $\lambda_K$ of the $\omega'$-cluster $K$ of $K_0$, where $\omega'$ is $\omega$ with $g$ closed and every edge of $\Lam_{s+2}$ opened; and $K\cap Y=\varnothing$.
\end{enumerate}
The dual statement holds with primal and dual exchanged: $K_0=\Lam^*_{s+2}$, an open cluster $C$, and a closed primal walk $W$ whose edges are open except possibly one closed edge $h$ with both endpoints in $C$, traversed once.
\end{lemma}

\begin{proof}
Let $N$ be such that all open paths from $K_0$ not visiting $Y$ stay in $\Lam_{N-1}$. Apply Lemma~\ref{lem:menger} to the open edges of $\Lam_N$ with $K_0$ and $Y\cap\Lam_N$ contracted (when $Y=V_\ell$, to the open edges of $G_\ell$; then $g\in G_\ell$). At most one open edge $g$ disconnects $K_0$ from $Y$ in the open graph. If no edge is needed ($K_0$ is not joined to $Y$ at all, even with the edges of $K_0$ opened), take no $g$; otherwise take $g$ with one endpoint joined to $K_0$ in $\omega'$ and the other not (if both endpoints were joined, $g$ would not be needed). Opening the edges of $K_0$ creates no connection from $K_0$ to $Y$: an $\omega'$-open path from $K_0$ to $Y$, cut at its last vertex in $K_0$, is an $\omega$-open path avoiding $g$. So the $\omega'$-cluster $K$ of $K_0$ is finite and disjoint from $Y$. Let $\lambda_K$ be its outer boundary loop (type $P$, \ref{L4}) and $W^*$ the dual walk along $\lambda_K$ (\ref{L2}), a closed walk of $\omega'$-dual-open edges. The $\omega'$-dual-open edges are the $\omega$-dual-open ones, minus the duals of edges of $K_0$ (which $W^*$ does not use, since they lie inside the territory of $K$), plus $g^*$. $\lambda_K$ passes $m_g$ only on the side of the endpoint of $g$ that lies in $K$, so $W^*$ traverses $g^*$ at most once, and $W^*\setminus g^*$ is connected: all vertices of $W^*$ are in one $\omega$-dual cluster $C^\circ$. This gives (a) and (c).

For (b): the edges of $\Lam_{s+2}$ are $\omega'$-open, so $S_K$ contains the boundary of the square $[-t,t]^2$, $t=\lfloor s+2\rfloor\ge s+1$, and $\lambda_K\subset U(K)$ (\ref{L4}) lies outside it, at sup-distance more than $1$ from $\cl Q_s$. Pair each arc of $\lambda_K$ in a tile $T$ with the piece of $W^*$ in $T$ (a dual corner of $T$, or the dual diagonal of $T$ when $\lambda_K$ runs along it). $T$ is convex of sup-diameter $1$, so the straight-line homotopy from $\lambda_K$ to $W^*$ moves points by sup-distance at most $1$ and avoids $\cl Q_s$. Hence $\wind(W^*,x)=\wind(\lambda_K,x)=\pm1$ for $x\in\cl Q_s$: the square is connected, disjoint from $\lambda_K$, and contains points of $K$, so it lies in $\inter\lambda_K$. The drawing of $W^*$ lies in $S_{C^\circ}\cup g^*$, so $x$ is not in the unbounded component of $\R^2\setminus(S_{C^\circ}\cup g^*)$.
\end{proof}

\subsection{The frontier of a loop}\label{ssec:frontier}

Let $C^*$ be a finite dual cluster of $\omega$, $S^*=S_{C^*}$, $\Gamma$ its outer boundary loop (type $D$), and $P$ the primal cluster adjacent to $\Gamma$ outside. Let $H=(\Z^2,\{g:g^*\text{ is not an edge of }C^*\})$, the graph of primal edges of any state that do not cross $C^*$, and $H_\infty$ its subgraph on the primal vertices of $U(C^*)$; by \ref{L5} it is the infinite component of $H$. A \emph{bridge} is an edge of $H_\infty$ whose removal disconnects $H_\infty$; its \emph{pocket} is the finite side.

\begin{lemma}[Bridges]\label{lem:bridges}
An edge $g$ of $H_\infty$ is a bridge if and only if both endpoints of $g^*$ lie in $C^*$. Every bridge is open, and the bridges are exactly the open edges along both sides of which $\Gamma$ runs.
\end{lemma}

\begin{proof}
If both endpoints of $g^*$ lie in $C^*$, a path of $C^*$ joining them closes, with $g^*$, a dual cycle that crosses $H$ only at $g$ and separates the endpoints of $g$ (Jordan): $g$ is a bridge. If an endpoint $f$ of $g^*$ is not in $C^*$, no dual edge at $f$ is in $C^*$, so the four edges around $f$ form a $4$-cycle of $H$ through $g$, which lies in $H_\infty$ with $g$: $g$ is not a bridge. A bridge $g$ has $g^*$ with both endpoints in $C^*$ but $g^*$ not in $C^*$, so $g^*$ is dual-closed and $g$ is open. At $m_g$, with $g$ open, the two strands run along $g$, each between $g$ and one face $f_i$; such a strand separates the cluster $P_g$ of $g$ from the dual cluster of $f_i$. If both $f_i$ are in $C^*$ and $g\in H_\infty$, then $P_g$ is in $U(C^*)$, and the only loop separating a cluster of $U(C^*)$ from $C^*$ is $\Gamma$ (the other loops adjacent to $C^*$ bound holes), so $\Gamma$ runs along both sides of $g$. The converse is the same reading backwards: the endpoints of $g$ are adjacent to $\Gamma$ outside, hence in $U(C^*)$.
\end{proof}

\begin{definition}[Frontier]\label{def:frontier}
Let $\omega_2$ be $\omega$ with every bridge closed, and $C_2^*$ the union of $C^*$ and the duals of the bridges. The duals of the closed bridges join two vertices of $C^*$, so $C_2^*$ is a dual cluster of $\omega_2$ with vertex set $V(C^*)$. The \emph{frontier loop} $\ff\Gamma$ is the outer boundary loop of $C_2^*$ in $\omega_2$ (type $D$). The \emph{frontier vertices} $V(\ff\Gamma)$ are the primal vertices adjacent to $\ff\Gamma$ on its outer side, and the \emph{frontier walk} is the primal walk along $\ff\Gamma$ (\ref{L2} in $\omega_2$). The \emph{filled frontier} is $F(\Gamma)=\cl(\inter\ff\Gamma)$, and ``$\ff\Gamma$ disconnects $0$'' means $0\in\inter\ff\Gamma$. For a type-$P$ loop $\Gamma$, the outer boundary of a finite primal cluster $C$, everything is dual: the dual bridges are the dual edges $g^*$ of the dual analogue of $H_\infty$ with both endpoints of $g$ in $C$ ($g$ closed), $\omega_2$ opens them, $\ff\Gamma$ is the outer boundary of $C$ together with the dual-bridge edges in $\omega_2$, and the frontier walk is a closed walk of dual-open edges.
\end{definition}

\begin{lemma}[The frontier]\label{lem:frontier}
In the setting above, with $S_2=S_{C_2^*}$ and $U_2$ the unbounded component of $\R^2\setminus S_2$:
\begin{enumerate}[label=(F\arabic*),leftmargin=2.6em]
\setcounter{enumi}{1}
\item The frontier walk is a closed trail (no edge twice) of edges that are open in $\omega_2$, hence in $\omega$. Each primal vertex $x$ is passed by it at most twice; if twice, all four edges at $x$ are open and the two passes use the two pairs of consecutive edges around two opposite corners of $x$, at dual vertices of $C^*$ (a \emph{vertex pinch}). Every point of $\ff\Gamma$ is within sup-distance $1$ of $V(\ff\Gamma)$, and conversely.
\item A primal vertex $x$ lies in $\inter\ff\Gamma$ if and only if $x$ is not joined to $\infty$ by two edge-disjoint paths of $H$; equivalently, if and only if $x$ is in a hole of $C^*$ or is separated from $\infty$ in $H_\infty$ by a bridge. In particular $\ff\Gamma$ disconnects $0$ if and only if there are no two edge-disjoint lattice paths from $0$ to $\infty$ that do not cross $C^*$. More generally, every point of $\R^2$ outside $U_2$ lies in $\inter\ff\Gamma$ (the set $\R^2\setminus U_2$ is connected, disjoint from $\ff\Gamma\subset U_2$, and contains $C^*$).
\item \emph{(Relative frontier.)} Let $\ell$ be a type-$P$ loop with $\Gamma$ strictly inside $\ell$. For a primal vertex $x\in\inter\ell$: $x$ is joined to $\infty$ by two edge-disjoint paths of $H$ if and only if it is joined to $V_\ell$ by two edge-disjoint paths of $H$ using only edges of $G_\ell$.
\item \emph{($\ff\Gamma$ is a function of $\Gamma$.)} $\ff\Gamma$ is obtained from $\Gamma$ by switching, at the midpoint $m_e$ of every bridge $e$, the pairing from ``along $e$'' to ``across $e$'', and keeping the component that passes the non-bridge medial vertices of $\Gamma$ on its outer part. In particular $\ff\Gamma$ depends only on $\Gamma$ (its medial edges and pairings). Moreover $\ff\Gamma\subset\Gamma\cup\bigcup_{e\text{ bridge}}T_e$, $\ff\Gamma\cap\inter\Gamma=\varnothing$, $\inter\Gamma\subset\inter\ff\Gamma$, and $V(\ff\Gamma)\subset V(\Gamma)$.
\item \emph{(Nesting.)} (a) Let $\hat\omega$ be $\omega$ with every open edge whose midpoint is visited twice by one type-$D$ loop closed, and every closed edge whose midpoint is visited twice by one type-$P$ loop opened. The frontier loops of all loops of $\omega$ are loops of $\hat\omega$. Hence frontier loops of distinct loops are disjoint, and their filled frontiers are nested or disjoint. (b) If $\Gamma$ is strictly inside a loop $\Lambda$ of $\omega$, then $\ff\Gamma\subset\inter\Lambda$ and $F(\Gamma)\subset\inter\Lambda\subset F(\Lambda)$.
\item \emph{(Witness paths.)} If $C^*\subset Q_{M-1}$ and $x$ is joined to $\Z^2\setminus\Lam_M$ by two edge-disjoint primal paths none of whose edges crosses an edge of $C^*$ (for instance, paths disjoint from $\Gamma\cup\inter\Gamma$), then $x\notin\inter\ff\Gamma$.
\end{enumerate}
\end{lemma}

The numbering starts at (F2) because Lemma~\ref{lem:bridges} is (F1).

\begin{proof}
\emph{(F3).} By \ref{L4} for $C_2^*$ in $\omega_2$, $x\notin\inter\ff\Gamma$ if and only if $x\in U_2$. If $x$ is in a hole of $C^*$, then $x\notin U(C^*)\supset U_2$ and $x$ has no path to $\infty$ in $H$. If $x\in H_\infty$ is behind a bridge $e$, the dual cycle through $e^*$ encloses $x$, so $x\notin U_2$, and every path of $H$ from $x$ to $\infty$ uses $e$. If $x\in H_\infty$ is behind no bridge, a self-avoiding path of $H_\infty$ from $x$ to $\infty$ uses no bridge (it could not come back across it), so its drawing avoids $S_2$ and $x\in U_2$; and no single edge separates $x$ from $\infty$ in $H_\infty$ (a separating edge of $H_\infty$ is a bridge), so by Lemma~\ref{lem:menger} (in $\Lam_N$, $N$ large, with the outside contracted; $\Z^2\setminus\Lam_{N-1}$ is $2$-edge-connected to $\infty$) $x$ has two edge-disjoint paths to $\infty$ in $H$.

\emph{(F2).} If an edge $g$ is traversed twice by the frontier walk, $\ff\Gamma$ runs along both sides of $g$, so both faces of $g$ are in $C_2^*$ and $g$ is $\omega_2$-open. Then $g$ is $\omega$-open with both endpoints of $g^*$ in $C^*$, and its endpoints are in $U_2\subset U(C^*)$, so $g$ is a bridge (Lemma~\ref{lem:bridges}) and closed in $\omega_2$: a contradiction. Around $x$ the corners (sides of the face of $x$) form runs separated by the open edges of $x$; consecutive corners across a closed edge are passed by the same strand, which crosses that closed edge. Each pass of the frontier walk through $x$ covers one run and enters and leaves by the two open edges bounding it (states in $\omega_2$). Two passes cannot cover runs sharing an open edge, since that edge would be used twice. With four open edges this allows at most two passes, at two opposite single-corner runs; with two or three open edges any two runs share an open edge, so at most one pass; with one open edge the only run is bounded by that edge on both sides, which is excluded in the same way; with none, $x$ is an isolated $\omega_2$-cluster whose loop is of type $P$, not $\ff\Gamma$. The distance statement: a point of $\ff\Gamma$ in a tile and the primal corner of that tile on the outer side are at sup-distance at most $1$.

\emph{(F4).} Let $x\in\inter\ell$. ``$\Rightarrow$'': a path of $H$ from $x$ to $\infty$ crosses $\ell$ through an edge whose inner endpoint is in $V_\ell$ (Section~\ref{ssec:loops}); cut both paths at their first vertex of $V_\ell$. ``$\Leftarrow$'': suppose one edge $h$ separates $x$ from $\infty$ in $H$. Each $y\in V_\ell$ is behind no bridge of $C^*$: the primal walk along $\ell$ (inner side) joins all of $V_\ell$ by edges along which $\ell$ runs, and a bridge of $C^*$ has both faces in $C^*\subset\inter\ell$, so it is not such an edge; some closed edge crosses $\ell$ from $V_\ell$ to the outside ($\ell$ bounds the primal cluster inside it); and outside $\ell$ every vertex is joined to $\infty$ in $H$. So the side of $h$ containing $x$ contains no vertex of $V_\ell$, contradicting the two edge-disjoint paths from $x$ to $V_\ell$.

\emph{(F5).} $\omega_2$ and $\omega$ differ only at the bridges. At $m_e$ for a bridge $e$ both strands are $\Gamma$'s (Lemma~\ref{lem:bridges}); in $\omega_2$ they run across $e$. A loop is determined by the pairings at the medial vertices it visits, so the loops of $\omega_2$ through $\Gamma$'s medial edges are obtained by these switches, and the outer boundary of $C_2^*$ is the one through $\Gamma$'s medial vertices that are not inside a pocket. The arcs outside the switched tiles are unchanged (tile drawings are local, \ref{L1}), so $\ff\Gamma\subset\Gamma\cup\bigcup T_e$. Inside $T_e$ the new arcs lie in the middle region of the $\omega$-tile, which is outside $\Gamma$, so $\ff\Gamma\cap\inter\Gamma=\varnothing$; $C^*\subset\inter\Gamma\cap\inter\ff\Gamma$ and $\inter\Gamma$ is connected and disjoint from $\ff\Gamma$, so $\inter\Gamma\subset\inter\ff\Gamma$. A frontier vertex is a primal corner of a tile crossed by $\ff\Gamma$, hence adjacent to $\Gamma$. The bridges are the double visits of $\Gamma$ at open edges (Lemma~\ref{lem:bridges}), a property of $\Gamma$ alone.

\emph{(F6).} (a) At a medial vertex visited by $\Gamma$, $\hat\omega$ and $\omega_2(\Gamma)$ agree: both switch exactly the open edges visited twice by $\Gamma$ (if $\Gamma$ is type $D$) or the closed edges visited twice by $\Gamma$ (type $P$), and neither switches a vertex visited by two different loops. So $\ff\Gamma$ is a loop of $\hat\omega$. Distinct $\hat\omega$-loops are disjoint, and frontier loops of distinct loops are distinct $\hat\omega$-loops, since their medial edges lie in disjoint sets (F5). Disjoint Jordan curves have nested or disjoint closed interiors. (b) The arcs in a bridge tile $T_e$ of $\Gamma$ belong to $\Gamma$, so $\Lambda\cap T_e=\varnothing$; each $T_e$ is connected and meets $\Gamma\subset\inter\Lambda$, so $T_e\subset\inter\Lambda$. With $\Gamma\subset\inter\Lambda$ and (F5), $\ff\Gamma\subset\inter\Lambda$, and then $F(\Gamma)\subset\inter\Lambda\subset\inter\ff\Lambda\subset F(\Lambda)$ by (F5) for $\Lambda$.

\emph{(F7).} Extend both paths edge-disjointly to $\infty$ outside $\Lam_{M-1}$; they are paths of $H$; apply (F3).
\end{proof}

\begin{remark}[What the frontier adds]\label{rem:frontier-adds}
For the loop $\Gamma$ itself, four crossings of an annulus give in general only the alternating event $1010$: two arms along two strands bounding the same outer sector can share an edge, a bridge across the sector. Closing the bridges makes the frontier walk a trail, which produces two edge-disjoint primal arms in each outer sector (Lemma~\ref{lem:N}). Conversely, the dual walk along $\ff\Gamma$ may use bridge duals, which are dual-closed in $\omega$; this is why Lemma~\ref{lem:N} needs a pocket surgery (Lemma~\ref{lem:PS}).
\end{remark}

\begin{lemma}[Pockets]\label{lem:pockets}
Let $e=(u,v)$ be a bridge of $C^*$ with $v$ in the pocket, and $O_e$ the component of $\R^2\setminus(S^*\cup e^*)$ containing $v$.
\begin{enumerate}[label=(O\arabic*),leftmargin=2.6em]
\item $O_e$ is bounded and simply connected, $\partial O_e\subset S^*\cup e^*$, and $e^*$ lies on $\partial O_e$ with $O_e$ on exactly one side. The boundary traversal of the polygonal domain $O_e$ is a closed dual walk passing $e^*$ once; removing that passage leaves a dual walk from one endpoint of $e^*$ to the other all of whose edges are edges of $C^*$.
\item $\cl O_e\cap U_2=\varnothing$; in particular $\cl O_e\cap\ff\Gamma=\varnothing$.
\item If $e_1\ne e_2$ are bridges with an endpoint in $U_2$ (\emph{top-level}), then $O_{e_1}\cap O_{e_2}=\varnothing$. A primal path from a vertex of $O_e$ whose edges are open, do not include $e$, and whose drawing does not leave $\R^2\setminus(S^*\cup e^*)$, stays in $O_e$; in particular an open path that does not use $e$ stays in $O_e$ (open edges never cross $S^*$, and only $e$ crosses $e^*$).
\end{enumerate}
\end{lemma}

\begin{proof}
(O1) By \ref{L5}, $O_e$ corresponds to the pocket side of $e$, so it is bounded; a bounded complementary component of a connected compact set is simply connected. Near the midpoint of $e^*$, the side of $v$ is in $O_e$ and the side of $u$ is joined to $\infty$ in $H-e$, so it is not in $O_e$. $\partial O_e$ contains no other bridge dual, since $S^*\cup e^*$ contains none. (O2) $S^*\cup e^*\subset S_2$, so $U_2$ lies in the unbounded component of $\R^2\setminus(S^*\cup e^*)$, and $\partial O_e\subset S_2$ is disjoint from $U_2$. Also $\ff\Gamma\subset U_2$: it is disjoint from $S_2$ and adjacent to the primal vertices of $U_2$. (O3) $u_2\in U_2$ is not in $O_{e_1}$, and $e_2$ joins $u_2$ to $v_2$ without crossing $S^*\cup e_1^*$, so $v_2\notin O_{e_1}$. $O_{e_1}$ is connected and disjoint from $e_2^*$, so it lies in one component of $U(C^*)\setminus e_2^*$; if it lay in $O_{e_2}$, then $v_1\in O_{e_2}$ while $u_1\notin O_{e_2}$, although $e_1$ joins them without crossing $S^*\cup e_2^*$.
\end{proof}

The dual forms of Lemmas~\ref{lem:bridges}--\ref{lem:pockets}, for type-$P$ loops, are the same statements with primal and dual exchanged.

\subsection{Selection of \texorpdfstring{$\Gamma_R$}{Gamma\_R}}

\begin{lemma}[Selection]\label{lem:selection}
Let $\ell$ be a loop of $\omega$ surrounding $0$, and $\cC(\ell)$ the set of loops $\Gamma$ strictly inside $\ell$ with $0\in\inter\ff\Gamma$.
\begin{enumerate}[label=(\alph*)]
\item If $\cC(\ell)\ne\varnothing$, it has a unique element $\Gamma_\ell$ with $F(\Gamma)\subset F(\Gamma_\ell)$ for all $\Gamma\in\cC(\ell)$, and $\Gamma_\ell$ is a child of $\ell$. Put $\Gamma_R=\Gamma_{L_R}$.
\item If $T=P$ and $\cC(L_R)=\varnothing$, then $0\in\cP$, that is, $0\leftrightarrow V_L$.
\item $\ff\Gamma_R\subset\inter L_R$, and every vertex of $V_L$ lies outside $\ff\Gamma_R$ (when $T=P$; dually for $T=D$).
\item On $G_R$ and given $L_R=\ell$, $\Gamma_R$ and $\ff\Gamma_R$ are functions of $\omega$ restricted to $G_\ell$.
\item When $T=P$, the children of $L_R$ are the inner boundaries of $\cP$, all of type $D$ with $\cP$ adjacent outside; $\Gamma_R$ is one of them, its frontier walk lies in $\cP$, and its frontier vertices are joined to $V_L$ inside $\cP$. When $T=D$, dually.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The elements of $\cC(\ell)$ are finitely many and their filled frontiers contain $0$, so by (F6a) they are totally ordered by inclusion, strictly (distinct loops have disjoint frontier loops). If $\Gamma_\ell$ were inside a loop $\Lambda$ strictly inside $\ell$, then $F(\Gamma_\ell)\subsetneq F(\Lambda)$ by (F6b) and $\Lambda\in\cC(\ell)$, contradicting maximality. (b) If $0\notin\cP$, the outer boundary $\lambda$ of the cluster of $0$ is a type-$P$ loop strictly inside $L_R$. The region between $L_R$ and its children is the territory of $\cP$, so $\lambda$, not being a child (children are inner boundaries of $\cP$, of type $D$), lies inside a child $\Gamma_j$; then $0\in\inter\Gamma_j\subset\inter\ff\Gamma_j$ (F5) and $\Gamma_j\in\cC$. (c) (F6b) with $\Lambda=L_R$; for $y\in V_L$, the argument of (F4) shows that $y$ is behind no bridge of $C^*_R$, and $y$ is not in a hole of $C^*_R$ since $y$ is outside $\Gamma_R$; so $y\notin\inter\ff\Gamma_R$ by (F3). (d) The loops inside $\ell$ are determined by $\omega$ on $G_\ell$ (Lemma~\ref{lem:refloop}), and $\ff\Gamma$ by $\Gamma$ (F5). (e) By \ref{L3} and the definition of children.
\end{proof}

Under $T=D$, $\Gamma_R$ always exists: the primal cluster of $0$ lies inside $L_R$, and its outer boundary, a type-$P$ loop, is a child of $L_R$ or lies inside one, so $0$ is inside a child.

\subsection{The two inclusions}

\begin{lemma}[Inclusion]\label{lem:inc}
For $R\ge16$ and $1\le s\le R/2-4$,
\begin{align*}
 \Elat_R(s/R)\cap\{T=P\}&\subset A_{11}(\Lam_{s+3}\to V_L)\subset A_{11}(s+3,R/2),\\
 \Elat_R(s/R)\cap\{T=D\}&\subset A_{00}(\Lam^*_{s+3}\to V^*_L)\subset A_{00}(s+3,R/2).
\end{align*}
Hence $\phi[\Elat_R(\epsilon)]\le\pi(\epsilon R+3,R/2)+\pi_{00}(\epsilon R+3,R/2)\le C\pi(\epsilon R,R)$.
\end{lemma}

Here $A_{11}(\Lam_n\to V_L)$ may equivalently ask for two such paths in $G_{L_R}$, by truncation at the first visit to $V_L$. For the last bound: if $s\le R/8$, then $\pi(s+3,R/2)\le\pi(4s,R/2)\le C_3^2\pi(s,R)$ by \eqref{eq:monotone} and (Q-f) twice; if $s>R/8$, then $\pi(s,R)\ge c_0(8)$ by (Q-a); then use (Q-g).

\begin{proof}
We treat $T=P$; for $T=D$ exchange primal and dual and use the dual form of Lemma~\ref{lem:cutdual}. Let $\ell=L_R$. $\ff\Gamma_R$ meets $\cl Q_s$ at a point $p$, and the primal corner on the outer side of the tile containing $p$ is a frontier vertex $x$ with $|x|\le s+1$ (F2). Suppose there are no two edge-disjoint open paths from $\Lam_{s+3}$ to $V_L$. Open paths from $\Lam_{s+3}\subset\inter\ell$ never cross $\ell$, so they stay in a finite set, and Lemma~\ref{lem:cutdual} with $s+1$ in place of $s$ gives $C^\circ$ and $g$ such that every point of $\cl Q_{s+1}$, in particular $x$ and $0$, lies in a bounded component of $\R^2\setminus(S_{C^\circ}\cup g^*)$. The vertices of $W^*$ are adjacent to $\lambda_K$, which is an $\omega'$-loop distinct from $\ell$ ($\ell$ is an $\omega'$-loop because $\omega'$ changes edges of $G_\ell$ only, and its inner cluster contains $V_L$, which is disjoint from $K$). $\lambda_K$ meets $\inter\ell$, so $\lambda_K\subset\inter\ell$, and the vertices of $W^*$ are inside $\ell$ (their faces avoid $\omega'$-loops). So $C^\circ\subset\inter\ell$, since dual-open paths do not cross $\ell$. Let $\Gamma^\circ$ be the outer boundary of $C^\circ$, a type-$D$ loop strictly inside $\ell$. Then $x,0\in\inter\ff{\Gamma^\circ}$: if there is no $g$, $x$ and $0$ are outside $U(C^\circ)$; if $g$ is a bridge of $C^\circ$, then $S_{C^\circ}\cup g^*\subset S_2(C^\circ)$; if $g$ is not a bridge, $g$ lies in a hole of $C^\circ$ and $S_{C^\circ}\cup g^*$ has the same unbounded complementary component as $S_{C^\circ}$. In all cases $x$ and $0$ lie outside $U_2(C^\circ)$, and the last sentence of (F3) gives $x,0\in\inter\ff{\Gamma^\circ}$. (In the dual proof for $T=D$ the point $0$ is a primal vertex, not a vertex of the relevant lattice; the last sentence of (F3) covers it.) So $\Gamma^\circ\in\cC(\ell)$, and by Lemma~\ref{lem:selection} $F(\Gamma^\circ)\subset F(\Gamma_R)$, so $x\in F(\Gamma_R)$. Since $x$ is a primal vertex not on $\ff\Gamma_R$, $x\in\inter\ff\Gamma_R$, contradicting $x\in V(\ff\Gamma_R)\subset\ext\ff\Gamma_R$. The second inclusion holds because $V_L\cap\Lam_{R/2+1}=\varnothing$ (Section~\ref{ssec:loops}).
\end{proof}

\begin{lemma}[Decomposition]\label{lem:dec}
Let $\rho>1$, $i\ge1$ and $n\ge1$ with $\rho^in\le R/2$ and $\rho n\ge n+4$. Then
\begin{multline*}
 A_{11}(\Lam_n\to V_L)\cap G_R\cap\{T=P\}\subset\{0\leftrightarrow V_L\}\cup\Elat_R(\rho n/R)\\
 \cup\bigcup_{j=2}^{i}\bigl[A_{100}(n+2,\rho^{j-1}n-1)\cap A_{11}(\rho^{j-1}n,\rho^in)\bigr]\cup A_{100}(n+2,\rho^in-1).
\end{multline*}
Dually, $A_{00}(\Lam^*_n\to V^*_L)\cap G_R\cap\{T=D\}\subset\Elat_R(\rho n/R)\cup\bigcup_{j=2}^{i}[A_{011}(n+2,\rho^{j-1}n-1)\cap A_{00}(\rho^{j-1}n,\rho^in)]\cup A_{011}(n+2,\rho^in-1)$.
\end{lemma}

\begin{proof}
If $\Gamma_R$ does not exist, $0\leftrightarrow V_L$ (Lemma~\ref{lem:selection}(b)). Otherwise let $j_0=\min\{j\in\{1,\ldots,i\}:\ff\Gamma_R\cap\cl Q_{\rho^jn}\ne\varnothing\}$, with $j_0=\infty$ if there is none. The case $j_0=1$ is $\Elat_R(\rho n/R)$. Otherwise put $m=\rho^{j_0-1}n$ if $j_0\le i$ and $m=\rho^in$ if $j_0=\infty$. Then $\cl Q_m\cap\ff\Gamma_R=\varnothing$ and $0\in\inter\ff\Gamma_R$, so $\cl Q_m\subset\inter\ff\Gamma_R$, and no primal vertex of $\Lam_m$ is in $U_2$ (F3). The two arms, edge-disjoint open paths $\gamma_1,\gamma_2$ from $s_1,s_2\in\Lam_n$ to $V_L\subset U_2$ (Lemma~\ref{lem:selection}(c)), both start outside $U_2$ and end in $U_2$. An open edge from a vertex outside $U_2$ to one in $U_2$ crosses $S_2\setminus S^*$, so it is a bridge $e_k=(v_k,u_k)$ with $u_k\in U_2$ (top-level). Let $\gamma'_k$ be $\gamma_k$ up to its first such edge $e_k$, ending at $u_k$. By (O3), $\gamma'_k\setminus\{u_k\}\subset O_{e_k}$. If $e_1=e_2$, both arms use it, which is excluded; so $e_1\ne e_2$ and $O_{e_1}\cap O_{e_2}=\varnothing$ (O3). Also $u_k\in U_2$, so $u_k\notin\Lam_m$.
\begin{itemize}
\item $A_1(n,m)$: $\gamma'_1$ is an open path from $\Lam_n$ to $u_1\notin\Lam_m$.
\item $A_{00}(n+2,m-1)$: if not, the dual form of Lemma~\ref{lem:cutdual} (with $K_0=\Lam^*_{n+2}$ and target the dual vertices outside $\Lam^*_{m-1}$; dual-open paths from $K_0$ stay bounded) gives a closed primal walk $W$, open except possibly one closed edge $h$ traversed once, with $\wind(W,x)\ne0$ for $x\in\cl Q_n$, and with vertices adjacent to the outer boundary of a dual cluster contained in $\Lam^*_{m-1}$. So $W\subset\Lam_m$ and $W$ does not contain $e_1,e_2$ ($u_k\notin\Lam_m$). $\gamma'_k$ joins $s_k$ (winding $\ne0$) to $u_k$ (outside the square $\cl Q_m\supset W$, winding $0$), so it meets $W$ at a vertex $y_k\ne u_k$, and $y_k\in O_{e_k}$. $W$ minus $h$ is an open walk containing $y_1$ and $y_2$ and not using $e_1$; by (O3) it stays in $O_{e_1}$, so $y_2\in O_{e_1}\cap O_{e_2}=\varnothing$: a contradiction.
\item $A_{11}(m,\rho^in)$ for $j_0\le i$: sub-paths of $\gamma_1,\gamma_2$ ($V_L$ lies outside $\Lam_{R/2}\supset\Lam_{\rho^in}$).
\end{itemize}
Since $A_1(n,m)\subset A_1(n+2,m-1)$, we get $A_{100}(n+2,m-1)=A_1(n+2,m-1)\cap A_{00}(n+2,m-1)$. For $2\le j_0\le i$ this is the term $j=j_0$; for $j_0=\infty$ it is the last term. The dual statement is the same proof with primal and dual exchanged.
\end{proof}

\section{Plane topology and the six-arm inclusions}\label{sec:topology}

The probabilistic input for Proposition~\ref{prop:S} is a six-arm bound. To use it we must turn four crossings of an annulus by a frontier loop into six lattice arms with the word $0\,11\,0\,11$, and six crossings by loops into six alternating arms. This section does so. The arms are found as lattice cross-cuts of a slightly larger annulus (Lemma~\ref{lem:W}), restricted to a half-integer annulus where lattice arms are cross-cuts (Lemma~\ref{lem:latticearms}); the dual arms need a pocket surgery (Lemma~\ref{lem:PS}). Throughout, $z\in\Z^2$ and $\|x\|=|x-z|$; $Q_s$, $\Lam_s$, $\Lam^*_s$ and $A(a,b)$ are centred at $z$. Primal vertices have $\|\cdot\|\in\Z$ and dual vertices $\|\cdot\|\in\Z+\frac12$.

\subsection{Cross-cuts and their order}\label{ssec:order}

A \emph{cross-cut} of $A(a,b)$ is an arc with one endpoint on $\partial Q_a$, one on $\partial Q_b$, and all other points in $A(a,b)$. A \emph{crossing} of $A(a,b)$ by a loop is a sub-arc of the loop that is a cross-cut. The map $h(x)=(\|x\|,\arg(x-z))$ is a homeomorphism of $\cl A(a,b)$ onto $[a,b]\times\R/2\pi\Z$, since each ray from $z$ meets each square $\partial Q_s$ exactly once. Let $\Sigma=[a,b]\times\R$, $P:\Sigma\to\cl A(a,b)$ the covering map and $\tau(t,\theta)=(t,\theta+2\pi)$ the deck translation. For a strip $[s_1,s_2]\times\R$, a cross-cut is an arc with one endpoint on each boundary line and its other points in the open strip.

\begin{lemma}[Strip order]\label{lem:strip}
Let $\alpha$ be a cross-cut of $\Sigma_s=[s_1,s_2]\times\R$.
\begin{enumerate}[label=(\roman*)]
\item $\Sigma_s\setminus\alpha$ has exactly two components, $B^+(\alpha)\supset[s_1,s_2]\times(N,\infty)$ and $B^-(\alpha)\supset[s_1,s_2]\times(-\infty,-N)$ for $N$ large.
\item For disjoint cross-cuts, put $\alpha\lhd\beta$ if $\beta\subset B^+(\alpha)$. This holds if and only if the left endpoint of $\alpha$ is below that of $\beta$, if and only if the same holds for the right endpoints. So $\lhd$ is a strict total order on every family of pairwise disjoint cross-cuts.
\item $\tau B^\pm(\alpha)=B^\pm(\tau\alpha)$ and $\alpha\lhd\tau\alpha$.
\end{enumerate}
\end{lemma}

For pairwise disjoint cross-cuts $K_1,\ldots,K_N$ of $A(a,b)$, the lifts $P^{-1}(K_j)$ are pairwise disjoint cross-cuts of $\Sigma$, totally and $\tau$-invariantly ordered by $\lhd$. The \emph{counterclockwise cyclic order} of the $K_j$ is the order of their lifts within one period; equivalently, the counterclockwise order of their inner endpoints, or of their outer endpoints. This is the convention of \cite[p.~36]{dmt-2021}, where arms are ``indexed in counterclockwise order''.

\begin{lemma}[Sectors]\label{lem:sectors}
Let $c_1,\ldots,c_J$ ($J\ge2$) be pairwise disjoint cross-cuts of $A=A(a,b)$ with lifts $\tilde c_1\lhd\cdots\lhd\tilde c_J\lhd\tilde c_{J+1}=\tau\tilde c_1$, and let $p_i\in\partial Q_a$, $q_i\in\partial Q_b$ be the endpoints of $c_i$.
\begin{enumerate}[label=(\alph*)]
\item For $1\le i\le J$, the lifts $\tilde c_i,\tilde c_{i+1}$ and the two boundary segments of $\Sigma$ between their endpoints form a Jordan curve $J_i$, whose interior is the \emph{gap} $G_i=B^+(\tilde c_i)\cap B^-(\tilde c_{i+1})\cap(\text{open strip})$.
\item The \emph{sectors} $S_i=P(G_i)$, $1\le i\le J$, are the components of $A\setminus\bigcup c_j$. $\cl S_i$ is a closed disc with boundary $c_i\cup O_i\cup c_{i+1}\cup I_i$, where $I_i\subset\partial Q_a$ is the counterclockwise arc from $p_i$ to $p_{i+1}$ and $O_i\subset\partial Q_b$ the counterclockwise arc from $q_i$ to $q_{i+1}$. The $I_i$ have disjoint interiors and follow each other counterclockwise; likewise the $O_i$.
\item A cross-cut $\kappa$ of $A$ disjoint from all $c_j$ lies, apart from its endpoints, in exactly one $S_i$; its inner endpoint lies in $\inter I_i$ and its outer endpoint in $\inter O_i$.
\item If pairwise disjoint cross-cuts $\kappa_j$ lie, apart from their endpoints, in sectors $S_{i(j)}$ with $j\mapsto i(j)$ injective, then their counterclockwise cyclic order is the cyclic order of the $i(j)$.
\end{enumerate}
\end{lemma}

\begin{lemma}[Main parts]\label{lem:mainparts}
Let $\mathcal J$ be a finite family of pairwise disjoint simple closed curves, $a<b$ radii such that \textup{(g1)} below holds for $\mathcal J$, and $c_1,\ldots,c_J$ ($J\ge2$, counterclockwise) all the crossings of $A=A(a,b)$ by curves of $\mathcal J$, with sectors $S_i$. For each $i$ there is one component $D_i$ of $S_i\setminus\bigcup\mathcal J$ that contains all points of $S_i$ sufficiently close to interior points of $c_i$ and all points of $S_i$ sufficiently close to interior points of $c_{i+1}$. $D_i$ is a component of $A\setminus\bigcup\mathcal J$, the \emph{main part} of $S_i$. So every $c_i$ has $D_{i-1}$ on its clockwise side and $D_i$ on its counterclockwise side.
\end{lemma}

\begin{lemma}[Last-exit restriction]\label{lem:lastexit}
Let $K_1,\ldots,K_N$ be pairwise disjoint cross-cuts of $A(a,b)$ and $a\le a'<b'\le b$. Let $K_j^\flat$ be the sub-arc of $K_j$ from its last point in $\cl Q_{a'}$ to the next point on $\partial Q_{b'}$. Then the $K_j^\flat$ are pairwise disjoint cross-cuts of $A(a',b')$ in the same counterclockwise cyclic order as the $K_j$. In particular, if $K$ lies in the sector of $A(a,b)$ between $K_i$ and $K_{i+1}$, then $K^\flat$ lies in the sector of $A(a',b')$ between $K_i^\flat$ and $K_{i+1}^\flat$.
\end{lemma}

\begin{lemma}[Lattice arms are cross-cuts]\label{lem:latticearms}
Let $n_1$ be an integer and $s\in(n_1,n_1+\frac12)$.
\begin{enumerate}[label=(\roman*)]
\item Along a primal edge $\|\cdot\|$ is monotone between the integer norms of its endpoints. So a polygon of primal edges meets $\partial Q_s$ only in the interior of edges joining a vertex of norm $n_1$ to one of norm $n_1+1$, once on each such edge.
\item Along a dual edge $\|\cdot\|$ is monotone between the half-integer norms of its endpoints, and constant only at a half-integer. So a polygon of dual edges meets $\partial Q_s$ only in the interior of edges joining norm $n_1-\frac12$ to norm $n_1+\frac12$, once each, transversally and away from the corners of $\partial Q_s$.
\item Let $n_1<n_2$ be integers, $s\in(n_1,n_1+\frac12)$ and $s'\in(n_2,n_2+\frac12)$. A primal arm across $(z;n_1,n_2)$ has $\|x_0\|\le n_1$, $\|x_m\|\ge n_2+1$ and $n_1+1\le\|x_j\|\le n_2$ in between; a dual arm has $\|x_0\|\le n_1-\frac12$, $\|x_m\|\ge n_2+\frac12$ and $n_1+\frac12\le\|x_j\|\le n_2-\frac12$ in between. In both cases the polygonal curve $x_0\ldots x_m$ meets $\partial Q_s$ and $\partial Q_{s'}$ once each, on its first and last edge, and its part between those points is a cross-cut of $A(s,s')$.
\end{enumerate}
\end{lemma}

The proofs of Lemmas~\ref{lem:strip}--\ref{lem:latticearms} are routine and are given in Appendix~\ref{app:topology}. They use the $\theta$-curve and Jordan--Schoenflies theorems and Janiszewski's theorem \cite{thomassen-1992,mohar-thomassen-2001,pommerenke-1992}. For integers $n_1<n_2$, the \emph{half-integer annulus} is $A_h(n_1,n_2)=A(s,s')$ for some $s\in(n_1,n_1+\frac12)$ and $s'\in(n_2,n_2+\frac12)$. By Lemma~\ref{lem:latticearms}, every arm $\mathsf P$ across $(z;n_1,n_2)$ meets $\partial Q_s$ and $\partial Q_{s'}$ once each, on its first and last edge; the part $\hat{\mathsf P}$ between is a cross-cut of $A_h(n_1,n_2)$, the \emph{L-cross-cut} of $\mathsf P$, and its endpoints are the \emph{inner point} and the \emph{outer point} of $\mathsf P$. For integers $n_1\le n_1'<n_2'\le n_2$, the L-cross-cut in $A_h(n_1',n_2')$ (radii $s+n_1'-n_1$, $s'-n_2+n_2'$) of the sub-arm ``from the last vertex in $\Lam_{n_1'}$ (or $\Lam^*_{n_1'}$) to the next vertex outside $\Lam_{n_2'}$ (or $\Lam^*_{n_2'}$)'' is the last-exit restriction of the L-cross-cut in $A_h(n_1,n_2)$.

\begin{remark}[Order is read in the annulus the arms cross]\label{rem:order}
Disjoint cross-cuts of a \emph{sub}-annulus $A(a',b')\subset A(a,b)$ that lie in distinct sectors of the larger annulus need not come in the cyclic order of those sectors. A cut of $A(a,b)$ can make a pocket that reaches across the inner annulus, and a crossing of $A(a',b')$ inside that pocket belongs to the neighbouring sector of $A(a,b)$ while sitting, in $A(a',b')$, on the other side of a crossing of that sector; an explicit polygonal configuration with three cuts shows the reversal. Accordingly we read order only for cross-cuts of the annulus that carries the cuts (Lemma~\ref{lem:sectors}(d)), or for last-exit restrictions of such cross-cuts (Lemma~\ref{lem:lastexit}). In the latter case a cross-cut of $A(a,b)$ in one sector leaves any such pocket before its last exit from $\cl Q_{a'}$.
\end{remark}

\subsection{Pieces and lattice cross-cuts}\label{ssec:pieces}

Let $\omega'$ be a configuration whose tile drawing is used ($\omega$ or the $\omega_2$ of Definition~\ref{def:frontier}). The pieces of \ref{L2} have the following properties, which are the content of \ref{L1}, \ref{L3}; the face of $x$ is the union of the pieces owned by $x$.
\begin{enumerate}[label=($\Pi$\arabic*),leftmargin=2.8em]
\item A piece $\mathsf P$ is connected; its closure is a closed topological disc inside its tile, and $\inter\cl\mathsf P\subset\mathsf P$.
\item The pieces cover $\R^2$ minus the loops of $\omega'$. Two pieces of the same tile are disjoint.
\item If $\mathsf P\ne\mathsf P'$ and $p\in\mathsf P\cap\mathsf P'$, then $\mathsf P$ and $\mathsf P'$ lie in different tiles and $p$ lies on a common side $[x,f]$ of them, off the port, or $p$ is a common corner. The endpoint $w$ of that side on $p$'s side of the port (or $p$ itself) is an owner of both, and $[w,p]\subset\mathsf P\cap\mathsf P'$. In particular $\mathsf P$ and $\mathsf P'$ have the same colour. (The half-side $[x,\text{port})$ belongs to the piece containing $x$ in each of the two tiles; likewise $(\text{port},f]$.)
\item Along a tile-arc $\gamma$ of a loop, the pieces of $\gamma$'s tile on the two sides of $\gamma$ are one primal and one dual piece. A connected union of pieces has one colour, and all its owners lie in one cluster (by ($\Pi$3) and the lattice edges).
\end{enumerate}

A radius $\varrho$ is \emph{generic} (for $\omega'$ and $z$) if $\partial Q_\varrho$ meets each loop of $\omega'$ and each tile side in finitely many points, each a transversal crossing at a smooth point of the loop, contains no lattice vertex, dual vertex or port, and has no corner on a loop or on a tile side. All but finitely many radii in a bounded range are generic, since loops in a bounded region are finite unions of segments and circle arcs (\ref{L1}). For generic $a<b$ and $A=A(a,b)$:
\begin{enumerate}[label=(g\arabic*),leftmargin=2.6em]
\item Finitely many loops meet $\cl Q_b$. For each such loop $\lambda$, the components of $\lambda\cap A$ are $\lambda$ itself or finitely many open arcs whose closures are arcs with both endpoints on $\partial A$: \emph{crossings} (endpoints on different squares) and \emph{returns} (on the same square). Distinct ones have disjoint closures.
\item If $\mathsf P$ is a piece with $\cl\mathsf P\cap\partial Q_\varrho\ne\varnothing$, $\varrho\in\{a,b\}$, then $\inter\cl\mathsf P$ has points on both sides of $\partial Q_\varrho$.
\item An endpoint of a crossing is an interior point of a tile-arc.
\end{enumerate}

Let $a^\circ<b^\circ$ be generic with $b^\circ-a^\circ>2$, and $A^\circ=A(a^\circ,b^\circ)$. An \emph{$A^\circ$-piece} is a component $\mathsf R$ of $\mathsf P\cap A^\circ$ for a piece $\mathsf P$. The piece $\mathsf P$, and each $A^\circ$-piece $\mathsf R\subset\mathsf P$, is \emph{whole} if $\cl\mathsf P\subset A^\circ$ (then $\mathsf R=\mathsf P$), \emph{inner cut} if $\cl\mathsf P\cap\cl Q_{a^\circ}\ne\varnothing$, and \emph{outer cut} if $\cl\mathsf P\not\subset Q_{b^\circ}$. Since $\cl\mathsf P$ has sup-diameter at most $1$, exactly one of the three holds.

\begin{lemma}[$A^\circ$-pieces]\label{lem:Apieces}
\begin{enumerate}[label=(\roman*)]
\item An $A^\circ$-piece is connected and loop-free, so it lies in one component of $A^\circ\setminus(\text{loops})$. Each such component is the union of the finitely many $A^\circ$-pieces it contains, and each of them is relatively closed in it.
\item If $\mathsf R\subset\mathsf P$ is inner cut, then $\cl\mathsf P\subset\cl Q_{a^\circ+1}$, and for every $p\in\mathsf R$ there is an arc $\zeta\subset\cl\mathsf P$ from $p$ to a point $q\in\partial Q_{a^\circ}\cap\inter\cl\mathsf P$ with $\zeta\setminus\{p,q\}\subset\inter\cl\mathsf P$ and $\zeta\setminus\{q\}\subset\mathsf R$. Likewise for outer cut, with $\cl\mathsf P\cap Q_{b^\circ-1}=\varnothing$ and $q\in\partial Q_{b^\circ}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) is ($\Pi$1)--($\Pi$2) and (g1). (ii) By (g2) there is $r\in\inter\cl\mathsf P$ with $\|r\|<a^\circ$. $\cl\mathsf P$ is a closed disc, so there is an arc from $p$ to $r$ whose points other than $p$ lie in $\inter\cl\mathsf P$. Cut it at its first point $q$ on $\partial Q_{a^\circ}$. The part before $q$ is connected, lies in $\mathsf P\cap A^\circ$ (it cannot reach $\partial Q_{b^\circ}$, as $\cl\mathsf P\subset\cl Q_{a^\circ+1}$) and contains $p$, so it lies in $\mathsf R$.
\end{proof}

\begin{lemma}[Lattice cross-cuts]\label{lem:W}
Let $\cR$ be a finite set of $A^\circ$-pieces such that $\bigcup\cR$ is connected and $\cR$ contains an inner cut piece and an outer cut piece. Then all pieces of $\cR$ have one colour, and there are a self-avoiding lattice path $Y=(y_1,\ldots,y_N)$ of that colour (open edges of $\omega'$ if primal, dual-open edges if dual), with polygon $|Y|$, and a cross-cut $K$ of $A^\circ$ such that:
\begin{enumerate}[label=(W\arabic*),leftmargin=2.6em]
\item every vertex of $Y$ is an owner of a whole piece of $\cR$, and every edge of $Y$ is the lattice edge of a whole middle-region piece of $\cR$; so $|Y|\subset\bigcup\cR$;
\item $K=\eta_0\cup|Y|[h_0,h_1]\cup\eta_1$, where $h_0,h_1\in|Y|$, $|Y|[h_0,h_1]$ is the sub-arc of $|Y|$ between them, $\eta_0$ is an arc in $\cl Q_{a^\circ+1}$ from a point of $\partial Q_{a^\circ}$ to $h_0$, $\eta_1$ is an arc outside $Q_{b^\circ-1}$ from $h_1$ to a point of $\partial Q_{b^\circ}$, and the three arcs meet only at $h_0$ and $h_1$; $K$ without its endpoints lies in $\bigcup\cR$, and the endpoints of $K$ lie on no loop;
\item for integers $n_1<n_2$ and $s\in(n_1,n_1+\frac12)$, $s'\in(n_2,n_2+\frac12)$ with $a^\circ+1<s$ and $s'<b^\circ-1$, the last-exit restriction $K^\flat$ of $K$ to $A(s,s')$ is the L-cross-cut of an arm across $(z;n_1,n_2)$ that is a sub-path of $Y$ or of its reversal.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1 (intersection graph).} $\bigcup\cR$ is connected and loop-free, so it lies in one component of $A^\circ\setminus(\text{loops})$, and the members of $\cR$ are relatively closed in $\bigcup\cR$ (Lemma~\ref{lem:Apieces}(i)). A connected space covered by finitely many closed sets has a connected intersection graph, so the graph $\cG$ on $\cR$ with $\mathsf R\sim\mathsf R'$ if $\mathsf R\cap\mathsf R'\ne\varnothing$ is connected. If $\mathsf R\subset\mathsf P$ and $\mathsf R'\subset\mathsf P'$ are adjacent and $p\in\mathsf R\cap\mathsf R'$, then $\mathsf P\ne\mathsf P'$ (distinct components of $\mathsf P\cap A^\circ$ are disjoint), and ($\Pi$3) gives a common owner $w$ of $\mathsf P$ and $\mathsf P'$ with $[w,p]\subset\mathsf P\cap\mathsf P'$. By ($\Pi$4) all pieces of $\cR$ have one colour.

\emph{Step 2 (shortest path).} An inner cut piece lies in $\cl Q_{a^\circ+1}$ and an outer cut piece outside $Q_{b^\circ-1}$, so no inner cut piece meets an outer cut piece. Take a shortest path $\mathsf R_0,\mathsf R_1,\ldots,\mathsf R_n$ in $\cG$ from the set of inner cut pieces to the set of outer cut pieces. Then $n\ge2$, and $\mathsf R_1,\ldots,\mathsf R_{n-1}$ are neither inner cut nor outer cut, so they are whole: $\mathsf R_j=\mathsf P_j$ with $\cl\mathsf P_j\subset A^\circ$. For $1\le j\le n$ choose $p_j\in\mathsf R_{j-1}\cap\mathsf R_j$ and let $w_j$ be the common owner given by ($\Pi$3). For $1\le j\le n-1$, $w_j$ and $w_{j+1}$ are owners of the whole piece $\mathsf P_j$, so they are equal or the two ends of the lattice edge of $\mathsf P_j$. Each $w_j$ lies in $\mathsf P_j$ or in $\mathsf P_{j-1}$, one of which is whole, so $w_j\in\bigcup\cR$. Also $w_1\in\cl\mathsf P_0\subset\cl Q_{a^\circ+1}$ and $w_n\in\cl\mathsf P_n$, which is outside $Q_{b^\circ-1}$; so $\|w_1\|\le a^\circ+1<b^\circ-1\le\|w_n\|$. Let $Y$ be the loop-erasure of the walk $w_1,\ldots,w_n$ (repetitions deleted). It is a self-avoiding path from $w_1$ to $w_n$ and satisfies (W1).

\emph{Step 3 (the cross-cut).} Apply Lemma~\ref{lem:Apieces}(ii) to $p_1\in\mathsf R_0$: there is an arc $\zeta_0\subset\cl\mathsf P_0$ from $p_1$ to a point $q_0\in\partial Q_{a^\circ}\cap\inter\cl\mathsf P_0$, with $\zeta_0\setminus\{q_0\}\subset\mathsf R_0$ and $\zeta_0\setminus\{p_1,q_0\}\subset\inter\cl\mathsf P_0$. The segment $[w_1,p_1]$ lies on $\partial\cl\mathsf P_0$ and in $\mathsf P_0\cap\mathsf P_1$, so $\eta_0^+=\zeta_0\cup[p_1,w_1]$ is an arc from $q_0$ to $w_1$ inside $\cl\mathsf P_0\subset\cl Q_{a^\circ+1}$, and $\eta_0^+\setminus\{q_0\}\subset\mathsf R_0\cup\mathsf P_1\subset\bigcup\cR$. Let $h_0$ be the first point of $\eta_0^+$, counted from $q_0$, that lies on $|Y|$ ($w_1$ is such a point), and $\eta_0=\eta_0^+[q_0,h_0]$. Define $q_1\in\partial Q_{b^\circ}$, $h_1$ and $\eta_1$ in the same way from $p_n\in\mathsf R_n$ and $w_n$; $\eta_1$ lies in $\cl\mathsf P_n$, outside $Q_{b^\circ-1}$. Then $\eta_0\cap\eta_1=\varnothing$ and $h_0\ne h_1$. $|Y|$ is an arc, and $\eta_0$ meets it only at $h_0$ and $\eta_1$ only at $h_1$. So $K=\eta_0\cup|Y|[h_0,h_1]\cup\eta_1$ is an arc from $q_0$ to $q_1$ whose other points lie in $\bigcup\cR\subset A^\circ$: a cross-cut of $A^\circ$. The points $q_0,q_1$ are interior points of $\cl\mathsf P_0,\cl\mathsf P_n$, so they lie on no loop. This is (W2).

\emph{Step 4 (restriction).} With $s,s'$ as in (W3), $\eta_0\subset Q_s$ and $\eta_1\cap\cl Q_{s'}=\varnothing$, so $K$ meets $\cl Q_{s'}\setminus Q_s$ only along $|Y|[h_0,h_1]$. Orient $Y$ so that $h_0$ comes before $h_1$. The last point $t$ of $K$ in $\cl Q_s$ is then on $|Y|[h_0,h_1]$. By Lemma~\ref{lem:latticearms} it is an interior point of an edge $(y_k,y_{k+1})$ of $Y$ with $y_k\in\Lam_{n_1}$ and $y_{k+1}\notin\Lam_{n_1}$ (for the dual colour, $\Lam^*_{n_1}$), and no later vertex of $Y$ on $K$ is in $\Lam_{n_1}$. The next point $t'$ of $K$ on $\partial Q_{s'}$ is again on $|Y|[h_0,h_1]$, because $h_1\notin\cl Q_{s'}$. By Lemma~\ref{lem:latticearms} it is an interior point of an edge $(y_{l-1},y_l)$ with $y_{l-1}\in\Lam_{n_2}$ and $y_l\notin\Lam_{n_2}$, and $y_{k+1},\ldots,y_{l-1}\in\Lam_{n_2}\setminus\Lam_{n_1}$. So $(y_k,\ldots,y_l)$ is an arm across $(z;n_1,n_2)$, and $K^\flat=K[t,t']$ is its L-cross-cut.
\end{proof}

The margin $1$ is the sup-diameter of a tile: only the two end pieces $\mathsf R_0,\mathsf R_n$ of the shortest path are cut by a boundary square, so the lattice path is in $A^\circ$ from the first piece on, and its two connectors stay within distance $1$ of the squares. Without this margin a dual cluster entering $A_h(n_1,n_2)$ as a thin strip whose loop turns at norm in $(n_1,s)$ has its lowest dual vertex at norm $n_1+\frac12$, and the main part between its two strands contains no dual arm across $(z;n_1,n_2)$.

\begin{lemma}[Pieces along a crossing]\label{lem:chains}
Let $\lambda$ be a loop of $\omega'$, $c$ a crossing of $A^\circ$ by $\lambda$, and fix a side of $\lambda$ (primal or dual). For a tile-arc $\gamma$ of $\lambda$, let $\Pi(\gamma)$ be the piece of $\gamma$'s tile adjacent to $\gamma$ on that side. If $\gamma$ meets $\inter c$, let $\mathsf R_c(\gamma)$ be the $A^\circ$-piece of $\Pi(\gamma)$ whose closure contains $\gamma\cap\inter c$ (the points of $\Pi(\gamma)$ close to interior points of $\gamma$ form half-discs, which chain along the connected set $\gamma\cap\inter c$). Put $\cR(c)=\{\mathsf R_c(\gamma):\gamma\text{ meets }\inter c\}$. Then:
\begin{enumerate}[label=(\roman*)]
\item $\bigcup\cR(c)$ is connected and lies in the component of $A^\circ\setminus(\text{loops of }\omega')$ adjacent to $c$ on the fixed side;
\item $\cR(c)$ contains an inner cut piece and an outer cut piece;
\item if $\mathsf R_c(\gamma)$ is whole, then $\gamma\subset c$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $\gamma,\gamma'$ be consecutive tile-arcs that both meet $\inter c$, and $m$ their common port. $c\cap(\gamma\cup\gamma')$ is connected, since $\gamma\cup\gamma'$ lies in two adjacent tiles, of sup-diameter at most $1.5<b^\circ-a^\circ$, so $c\cup\gamma\cup\gamma'\ne\lambda$. Hence $m\in c$, and $m$ is not an endpoint of $c$ (no port lies on the squares). The side through $m$ has the form $[x,f]$ with $x$ on the fixed side, say; $[x,m)$ lies in $\Pi(\gamma)\cap\Pi(\gamma')$ by ($\Pi$3), and its points near $m$ are in $A^\circ$ and close to $\gamma\cap\inter c$ and to $\gamma'\cap\inter c$. So $\mathsf R_c(\gamma)\cap\mathsf R_c(\gamma')\ne\varnothing$. Each $\mathsf R_c(\gamma)$ contains points adjacent to $\inter c$ on the fixed side, and lies in one component of $A^\circ\setminus(\text{loops})$ (Lemma~\ref{lem:Apieces}(i)). (ii) By (g3) the inner endpoint $p$ of $c$ is an interior point of a tile-arc $\gamma$, and $\partial Q_{a^\circ}$ crosses $\gamma$ transversally at $p$. A small disc around $p$ meets $\Pi(\gamma)$ in a half-disc, which has points on both sides of $\partial Q_{a^\circ}$; its part in $A^\circ$ is in $\mathsf R_c(\gamma)$. So $\mathsf R_c(\gamma)$ is inner cut. The same holds at the outer endpoint. (iii) If $\Pi(\gamma)$ is whole, then $\gamma\subset\cl\Pi(\gamma)\subset A^\circ$, so $\gamma$ lies in one component of $\lambda\cap A^\circ$, and it meets $\inter c$.
\end{proof}

By (i) and (ii), Lemma~\ref{lem:W} applies to $\cR(c)$. By (iii) and (W1), every edge of the resulting path $Y$ is the lattice edge of $\Pi(\gamma)$ for a tile-arc $\gamma\subset c$: an edge of the walk along $\lambda$ on the fixed side, traversed while $\lambda$ runs along $\gamma$.

\subsection{Arm events with at least four arms}\label{ssec:sixarms}

For $k\ge4$ and $\sigma\in\{0,1\}^k$, $A_\sigma(z;r,R)$ is the event that there are arms of types $\sigma_1,\ldots,\sigma_k$ across $(z;r,R)$ such that arms of the same type are pairwise edge-disjoint and \emph{non-crossing}, and that read counterclockwise they have the types $\sigma_1,\ldots,\sigma_k$ up to rotation. Two same-type arms are non-crossing if at every vertex $x$ interior to both, where each uses two edges of $x$, the two pairs do not interleave in the cyclic order around $x$; shared first or last vertices are allowed. Since $\Lam_r(z)=\Lam_{\lfloor r\rfloor}(z)$ for $z\in\Z^2$, it suffices to make ``read counterclockwise'' precise for integer radii.

\begin{definition}[Reading order]\label{def:dord}
Let $\mathcal F$ be a family of arms across $(z;n_1,n_2)$, $z\in\Z^2$, $n_1<n_2$ integers, those of different types disjoint and those of the same type edge-disjoint and non-crossing. Their inner points on $\partial Q_s$ are distinct, since first edges are distinct. The \emph{word} of $\mathcal F$ is the word of types read along the counterclockwise cyclic order of the inner points on $\partial Q_s$.
\end{definition}

If the arms are pairwise vertex-disjoint, their L-cross-cuts are pairwise disjoint; by Lemma~\ref{lem:strip} the word is then the counterclockwise cyclic order of the cross-cuts, which is also that of the outer points, and it does not depend on $s,s'$. For integers $n_1\le n_1'<n_2'\le n_2$ the sub-arms ``from the last vertex in $\Lam_{n_1'}$ (or $\Lam^*_{n_1'}$) to the next vertex outside $\Lam_{n_2'}$ (or $\Lam^*_{n_2'}$)'' have the same word: their L-cross-cuts are last-exit restrictions, and Lemma~\ref{lem:lastexit} applies. In Lemma~\ref{lem:N} below, whose arms may touch, the inner and the outer points give the same word, and so do sub-arms (Remark~\ref{rem:restriction}).

\paragraph{Comparison with \cite{dmt-2021}.} Duminil-Copin, Manolescu and Tassion define $A_\sigma(r,R)$ through disjoint arms from the inner to the outer boundary of $\Lam_R\setminus\Lam_r$, indexed in counterclockwise order \cite[§6, p.~24]{dmt-2021}; ``disjoint'' is not defined there. For $z\in\Z^2$ and integers $1\le r$, $r+4\le R$, the sub-arm of an arm across $(z;r,R)$ from its last vertex in $\Lam_{r+1}(z)$ (or $\Lam^*_{r+1}(z)$) to the next vertex outside $\Lam_{R-1}(z)$ (or $\Lam^*_{R-1}(z)$), minus that last vertex, joins the inner to the outer boundary of the annulus $\Lam_{R-1}(z)\setminus\Lam_{r+1}(z)$, whatever reading of ``connecting $\partial\Lam_r$ to $\partial\Lam_R$'' is used. Sub-arms keep edge-disjointness and non-crossing. They keep the word for two kinds of families: vertex-disjoint families, and the families produced by Lemma~\ref{lem:N} (Remark~\ref{rem:restriction}). For $k\ge4$ let $A^\diamond_\sigma(z;r,R)\subset A_\sigma(z;r,R)$ be the event that a family of one of these two kinds realizes $A_\sigma(z;r,R)$. Then
\begin{equation}\label{eq:dmt-inclusion}
 A^\diamond_\sigma(z;r,R)\subset z+A^{\DMT}_\sigma(r+1,R-1)
\end{equation}
when ``disjoint'' in \cite{dmt-2021} is read as in Remark~\ref{rem:Re}. For $\sigma=101010$ no two non-crossing arms of the same type touch (Remark~\ref{rem:Re}), so no reading is needed there. Only upper bounds $C(r/R)^\alpha$ with $R\ge8r$ are transferred, and these are insensitive to the shifts by $1$.

\subsection{Pocket surgery}

We return to the setting of Definition~\ref{def:frontier}: $C^*$ a finite dual cluster, $S^*$ its drawn set, $\omega_2$ the configuration with the bridges closed, $C_2^*$, $S_2$ and $\ff\Gamma$. We use (O1), (O2), and that the $\omega_2$-dual-open edges that are not $\omega$-dual-open are exactly the bridge duals, with $S_2\cap\ff\Gamma=\varnothing$.

Let $n_1<n_2$ be integers and $A''=A_h(n_1,n_2)=A(s,s')$. A \emph{crossing walk} is a dual walk $x_0,\ldots,x_n$ with $x_0\in\Lam^*_{n_1}$, $x_n\notin\Lam^*_{n_2}$ and $x_j\in\Lam^*_{n_2}\setminus\Lam^*_{n_1}$ in between. As in Lemma~\ref{lem:latticearms}, its polygon meets $\partial Q_s$ only on its first edge and $\partial Q_{s'}$ only on its last edge, once each; the part between is its \emph{trace}, a curve in $A''$ apart from its endpoints. Loop-erasing a crossing walk gives a dual arm across $(z;n_1,n_2)$ whose L-cross-cut lies in the trace ($x_0$ and $x_n$ occur once in the walk, so the first and last edges survive).

\begin{lemma}[Pocket surgery]\label{lem:PS}
Let $E$ be a component of $A''\setminus\ff\Gamma$ and $\psi$ an $\omega_2$-dual-open arm across $(z;n_1,n_2)$ whose L-cross-cut, apart from its endpoints, lies in $E$. Then there is an $\omega$-dual-open arm across $(z;n_1,n_2)$ whose L-cross-cut, apart from its endpoints, lies in $E$.
\end{lemma}

\begin{proof}
Induction on the number $k$ of bridge duals among the edges of $\psi$. If $k=0$, $\psi$ is $\omega$-dual-open. Let $k\ge1$, let $e^*=(f_1,f_2)$ be the first bridge dual on $\psi$, and write $\psi=\psi^-\cdot e^*\cdot\psi^+$, where $\psi^-$ ends at $f_1$, $\psi^+$ starts at $f_2$, and $\psi^-$ has no bridge dual. Put $O=O_e$.

\emph{The domain $W$.} $e^*\cap A''$ is a non-empty segment of the trace of $\psi$: all of $e^*$, or the part of $e^*$ beyond $\partial Q_s$ if $e^*$ is the first edge of $\psi$, or the part before $\partial Q_{s'}$ if it is the last. By (O1) the points of $O$ close to interior points of $e^*\cap A''$ form a one-sided strip. Let $W$ be the component of $O\cap A''$ containing it. Then $W\subset E$ and $\cl W\cap A''\subset E$: $W$ is connected, lies in $A''$ and misses $\ff\Gamma$ by (O2), and has points close to a point of the trace, which is in the open set $E$; a point of $\cl W\cap A''$ is off $\ff\Gamma$ by (O2) and is a limit of points of $W$. Also $\partial W\cap A''\subset\partial O\subset S^*\cup e^*$, since a point of $O\cap A''$ in $\cl W$ belongs to $W$.

\emph{The boundary walk.} Let $\mathbb G$ be the finite plane graph formed by $S^*\cup e^*$ and the two squares $\partial Q_s,\partial Q_{s'}$, with a vertex at each point where a dual edge crosses a square. By Lemma~\ref{lem:latticearms} these crossings are transversal, at interior points of dual edges and of sides of the squares, so such a vertex has degree $4$ and its two dual half-edges are separated by the square. $W$ is a face of $\mathbb G$: it misses $\mathbb G$, and the face containing it misses $S^*\cup e^*$ and the squares, so it lies in $O\cap A''$. $e^*\cap\cl A''$ is an edge of $\mathbb G$ with $W$ on exactly one side (O1). So exactly one boundary walk $\Phi$ of $W$ (face tracing, \cite[§4.1]{mohar-thomassen-2001}) traverses it, exactly once. Orient $\Phi$ so that it traverses $e^*\cap\cl A''$ in the direction of $\psi$. Every edge of $\Phi$ lies in $\cl W\subset\cl A''$; it is a part of a dual edge of $S^*\cup e^*$, or a part of a square.

\emph{Case A: $\Phi$ has no edge on a square.} Then $\Phi$ passes no vertex on a square (there it would have to continue along the square, since the dual half-edge beyond is outside $\cl A''$). So $\Phi$ is a closed dual walk inside $A''$, $e^*\subset A''$ is an interior edge of $\psi$, and $\Phi=e^*\cdot\varrho$ with $\varrho$ a dual walk from $f_2$ to $f_1$ along edges of $S^*$. The vertices of $\varrho$ are in $A''$, hence in $\Lam^*_{n_2}\setminus\Lam^*_{n_1}$, and $\varrho\subset\cl W\cap A''\subset E$. So $\psi^-\cdot\varrho^{-1}\cdot\psi^+$ is an $\omega_2$-dual-open crossing walk with at most $k-1$ bridge duals whose trace lies in $E$ apart from its endpoints. Loop-erase it and apply the induction hypothesis.

\emph{Case B: $\Phi$ has edges on the squares.} Then $\Phi$ is a cyclic concatenation $\pi_1\sigma_1\pi_2\sigma_2\cdots\pi_r\sigma_r$, where each $\sigma_i$ is a maximal run of edges on the squares and each $\pi_i$ a maximal run of dual edges (a \emph{lattice run}). Each $\sigma_i$ is connected, so it lies on one square. Each $\pi_i$ runs from a point of $\partial Q_s\cup\partial Q_{s'}$ to such a point, has all other points in $A''$, and lies in $\cl W$; so apart from its endpoints it lies in $E$. Call $\pi_i$ \emph{crossing} if its two endpoints are on different squares. The square of $\sigma_i$ differs from that of $\sigma_{i-1}$ exactly when $\pi_i$ is crossing; going once around $\Phi$ the number of changes is even, so the number of crossing lattice runs is even.

Let $\pi_1$ be the lattice run containing $e^*\cap\cl A''$, and write $\pi_1=\kappa^-\cdot(e^*\cap\cl A'')\cdot\kappa^+$. Here $\kappa^-$ ends at $f_1$, or is empty when $e^*$ is the first edge of $\psi$ (then $\pi_1$ starts at the point $e^*\cap\partial Q_s$), and $\kappa^+$ starts at $f_2$, or is empty when $e^*$ is the last edge of $\psi$ (then $\pi_1$ ends at $e^*\cap\partial Q_{s'}$). $\Phi$ traverses $e^*$ once, so $\kappa^-$ and $\kappa^+$ consist of edges of $S^*$, which are $\omega$-dual-open. When a lattice run starts or ends on a square, it does so inside a dual edge $g^*$ of $S^*$ (or $e^*$); by Lemma~\ref{lem:latticearms} the endpoint of $g^*$ beyond $\partial Q_s$ is in $\Lam^*_{n_1}$, and the endpoint beyond $\partial Q_{s'}$ is outside $\Lam^*_{n_2}$. Adding these endpoints turns a run into a dual walk.
\begin{itemize}
\item[(i)] \emph{$\kappa^-$ is non-empty and starts on $\partial Q_{s'}$.} Then $\psi^-$ followed by $\kappa^-$ reversed, extended beyond $\partial Q_{s'}$, is an $\omega$-dual-open crossing walk; its inner vertices are those of $\psi^-$ and of $\kappa^-$, all in $\Lam^*_{n_2}\setminus\Lam^*_{n_1}$. Its trace lies in the union of the trace of $\psi$ and $\kappa^-$, hence in $E$ apart from its endpoints. Loop-erase it.
\item[(ii)] \emph{$\kappa^+$ is non-empty and ends on $\partial Q_s$.} Then $\kappa^+$ reversed, extended beyond $\partial Q_s$, followed by $\psi^+$, is an $\omega_2$-dual-open crossing walk with at most $k-1$ bridge duals and trace in $E$ apart from its endpoints. Loop-erase it and apply the induction hypothesis.
\item[(iii)] \emph{Otherwise} $\pi_1$ starts on $\partial Q_s$ and ends on $\partial Q_{s'}$: it is crossing. So there is a second crossing lattice run $\pi_j$, $j\ne1$. It does not contain $e^*$, so it consists of edges of $S^*$. Extended beyond both squares it is an $\omega$-dual-open crossing walk (reversed if necessary) with trace $\pi_j\subset E$ apart from its endpoints. Loop-erase it.\qedhere
\end{itemize}
\end{proof}

The dual form of Lemma~\ref{lem:PS}, for type-$P$ loops, open arms and dual bridges, is the same statement with primal and dual exchanged.

\subsection{The six-arm inclusions}\label{ssec:sixarm-inclusions}

\paragraph{Radii.} Given $z\in\Z^2$ and reals $a\ge0$, $b\ge a+8$, put $n_1=\lfloor a\rfloor+2$ and $n_2=\lceil b\rceil-3$, so that $a+1<n_1\le a+2$, $b-3\le n_2<b-2$ and $n_2-n_1\ge3$. Choose $a^\circ\in(a,\lfloor a\rfloor+1)$ and $b^\circ\in(\lceil b\rceil-1,b)$ generic for the drawing in use, $A^\circ=A(a^\circ,b^\circ)$ (so $b^\circ-a^\circ>6$), and $A''=A_h(n_1,n_2)=A(s,s')$ with $s\in(n_1,n_1+\frac12)$, $s'\in(n_2,n_2+\frac12)$. Then $a^\circ+1<n_1<s$ and $s'<n_2+\frac12=\lceil b\rceil-\frac52<b^\circ-1$, the margin of (W3). An arc joining $\cl Q_a$ to $\R^2\setminus Q_b$ contains a crossing of $A^\circ$, and disjoint arcs contain disjoint crossings.

\begin{lemma}[Six interface crossings]\label{lem:S6}
Let $z\in\Z^2$, $a\ge0$ and $b\ge a+8$. Suppose the loops of $\omega$ contain six pairwise disjoint arcs, each joining $\cl Q_a(z)$ to $\R^2\setminus Q_b(z)$ (for instance six crossings of $A(z;a,b)$, $a$ and $b$ generic). Then $\omega\in A_{101010}(z;n_1,n_2)$ with $n_1=\lfloor a\rfloor+2$ and $n_2=\lceil b\rceil-3$, realized by six pairwise vertex-disjoint arms.
\end{lemma}

\begin{proof}
Use the tile drawing of $\omega$ and the radii above.

\emph{Step 1 (cuts and main parts).} Each of the six arcs contains a crossing of $A^\circ$. So the crossings $c_1,\ldots,c_J$ of $A^\circ$ by the loops of $\omega$, in counterclockwise order, are finitely many and $J\ge6$. Let $D_i$ be the main part of the sector $S_i$ between $c_i$ and $c_{i+1}$ (Lemma~\ref{lem:mainparts}, with $\mathcal J$ the loops meeting $\cl Q_{b^\circ}$). $D_i$ is a component of $A^\circ\setminus(\text{loops})$, so it lies in one territory and has a colour. It is on the counterclockwise side of $c_i$ and on the clockwise side of $c_{i+1}$, and the two sides of a loop have different colours. So the colours of $D_1,D_2,\ldots$ alternate.

\emph{Step 2 (a lattice cross-cut in each main part).} For $1\le i\le6$ let $\cR_i$ be the set of $A^\circ$-pieces contained in $D_i$. Its union is $D_i$ (Lemma~\ref{lem:Apieces}(i)), which is connected. It contains an inner cut piece and an outer cut piece: the chain $\cR(c_i)$ on the counterclockwise side of $c_i$ is contained in $\cR_i$ (Lemma~\ref{lem:chains}(i)) and contains both (Lemma~\ref{lem:chains}(ii)). Lemma~\ref{lem:W} gives a self-avoiding lattice path $Y_i$ of the colour of $D_i$ with all vertices in $D_i$, and a cross-cut $K_i$ of $A^\circ$ that lies in $D_i$ apart from its endpoints.

\emph{Step 3 (order).} The $D_i$ are pairwise disjoint, and each endpoint $q$ of $K_i$ has a neighbourhood whose part in $A^\circ$ lies in $D_i$: by (W2), $q$ is an interior point of $\cl\mathsf P_0$ (or $\cl\mathsf P_n$), so a small disc around $q$ is loop-free, and its part in $A^\circ$ is connected and meets $\mathsf R_0\subset D_i$. So $K_1,\ldots,K_6$ are pairwise disjoint cross-cuts of $A^\circ$, $K_i$ in the sector $S_i$ (as $D_i\subset S_i$), and by Lemma~\ref{lem:sectors}(d) their counterclockwise cyclic order is $K_1,\ldots,K_6$.

\emph{Step 4 (restriction).} Let $K_i^\flat$ be the last-exit restriction of $K_i$ to $A''$. By Lemma~\ref{lem:lastexit} the $K_i^\flat$ are pairwise disjoint cross-cuts of $A''$ in the cyclic order $K_1^\flat,\ldots,K_6^\flat$. By (W3), $K_i^\flat$ is the L-cross-cut of an arm $\mathsf P_i$ across $(z;n_1,n_2)$ that is a sub-path of $Y_i$ up to reversal. So $\mathsf P_i$ has the colour of $D_i$, its vertices lie in $D_i$, and $\mathsf P_1,\ldots,\mathsf P_6$ are pairwise vertex-disjoint. Read counterclockwise their types alternate.
\end{proof}

This is the configuration of a child loop pinching at a point of the reference loop: two strands of the reference loop and four of the child.

\begin{lemma}[The pinch word]\label{lem:N}
Let $\Gamma$ be a type-$D$ loop of $\omega$ (dual cluster $C^*$ inside), $\ff\Gamma$ its frontier loop, $z\in\Z^2$, $a\ge0$ and $b\ge a+8$. Suppose $\ff\Gamma$ contains four pairwise disjoint arcs, each joining $\cl Q_a(z)$ to $\R^2\setminus Q_b(z)$ (for instance four crossings of $A(z;a,b)$, $a$ and $b$ generic). Then $\omega\in A_{011011}(z;n_1,n_2)$ with $n_1=\lfloor a\rfloor+2$ and $n_2=\lceil b\rceil-3$. More precisely, there are open arms $\mathsf P_1,\ldots,\mathsf P_4$ and dual-open arms $\Delta_1,\Delta_3$ across $(z;n_1,n_2)$ such that
\begin{itemize}
\item $\mathsf P_1,\ldots,\mathsf P_4$ are pairwise edge-disjoint and non-crossing, and $\Delta_1,\Delta_3$ have disjoint L-cross-cuts;
\item read counterclockwise by their inner points, and also by their outer points, the arms come in the order $\Delta_1,\{\mathsf P_2,\mathsf P_3\},\Delta_3,\{\mathsf P_4,\mathsf P_1\}$, where the order inside a pair of braces is not specified.
\end{itemize}
For a type-$P$ loop the same holds with $100100$.
\end{lemma}

\begin{proof}
Work in the tile drawing of $\omega_2$ (Definition~\ref{def:frontier}), in which $\ff\Gamma$ is a loop, with the radii above.

\emph{Step 0 (cuts).} Each of the four arcs contains a crossing of $A^\circ$. Let $c_1,\ldots,c_J$ ($J\ge4$, counterclockwise) be all crossings of $A^\circ$ by $\ff\Gamma$, $S_i$ the sector between $c_i$ and $c_{i+1}$, and $D_i$ its main part (Lemma~\ref{lem:mainparts} with $\mathcal J=\{\ff\Gamma\}$; the returns of $\ff\Gamma$ are the only other pieces of $\ff\Gamma\cap A^\circ$): a component of $A^\circ\setminus\ff\Gamma$ on the counterclockwise side of $c_i$ and on the clockwise side of $c_{i+1}$. The two sides of an arc of the Jordan curve $\ff\Gamma$ lie in $\inter\ff\Gamma$ and in $\ext\ff\Gamma$. So the $D_i$ lie alternately inside and outside, $J=2m$ with $m\ge2$, and we label so that $D_1\subset\inter\ff\Gamma$. The outer side of $c_i$ is then its counterclockwise side for even $i$ and its clockwise side for odd $i$.

\emph{Step 1 (primal lattice cross-cuts).} For $i=1,2,3,4$ let $\cR_i$ be the chain of $A^\circ$-pieces along $c_i$ on the outer (primal) side of $\ff\Gamma$ (Lemma~\ref{lem:chains}). The component of $A^\circ\setminus(\text{loops of }\omega_2)$ adjacent to $c_i$ on the outer side is contained in the component of $A^\circ\setminus\ff\Gamma$ on that side, which is the main part named below. Lemma~\ref{lem:W} gives an $\omega_2$-open, hence $\omega$-open, self-avoiding path $Y_i$ and a cross-cut $K_i$ of $A^\circ$ that, apart from its endpoints, lies in the component of $A^\circ\setminus\ff\Gamma$ on the outer side of $c_i$: $K_1$ in $D_{2m}$, $K_2$ and $K_3$ in $D_2$, $K_4$ in $D_4$. Every edge of $Y_i$ is the lattice edge $e(\gamma)$ of the middle region $\Pi(\gamma)$ of a tile-arc $\gamma\subset c_i$ whose tile has an $\omega_2$-open edge, $\Pi(\gamma)$ being whole (Lemma~\ref{lem:chains}(iii), (W1)).
\begin{itemize}
\item[(a)] \emph{Edge-disjoint.} $\ff\Gamma$ does not run along both sides of an $\omega_2$-open edge (proof of (F2)). So each tile of an $\omega_2$-open edge contains at most one tile-arc of $\ff\Gamma$, and $\gamma\mapsto e(\gamma)$ is injective. The $c_i$ are pairwise disjoint, so $Y_1,\ldots,Y_4$ are pairwise edge-disjoint.
\item[(b)] \emph{Non-crossing.} Let $i\ne j$ and let $x$ be a vertex at which $Y_i$ and $Y_j$ each use two edges. By (a) these are the four edges $e_1,\ldots,e_4$ at $x$, in cyclic order, all $\omega_2$-open, and $T_{e_k}$ contains exactly one tile-arc $\gamma_k$ of $\ff\Gamma$. Let $f_{k,k+1}$ be the dual vertex next to $x$ between $e_k$ and $e_{k+1}$. The arcs of $T_{e_k}$ cut off the dual corners $f_{k-1,k}$ and $f_{k,k+1}$; the arc of $T_{e_k}$ and the arc of $T_{e_{k+1}}$ that cut off $f_{k,k+1}$ share the port of the side $[x,f_{k,k+1}]$, so they are consecutive arcs of one loop. Hence the set of corners cut off by $\ff\Gamma$ at $x$ contains exactly one corner next to each $e_k$: it is $\{f_{12},f_{34}\}$ or $\{f_{23},f_{41}\}$. Say it is $\{f_{12},f_{34}\}$; then $\gamma_1,\gamma_2$ are consecutive on $\ff\Gamma$ through the port $m_{12}$ of $[x,f_{12}]$, and $\gamma_3,\gamma_4$ through $m_{34}$. Relabel so that $Y_i$ uses $e_1$. Then $\Pi(\gamma_1)$ is whole and $\gamma_1\subset c_i$, so $m_{12}\in A^\circ$ and $\gamma_2$ meets $\inter c_i$; hence $\gamma_2\not\subset c_j$, and $Y_j$ uses neither $e_1$ nor $e_2$. So $Y_j$ uses $e_3$ and $e_4$, and by the same argument $Y_i$ uses neither. So $Y_i$ uses $\{e_1,e_2\}$ and $Y_j$ uses $\{e_3,e_4\}$: two pairs of consecutive edges, which do not interleave around $x$.
\end{itemize}

\emph{Step 2 (dual lattice cross-cuts in $\omega_2$).} For $i=1,3$ let $\cR^*_i$ be the chain of $A^\circ$-pieces along $c_i$ on the inner (dual) side. Lemma~\ref{lem:W} gives an $\omega_2$-dual-open self-avoiding path $Y^*_i$ and a cross-cut $K^*_i$ of $A^\circ$ that lies in $D_i$ apart from its endpoints. The dual vertices adjacent to $\ff\Gamma$ on its inner side are vertices of $C_2^*$, so $Y^*_i$ is a path of $C_2^*$, and its edges that are not $\omega$-dual-open are bridge duals.

\emph{Step 3 (restriction to $A''$).} Let $c_i^\flat$ be the last-exit restriction of $c_i$ to $A''$. By Lemma~\ref{lem:lastexit}, $c_1^\flat,\ldots,c_{2m}^\flat$ are pairwise disjoint cross-cuts of $A''$ in this counterclockwise order; they are arcs of $\ff\Gamma$. Let $S''_i$ be the sector of $A''$ between $c_i^\flat$ and $c_{i+1}^\flat$, with boundary arcs $I''_i\subset\partial Q_s$ and $O''_i\subset\partial Q_{s'}$ (Lemma~\ref{lem:sectors}). Let $K$ be one of $K_1,\ldots,K_4,K^*_1,K^*_3$. Its endpoints lie on no loop, so $K$ is a cross-cut of $A^\circ$ disjoint from all $c_j$, in the sector $S_{i(K)}$ with $i(K_1)=2m$, $i(K_2)=i(K_3)=2$, $i(K_4)=4$, $i(K^*_1)=1$, $i(K^*_3)=3$. Lemma~\ref{lem:lastexit}, applied to the family $c_1,\ldots,c_{2m},K$, shows that $K^\flat$ lies in $S''_{i(K)}$ apart from its endpoints. By (W3), $K_i^\flat$ is the L-cross-cut of an open arm $\mathsf P_i$ across $(z;n_1,n_2)$, a sub-path of $Y_i$ up to reversal, and $(K^*_i)^\flat$ is the L-cross-cut of an $\omega_2$-dual-open arm $\psi_i$ across $(z;n_1,n_2)$. The arms $\mathsf P_i$ are sub-paths of the $Y_i$, so they inherit (a) and (b).

\emph{Step 4 (dual arms: pocket surgery in $A''$).} For $i=1,3$ let $E_i$ be the component of $A''\setminus\ff\Gamma$ that contains the L-cross-cut of $\psi_i$ without its endpoints (a connected set off $\ff\Gamma$, since $S_2\cap\ff\Gamma=\varnothing$). $E_i$ is connected, misses the cuts $c_j^\flat\subset\ff\Gamma$ and meets $S''_i$, so $E_i\subset S''_i$. Lemma~\ref{lem:PS} gives an $\omega$-dual-open arm $\Delta_i$ across $(z;n_1,n_2)$ whose L-cross-cut lies in $E_i\subset S''_i$ apart from its endpoints.

\emph{Step 5 (the word).} The L-cross-cuts of the six arms are cross-cuts of $A''$ disjoint from the cuts $c_j^\flat$, in the sectors $S''_1$ ($\Delta_1$), $S''_2$ ($\mathsf P_2,\mathsf P_3$), $S''_3$ ($\Delta_3$), $S''_4$ ($\mathsf P_4$) and $S''_{2m}$ ($\mathsf P_1$). By Lemma~\ref{lem:sectors}(c) their inner points lie in the open arcs $\inter I''_1$, $\inter I''_2$, $\inter I''_2$, $\inter I''_3$, $\inter I''_4$, $\inter I''_{2m}$, of which the distinct ones are pairwise disjoint and follow each other counterclockwise ($I''_4=I''_{2m}$ if $m=2$); likewise the outer points and the $O''_i$. So the word read from $\Delta_1$ is $0\,1\,1\,0\,1\,1$, for the inner and for the outer points. Arms of different types are disjoint. $\mathsf P_1,\ldots,\mathsf P_4$ are pairwise edge-disjoint and non-crossing by Step~1. $\Delta_1$ and $\Delta_3$ have disjoint L-cross-cuts; every edge of an arm contains a segment of its L-cross-cut, and every inner vertex lies on it, so $\Delta_1$ and $\Delta_3$ share no edge and no inner vertex. Hence $\omega\in A_{011011}(z;n_1,n_2)$.

For a type-$P$ loop exchange primal and dual throughout: the dual forms of Lemmas~\ref{lem:bridges}--\ref{lem:pockets}, Lemma~\ref{lem:W} for the other colours, and Lemma~\ref{lem:PS} for open arms and dual bridges. Lemma~\ref{lem:latticearms} covers both colours.
\end{proof}

\begin{remark}[Restriction]\label{rem:restriction}
For integers $n_1\le n_1'<n_2'\le n_2$, the sub-arms of the six arms of Lemma~\ref{lem:N} across $(z;n_1',n_2')$ (from the last vertex in $\Lam_{n_1'}(z)$, or $\Lam^*_{n_1'}(z)$, to the next vertex outside $\Lam_{n_2'}(z)$, or $\Lam^*_{n_2'}(z)$) have the same properties and the same word. Their L-cross-cuts are last-exit restrictions (Lemma~\ref{lem:latticearms}); apply Lemma~\ref{lem:lastexit} to $c_1^\flat,\ldots,c_{2m}^\flat$ together with one arm at a time, and repeat Step~5 in $A_h(n_1',n_2')$.
\end{remark}

In Lemma~\ref{lem:N} the arms $\mathsf P_2,\mathsf P_3$ (and $\mathsf P_1,\mathsf P_4$ when $m=2$) may share vertices; they lie in $S''_2$ by Lemma~\ref{lem:lastexit}, each taken alone with the cuts, so no disjointness between them is needed for the word. The arms of Lemma~\ref{lem:S6} are vertex-disjoint.

\section{A-priori bounds}\label{sec:apriori}

This section collects the arm estimates. Lemmas~\ref{lem:Q} and~\ref{lem:I11} are proved in Appendix~\ref{app:apriori}; they adapt standard arguments to edge-disjoint arms and to the reference loop.

\begin{lemma}[Quasi-multiplicativity and radius shifts]\label{lem:Q}
There are constants depending on $q$ only such that for real $1\le r\le R$:
\begin{enumerate}[label=(Q-\alph*),leftmargin=3em]
\item $\pi(r,R)\ge c_0(K)>0$ if $R\le Kr$;
\item $\pi(r,R)\ge c_1\pi(2r,R)$ if $R\ge8r$ (inner doubling);
\item $\pi(r,R)\ge c_1\pi(r,R/2)$ if $R\ge8r$ (outer halving);
\item $\pi(r,R)\ge c_2\pi(r,\rho)\pi(\rho,R)$ for $4r\le\rho\le R/4$;
\item $\pi(r,R)\le C_2\pi(r,\rho)\pi(\rho,R)$ for $r\le\rho\le R$;
\item $\pi(r,R)\le\pi(r',R')\le C_3\pi(r,R)$ for $r\le r'\le2r$ and $R/2\le R'\le R$ with $r'\le R'$;
\item $c_4\pi(r,R)\le\pi_{00}(r,R)\le C_4\pi(r,R)$.
\end{enumerate}
\end{lemma}

Quasi-multiplicativity for arm events is \cite[Proposition~6.3]{dmt-2021}; we prove it directly for the edge-disjoint $\pi$, so that no reading of ``disjoint'' enters here. The gluing step is that of \cite[App.~A, p.~48]{nqs-2023}, with the edge form of Menger's theorem in place of the vertex form.

\begin{lemma}[Three arms]\label{lem:three}
There are $\beta,C_\beta>0$, depending on $q$, such that for all $1\le r\le R$,
\[
 \pi_{100}(r,R)\le C_\beta(r/R)^\beta\pi(r,R)\qquad\text{and}\qquad\pi_{011}(r,R)\le C_\beta(r/R)^\beta\pi(r,R).
\]
\end{lemma}

\begin{proof}
$A_{100}=A_1\cap A_{00}$ with $A_1$ increasing and $A_{00}$ decreasing, so FKG gives $\pi_{100}\le\pi_1\pi_{00}$. Input~\ref{inp:onearm} gives $\pi_1(r,R)\le C(r/R)^c$, and (Q-g) gives $\pi_{00}\le C_4\pi$; take $\beta=c$. For $011$: $A_{011}=A_0\cap A_{11}$, FKG, and $\phi[A_0(r,R)]\le\pi_1(r+\frac12,R-\frac12)\le C(r/R)^c$ by $\Theta$.
\end{proof}

This is the random-cluster analogue of \cite[(2.3), p.~11]{nqs-2023}.

\subsection{Six-arm bounds}

\begin{inp}[{\cite[Lemma~7.9, first bound, with the definitions on p.~36]{dmt-2021}}]\label{inp:lem79}
Let $q\in[1,4)$ and $p=\pc$ (\cite[§7.3, p.~35]{dmt-2021}). For $K\ge0$, an arm in $\Lam_R\setminus\Lam_r$ of type $1$ (resp.\ $0$) with $K$ defects is a path crossing $\Lam_R\setminus\Lam_r$ which contains at most $K$ closed (resp.\ open) edges; for $K\ge1$, $A_\sigma(K;r,R)$ is the event that there exist $j$ disjoint arms with $K$ defects in total, from the inner to the outer boundary of $\Lam_R\setminus\Lam_r$, of types $\sigma_1,\ldots,\sigma_j$ when indexed in counterclockwise order. There exist $c_{19},C_{19}>0$ such that for every $K$ and every $R\ge r\ge1$,
\[
 \phi[A_{100100}(K;r,R)]\le C_{19}[1+\log(R/r)]^K(r/R)^{2+c_{19}}.
\]
\end{inp}

Duminil-Copin, Manolescu and Tassion call the bound ``a straightforward consequence of (6.9), the crossing estimates (1.11) and the quasi-multiplicativity (6.4)'', and refer to \cite[Proposition~17]{nolin-2008} for a proof in the case of percolation ``which adapts readily''.

\begin{remark}[The reading of ``disjoint'']\label{rem:Re}
\cite{dmt-2021} do not define ``disjoint'' for arms. We apply Input~\ref{inp:lem79} under the reading
\begin{itemize}
\item[(R-e)] arms of the same type are pairwise edge-disjoint and non-crossing; arms of different types are automatically disjoint.
\end{itemize}
The arms we feed in are of this kind: in Lemma~\ref{lem:N} the two primal arms in one outer sector may share a vertex, because the frontier walk is a closed trail, not a simple circuit, and can touch itself at a vertex ((F2)). We checked the reading against the proofs to which \cite{dmt-2021} refer. Their quasi-multiplicativity (6.4), well-separation (6.2) and the five-arm estimate behind (6.9) are proved by reference to Chelkak, Duminil-Copin and Hongler \cite{cdh-2013}, and the defects by reference to \cite[Proposition~17]{nolin-2008}. Chelkak, Duminil-Copin and Hongler work with edge-avoiding arms themselves: their upper bound for five arms of types $10110$ \cite[Corollary~1.5, p.~25]{cdh-2013} uses ``five mutually edge-avoiding arms'' with three primal arms starting at one vertex, and their quasi-multiplicativity \cite[Theorem~1.3, p.~4; proof pp.~23--24]{cdh-2013} is applied at inner radius $0$. Every use of disjointness in this chain (restriction to sub-annuli, mixing, conditioning on extremal arms, gluing in tubes, uniqueness of the five-arm configuration) holds for edge-disjoint non-crossing arms. The one step sensitive to the reading is blocking by an explored arm $\gamma$: the unexplored domain must be taken with the edges of $\gamma$ removed and its vertices kept, as \cite[p.~21]{cdh-2013} do (``the connected component $\Omega$ of $R_n\setminus\gamma_k$''); planar duality then anchors blocking crossings on edges of $\gamma$, which block every edge-disjoint arm of the same type. A planar fact is also used: same-type non-crossing arms that touch are cyclically adjacent. So in $100100$ only the pairs $(2,3)$ and $(5,6)$ can touch, and in $101010$ no two arms touch, so Input~\ref{inp:cor67} below needs no reading. This check is at the level of the sketched proofs (\cite[p.~19]{cdh-2013}: they ``only sketch the proofs''); the bound for $100100$ without defects is asserted in \cite{dmt-2021} but not written out; and \cite{nolin-2008} counts defects per arm, \cite{dmt-2021} in total, which is harmless at $K=1$. Only the upper half (B-up) of Theorem~\ref{thm:main} depends on this reading, through Lemma~\ref{lem:I3} and Corollary~\ref{cor:U3}.
\end{remark}

\begin{lemma}[Six arms with the pinch word]\label{lem:I3}
There are $c_3,C>0$ such that for all $z\in\Z^2$ and $1\le r\le R$,
\[
 \phi[A^\diamond_{100100}(z;r,R)]\le C(r/R)^{2+c_3}.
\]
\end{lemma}

\begin{proof}
For $R<8r$ the bound holds with $C\ge8^{2+c_3}$. For $R\ge8r$, after rounding $r$ up and $R$ down to integers, \eqref{eq:dmt-inclusion} under (R-e) gives $A^\diamond_{100100}(z;r,R)\subset z+A^{\DMT}_{100100}(r+1,R-1)\subset z+A^{\DMT}_{100100}(1;r+1,R-1)$, since arms without defects are arms with at most one defect in total (\cite{dmt-2021} define $A_\sigma(K;r,R)$ for $K\ge1$). Input~\ref{inp:lem79} and translation invariance give at most $C_{19}[1+\log((R-1)/(r+1))]((r+1)/(R-1))^{2+c_{19}}\le C(r/R)^{2+c_{19}/2}$; take $c_3=c_{19}/2$.
\end{proof}

Lemma~\ref{lem:I3} plays the role of the six-arm estimate \cite[(2.4)]{nqs-2023} for the word $\mathrm{BWWBWW}$. No defects occur in Lemma~\ref{lem:N}, since the possible bridge duals are removed by the pocket surgery; $K=1$ is used only because \cite{dmt-2021} define the events with defects for $K\ge1$. The pinch word is $100100$ for a type-$P$ loop and a rotation of $011011$ for a type-$D$ loop; Corollary~\ref{cor:U3} maps the second case to the first by $\Theta$, so that the word is always read at a lattice centre.

\begin{corollary}[Four frontier crossings]\label{cor:U3}
For $1\le a\le b/16$ and $N\ge b$, let $\mathsf U(N;a,b)$ be the event that for some $z\in\cl Q_N$ the frontier loop of some loop of $\omega$ has at least four crossings of $A(z;a,b)$. Then
\[
 \phi[\mathsf U(N;a,b)]\le C(N/a)^2(a/b)^{2+c_3}.
\]
\end{corollary}

\begin{proof}
For $z\in\cl Q_N$ pick $z'\in(\lfloor a\rfloor\Z)^2\subset\Z^2$ with $|z-z'|\le a/2$. For small $\delta>0$, each of the four crossings of $A(z;a,b)$ by the frontier loop contains its last-exit sub-arc from $\partial Q_{a+\delta}(z)$ to $\partial Q_{b-\delta}(z)$. These sub-arcs are pairwise disjoint even when two crossings share an endpoint on a square, and they join $\cl Q_{2a}(z')$ to $\R^2\setminus Q_{b-a}(z')$.
\begin{itemize}
\item \emph{Type-$P$ loop.} Lemma~\ref{lem:N} at the lattice centre $z'$ gives $A^\diamond_{100100}(z';\lfloor2a\rfloor+2,\lceil b-a\rceil-3)$, realized by a family of Lemma~\ref{lem:N}.
\item \emph{Type-$D$ loop.} Apply $\Theta$. The loops of $\Theta\omega$ are those of $\omega$ translated by $v$, with primal and dual exchanged, so $\Gamma+v$ is a type-$P$ loop of $\Theta\omega$, and its frontier loop is $\ff\Gamma+v$ (the frontier construction is symmetric under exchanging primal and dual). Its four disjoint arcs join $\cl Q_{2a+1/2}(z')$ to $\R^2\setminus Q_{b-a-1/2}(z')$. Lemma~\ref{lem:N} for $\Theta\omega$ at $z'$ gives $A^\diamond_{100100}(z';\lfloor2a+\frac12\rfloor+2,\lceil b-a-\frac12\rceil-3)$ for $\Theta\omega$, and $\phi\circ\Theta^{-1}=\phi$.
\end{itemize}
In both cases $b-a-\frac12\ge2a+\frac12+8$ (as $a\ge1$ and $b\ge16a$), and Lemma~\ref{lem:I3} bounds the probability by $C((2a+3)/(b-a-4))^{2+c_3}\le C'(a/b)^{2+c_3}$. Take a union bound over the at most $(2N/\lfloor a\rfloor+3)^2$ points $z'$.
\end{proof}

\begin{inp}[{\cite[Corollary~6.7, (6.9)]{dmt-2021}}]\label{inp:cor67}
Fix $1\le q<4$. There exist $c_{10},C_{10}>0$ such that for every $R\ge r\ge1$, $\phi[A_{101010}(r,R)]\le C_{10}(r/R)^{2+c_{10}}$, the arms being disjoint and indexed in counterclockwise order as in \cite[§6, p.~24]{dmt-2021}.
\end{inp}

The proof in \cite{dmt-2021} is a sketch: conditionally on the first five arms, an additional dual arm costs $(r/R)^c$ by their Theorem~1.2, and the five-arm event has probability of order $(r/R)^2$ by their (6.6).

\begin{lemma}[Six alternating arms]\label{lem:I4}
There are $c_4',C>0$ such that for all $z\in\Z^2$ and $1\le r\le R$, $\phi[A^\diamond_{101010}(z;r,R)]\le C(r/R)^{2+c_4'}$.
\end{lemma}

\begin{proof}
Input~\ref{inp:cor67} with $c_4'=c_{10}$, via \eqref{eq:dmt-inclusion} for $R\ge8r$; $010101$ is a rotation of $101010$. The six arms of Lemma~\ref{lem:S6} are vertex-disjoint, so $A^\diamond$ applies and no reading of ``disjoint'' is involved.
\end{proof}

\begin{corollary}[Six interface crossings]\label{cor:U4}
For $1\le a\le b/16$ and $N\ge b$, the probability that for some $z\in\cl Q_N$ the loops of $\omega$ have at least six crossings of $A(z;a,b)$ is at most $C(N/a)^2(a/b)^{2+c_4'}$.
\end{corollary}

\begin{proof}
As for Corollary~\ref{cor:U3}, with Lemma~\ref{lem:S6} and Lemma~\ref{lem:I4} in place of Lemmas~\ref{lem:N} and~\ref{lem:I3}.
\end{proof}

Corollary~\ref{cor:U4} is the plane replacement of the boundary three-arm bound used in the box with monochromatic boundary conditions \cite[proof of Lemma~2.3, pp.~13--14]{nqs-2023}: a point where a child loop touches the reference loop carries two strands of the reference loop and four of the child. In the proof of Theorem~\ref{thm:main} it enters through its continuum version, Proposition~\ref{prop:sixstrand}.

\subsection{Arms to the reference loop}

\begin{lemma}[Arms to the reference loop]\label{lem:I11}
There are $c,C>0$, depending on $q$ only, such that for $R\ge16$, $1\le n\le R/8$, and every loop $\ell$ with $\{L_R=\ell\}\subset G_R$,
\begin{align*}
 c\,\pi(n,R)&\le\phi[A_{11}(\Lam_n\to V_\ell)\mid L_R=\ell,\ T=P]\le C\,\pi(n,R),\\
 c\,\pi(n,R)&\le\phi[A_{00}(\Lam^*_n\to V^*_\ell)\mid L_R=\ell,\ T=D]\le C\,\pi(n,R).
\end{align*}
Hence, averaging over $\ell$,
\[
 c\,\pi(n,R)\,\phi[T=P,G_R]\le\phi[A_{11}(\Lam_n\to V_L)\cap G_R\cap\{T=P\}]\le C\,\pi(n,R)\,\phi[T=P,G_R].
\]
\end{lemma}

By \ref{P4}--\ref{P5}, $\liminf_R\phi[T=P,G_R]>0$; this uses Input~\ref{inp:D1}. We write $c_{11}$ for the lower constant.

\section{The continuum}\label{sec:continuum}

This section proves the almost-sure facts about $\Gamma$ that the comparison needs, the Markov property at $L$, the identification of the loop of \cite{nqs-2023} with the fill-maximum, and the value of $\Pp[\Erel_s]$. Everything is conditional on Input~\ref{inp:D1}.

\subsection{No six-strand points}

Let $\lambda$ be a loop, $z\in\C$ and $0<r<R$. A \emph{crossing} of the Euclidean annulus $\{r<|w-z|<R\}$ by $\lambda$ is a closed parameter arc $[s,t]$ with $\{|\lambda(s)-z|,|\lambda(t)-z|\}=\{r,R\}$ and $r<|\lambda(u)-z|<R$ for $u\in(s,t)$. $N_\Gamma(z;r,R)$ is the largest number of crossings of this annulus by loops of $\Gamma$, the crossings by each single loop being on parameter arcs with pairwise disjoint interiors. A point $z$ is a \emph{six-strand point} of $\Gamma$ if there is $R>0$ with $N_\Gamma(z;r,R)\ge6$ for every $r\in(0,R)$.

\begin{proposition}[No six-strand points]\label{prop:sixstrand}
For every $q\in[1,4)$, almost surely $\Gamma$ has no six-strand point.
\end{proposition}

\begin{proof}
The template is \cite[proof of Lemma~3.1(2)]{pei-2026-thermal}. Fix $k\in\mathbb N$ and a rational $R\in(0,1)$, and for $r\in(0,R/100)$ let $B(k,R,r)=\{\exists z\in\cl B(0,k):N_\Gamma(z;r,R)\ge6\}$. $N_\Gamma(z;r,R)$ is non-increasing in $R$, since a crossing of the annulus with outer radius $R'\ge R$ contains a crossing of the one with outer radius $R$. So the event that a six-strand point exists is contained in $\bigcup_{k,R}\bigcap_rB(k,R,r)$, and it suffices to show that the outer probability $\Pp^*(B(k,R,r))$ tends to $0$ as $r\downarrow0$.

\emph{Step 1 (transfer to the lattice).} Take $R_n\to\infty$ and the coupling of \ref{P2}. A loop of $\Gamma$ crossing the annulus around $z\in\cl B(0,k)$ from $r$ to $R$ has diameter greater than $R/2$ and meets $\cl B(0,k+1)$; by \ref{P1}(a) there are finitely many such loops. For large $n$ each of them is matched, with uniform distance $e_n\to0$ modulo reparametrization, and distinct loops are matched to distinct, hence disjoint, lattice loops. Fix an outcome in $B(k,R,r)$ and let $n$ be so large that $e_n<r/4$. Let $[s,t]$ be one of the six crossings, by a loop $\lambda$, and $\lambda_n\circ\psi$ its match with $\sup|\lambda_n\circ\psi-\lambda|\le e_n$. At $s$ the lattice curve is within $e_n$ of the circle of radius $r$ about $z$, and at $t$ it is at distance at least $R-e_n$ from $z$. So $[s,t]$ contains a closed sub-arc $[s',t']$ crossing the annulus from $r+2e_n$ to $R-2e_n$, with $s<s'$ and $t'<t$: at the inner end time the lattice curve has radius at most $r+e_n<r+2e_n$, and at the outer end time at least $R-e_n>R-2e_n$, so the passage times lie strictly inside $(s,t)$. Crossings by the same $\lambda$ have parameter arcs with disjoint interiors, so the sub-arcs $[s',t']$ are pairwise disjoint closed arcs, and their images under the simple loop $\lambda_n$ are disjoint. Hence $R_n^{-1}\Gamma(\omega_n)$ has six pairwise disjoint arcs of interface loops crossing the annulus around $z$ from $2r$ to $R/2$. Take $w\in r\Z^2$ with $|w-z|\le r$; each of the six arcs contains a crossing of the annulus around $w$ from $3r$ to $R/3$. Scaling by $R_n$, $\omega_n$ has six pairwise disjoint arcs of interface loops crossing the Euclidean annulus around $R_nw$ from radius $3rR_n$ to $RR_n/3$.

\emph{Step 2 (six arms).} Let $z_n\in\Z^2$ be a lattice point nearest to $R_nw$, so $|z_n-R_nw|\le\frac12$. An arc as in Step~1 starts at sup-distance at most $3rR_n$ from $R_nw$ and ends at sup-distance at least $RR_n/(3\sqrt2)$ from it. So it joins $\cl Q_{a_n}(z_n)$ to $\R^2\setminus Q_{b_n}(z_n)$, where $a_n=3rR_n+\frac12$ and $b_n=RR_n/(3\sqrt2)-\frac12$. For $n$ large, $b_n\ge a_n+8$ (as $r<R/100$). Lemma~\ref{lem:S6} gives $\omega_n\in A_{101010}(z_n;\lfloor a_n\rfloor+2,\lceil b_n\rceil-3)$, realized by six pairwise vertex-disjoint arms; here $\lfloor a_n\rfloor+2\le3rR_n+3$ and $\lceil b_n\rceil-3\ge RR_n/(3\sqrt2)-4$.

\emph{Step 3 (union bound).} By Lemma~\ref{lem:I4}, translation invariance, and $(3rR_n+3)/(RR_n/(3\sqrt2)-4)\to9\sqrt2\,r/R<40r/R$, for each $w$ and all large $n$ the probability of this six-arm event is at most $C(40r/R)^{2+c_4'}$. There are at most $C(k/r)^2$ points $w\in r\Z^2\cap\cl B(0,k+1)$. On the coupling space, $\1_{B(k,R,r)}\le\liminf_n\1_{F_n}$, where $F_n$ is the event that some $w$ has this six-arm event. Fatou's lemma gives $\Pp^*(B(k,R,r))\le Ck^2r^{-2}(40r/R)^{2+c_4'}\to0$ as $r\downarrow0$.
\end{proof}

\begin{corollary}[Double and triple points]\label{cor:sixstrand}
Almost surely: (a) no loop of $\Gamma$ has a triple point; (b) no double point of a loop of $\Gamma$ lies on another loop of $\Gamma$; (c) no point lies on three distinct loops of $\Gamma$.
\end{corollary}

\begin{proof}
Each configuration gives a six-strand point. Take (b): $\lambda(u)=\lambda(u')=z$ with $u\ne u'$, $z\in\mu$, $\mu\ne\lambda$. Choose $R<\frac12\min\{\diam\lambda([u,u']),\diam\lambda([u',u]),\diam\mu\}$; each of the two arcs of $\lambda$ contains a point at distance greater than $R$ from $z$. Define the times $a_1=\sup\{s\in[u',u]:|\lambda(s)-z|\ge R\}$, $b_1=\inf\{s\in[u,u']:|\lambda(s)-z|\ge R\}$, $a_2=\sup\{s\in[u,u']:|\lambda(s)-z|\ge R\}$ and $b_2=\inf\{s\in[u',u]:|\lambda(s)-z|\ge R\}$. For $r\in(0,R)$ this gives four crossings of the annulus by $\lambda$: $[a_1,c_1]$ with $c_1$ the first time after $a_1$ at distance $r$; $[d_1,b_1]$ with $d_1$ the last time before $b_1$ at distance $r$; and similarly around $u'$. Their interiors are disjoint, because $a_1<c_1<u<d_1<b_1\le a_2<c_2<u'<d_2<b_2$ cyclically. The loop $\mu$ adds two crossings around its visit to $z$. Parts (a) and (c) are the same count.
\end{proof}

This agrees with \cite[Remark~5.3]{miller-wu-2013} (chordal SLE$_{\kappa'}$ has no triple points for $\kappa'\in(4,8)$); we do not use it.

\subsection{Plane fill and relative fill}

\begin{lemma}[Plane and relative fill]\label{lem:C3}
Let $U\subset\C$ be a bounded simply connected domain with locally connected boundary, and $g:\cl\D\to\cl U$ the continuous extension of a conformal map $\D\to U$. Let $\lambda_\D$ be a loop in $\cl\D$ such that $\lambda_\D^{-1}(\partial\D)$ has empty interior in the circle. Put $T=\lambda_\D\cap\partial\D$, $F=\Fill(\lambda_\D)$ and $\lambda=g\circ\lambda_\D$. If $g$ is injective on $T$, then:
\begin{enumerate}[label=(\roman*)]
\item $\Fill(\lambda)=g(F)$ and $U_\infty(\lambda)=\C\setminus g(F)$;
\item $\partial\Fill(\lambda)\cap U=g(\partial F\cap\D)$ and $\partial\Fill(\lambda)\subset g(\partial F)$;
\item for $z\in U\setminus\lambda$: $z\in\Fill(\lambda)$ if and only if $g^{-1}(z)\in F$;
\item if $\mu_\D$ satisfies the same hypotheses and $\mu=g\circ\mu_\D$, then $\Fill(\lambda)\subset\Fill(\mu)$ if and only if $\Fill(\lambda_\D)\subset\Fill(\mu_\D)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $g$ is injective on $F$: it is injective on $\D$ and on $T$, and $g(\D)=U$ is disjoint from $g(\partial\D)=\partial U$. Also $F\cap\partial\D=T$, because points of $\partial\D\setminus\lambda_\D$ lie in $U_\infty(\lambda_\D)$ ($\C\setminus\cl\D$ is connected, unbounded and avoids $\lambda_\D$, and every point of $\partial\D\setminus\lambda_\D$ is adjacent to it). So $g|_F$ is a homeomorphism onto $K=g(F)$. $F$ is full; by Alexander duality \cite[Ch.~6, §2]{spanier-1966}, $\check H^1(F)=0$, hence $\check H^1(K)=0$, so $S^2\setminus K$ is connected, and so is $\C\setminus K$. Write $\C\setminus\lambda=(\C\setminus K)\sqcup(K\setminus\lambda)$. By injectivity $K\setminus\lambda=g(F\setminus\lambda_\D)$. $F\setminus\lambda_\D$ is the union of the bounded components $Y$ of $\C\setminus\lambda_\D$, and each $Y\subset\D$. Each $g(Y)$ is open, connected and avoids $\lambda$; since $\cl Y$ is compact, $\partial g(Y)\subset g(\cl Y)\setminus g(Y)\subset g(\partial Y)\subset\lambda$. So $g(Y)$ is a bounded component of $\C\setminus\lambda$. $\C\setminus K$ is connected, unbounded and contained in $\C\setminus\lambda$, so it lies in $U_\infty(\lambda)$, and $U_\infty(\lambda)=\C\setminus K$.

(ii)--(iii) Points of $g(\inter F\cap\D)$ are interior points of $K$. If $f\in\partial F\cap\D$, then $g(f)$ is a limit of points of $g(\D\setminus F)\subset\C\setminus K$, so $g(f)\in\partial K$. $T\subset\partial F$, since points of $\partial\D$ are limits of points of $\C\setminus\cl\D$. This gives (ii); (iii) is (i) read on $U$.

(iv) ``$\Leftarrow$'' is clear from (i). For ``$\Rightarrow$'': $g(F_\lambda)\subset g(F_\mu)$ gives $F_\lambda\cap\D\subset F_\mu\cap\D$, by injectivity on $\D$ and $g(\D)\cap g(\partial\D)=\varnothing$. Since $\lambda_\D^{-1}(\partial\D)$ has empty interior, $T\subset\cl(\lambda_\D\cap\D)$, so $F_\lambda\subset\cl(F_\lambda\cap\D)\subset F_\mu$.
\end{proof}

Injectivity on $T$ is the right hypothesis. Let $U$ be $\D$ minus a closed disc tangent internally to $\partial\D$ at $1$; the point $1$ carries two prime ends. A loop touching $\partial U$ at $1$ through one prime end has the same plane and relative fills; a loop touching it through both encloses, in the plane, the region between itself and the tangent disc, which is relatively outside.

\subsection{Non-crossing and the Markov property at \texorpdfstring{$L$}{L}}

\begin{inp}[{Non-crossing, \cite[Definition~2.5, p.~8; (2.8), p.~10; p.~9]{gmq-2021}}]\label{inp:NC}
For $\kappa\in(4,8)$, the whole-plane CLE$_\kappa$ and the CLE$_\kappa$ in a domain bounded by a curve are almost surely non-crossing: for any finite collection $\gamma_0,\gamma_1,\ldots,\gamma_n$ of loops and any arc $\alpha_0$ of $\gamma_0$, with $\tilde\alpha_0$ the complementary arc, (1) $\alpha_0$ does not trace $\tilde\alpha_0\cup\gamma_1\cup\cdots\cup\gamma_n$ for any non-trivial interval of time, and (2) $\alpha_0$ is contained in the closure of a single component of the complement of $\tilde\alpha_0\cup\gamma_1\cup\cdots\cup\gamma_n$ (there is a third condition, which we do not use).
\end{inp}

Gwynne, Miller and Qian assert these with one-line reasons; for the whole-plane ensemble, the exploration curves ``do not cross or trace themselves or each other'' \cite[p.~10]{gmq-2021}. We read ``trace'' as ``stay in the set''. Then: (NC0) the loops are distinct (the sentence after their Definition~2.5); (NC1) no arc of a loop is contained in another loop (condition (1) with $n=1$); (NC2) each loop lies in the closure of a single component of the complement of any other loop. For (NC2): by (2), every arc $\alpha_0$ of $\gamma_0$ lies in the closure of one component of $\C\setminus(\tilde\alpha_0\cup\gamma_1)$, hence of one component $V(\alpha_0)$ of $\C\setminus\gamma_1$. Cover $\gamma_0$ by two arcs $\alpha_0,\alpha_0'$ overlapping in an arc $\sigma$. If $V(\alpha_0)\ne V(\alpha_0')$, then $\sigma\subset\cl V(\alpha_0)\cap\cl V(\alpha_0')\subset\gamma_1$, contradicting (NC1). So $\gamma_0\subset\cl V(\alpha_0)$.

\begin{lemma}[Markov property at $L$]\label{lem:markov}
Almost surely on $G$:
\begin{enumerate}[label=(\alph*)]
\item every $\lambda\in\Gamma_L$ has a unique lift $\lambda_\D$, a loop in $\cl\D$ with $g_L\circ\lambda_\D=\lambda$, and $\lambda_\D^{-1}(\partial\D)=\lambda^{-1}(\partial D_L)$ has empty interior;
\item with $\Gamma_\D=\{\lambda_\D:\lambda\in\Gamma_L\}$, for bounded Borel $F$ on loops and $H$ on loop collections,
\[
 \E[F(L)H(\Gamma_\D)\1_G]=\E[F(L)\1_G]\cdot\E[H(\CLE_\kappa(\D))],
\]
where $\CLE_\kappa(\D)$ is the nested CLE$_\kappa$ in $\D$.
\end{enumerate}
So, given $G$ and $L$, $\Gamma_\D$ is a nested CLE$_\kappa$ in $\D$ independent of $L$, and $\Gamma_L=g_L(\Gamma_\D)$.
\end{lemma}

\begin{proof}
Fix $n\ge4$ and use the coupling of \ref{P6} of $\Gamma$ with the nested CLE$_\kappa$ $\Gamma^{(n)}$ in $n\D$. Let $\cG_n$ be its good event intersected with $\{\tau(\Gamma)>6\theta_n\}$; $\Pp[\cG_n^c]\to0$. On $\cG_n$, $G(\Gamma)=G(\Gamma^{(n)})$ and, on $G$, $L^{(n)}=\varphi_n(L)=L_J$ with $J=\min\{k:M(L_k)<1\}$.

\emph{(1) Markov property in $n\D$.} Let $U=A_J$ and $g_U:\D\to U$ the conformal map with $g_U(0)=0$, $g_U'(0)>0$, extended to $\cl\D$. By \ref{P6} (\cite[Proposition~1]{ssw-2009} iterated at the stopping generation $J$, conformal invariance, and the continuous extension for the non-Jordan domain $U$), conditionally on $L_1,\ldots,L_J$ and on $G^{(n)}\in\sigma(L_1,\ldots,L_J)$, the loops of the subtree of $A_J$ form $\Gamma^{(n)}_U=g_U(\Gamma^{(n)}_\D)$, with $\Gamma^{(n)}_\D$ a nested CLE$_\kappa$ in $\D$ independent of $(L_1,\ldots,L_J)$.

\emph{(2) No rogue loops in $n\D$.} Almost surely $\Gamma^{(n)}_U=\{\varrho\in\Gamma^{(n)}:\varrho\ne L_J,\ \varrho\subset\cl U\}$. ``$\subset$'': the subtree loops lie in $g_U(\cl\D)=\cl U$. ``$\supset$'': a loop $\varrho$ outside the subtree is disjoint from $A_J$. By \cite[Proposition~1]{ssw-2009} (``an independent CLE$_\kappa$ in each component''), iterated, either $\varrho$ is a loop of the CLE in a domain $W$ with $W\cap A_J=\varnothing$, or $\varrho$ is a first-level loop of the CLE in some $A_{k-1}$ with $k\le J$; in the second case $\varrho$ avoids the component $A_k\supset A_J$ of $A_{k-1}$ minus those loops. So $\varrho\cap U=\varnothing$, and if $\varrho\subset\cl U$ then $\varrho\subset\partial U\subset L_J$. Then every arc of $\varrho$ traces $L_J$, which (NC1) for CLE$_\kappa$ in $n\D$ (Input~\ref{inp:NC}) excludes.

\emph{(3) Transport.} On $\cG_n\cap G$, $\cl D_L\subset\cl Q_1\subset B(0,3)$ and $\varphi_n(D_L)=D_{\varphi_nL}=U$ (\ref{P6}). So $\varphi_n$ maps $\Gamma_L$ bijectively onto the set in (2), which is $\Gamma^{(n)}_U$. $\varphi_n^{-1}\circ g_U$ is a conformal map $\D\to D_L$ fixing $0$ with positive derivative, because $\varphi_n'(0)=1$; hence it equals $g_L$, and the continuous extensions agree. So $\Gamma_L=g_L(\Gamma^{(n)}_\D)$: every $\lambda\in\Gamma_L$ has a lift in $\Gamma^{(n)}_\D$.

\emph{(4) Unique lifts (part (a)).} If $\lambda\in\Gamma_L$ had $\lambda^{-1}(\partial D_L)$ containing an interval, that arc of $\lambda$ would trace $L\supset\partial D_L$, which (NC1) for the whole-plane CLE$_\kappa$ excludes almost surely (Input~\ref{inp:NC}, with \cite[Remark~2.6]{gmq-2021}). So $\lambda^{-1}(D_L)$ is dense in the circle, two lifts agree on it because $g_L$ is injective on $\D$, and hence everywhere. Consequently $\Gamma_\D=\Gamma^{(n)}_\D$ on $\cG_n\cap G$.

\emph{(5) The law (part (b)).} Let $F$ be bounded and Lipschitz for the uniform metric modulo reparametrization, and $H$ bounded Borel. On $\cG_n\cap G$, $d(L,L^{(n)})\le3\theta_n$, $\Gamma_\D=\Gamma^{(n)}_\D$ and $\1_G=\1_{G^{(n)}}$. So
\[
 \bigl|\E[F(L)H(\Gamma_\D)\1_G]-\E[F(L_J)H(\Gamma^{(n)}_\D)\1_{G^{(n)}}]\bigr|\le2\|F\|\|H\|\,\Pp[\cG_n^c]+\|H\|\,\mathrm{Lip}(F)\,3\theta_n.
\]
By (1), the second expectation equals $\E[F(L_J)\1_{G^{(n)}}]\cdot\E[H(\CLE_\kappa(\D))]$. The same estimate with $H\equiv1$ identifies the limit of $\E[F(L_J)\1_{G^{(n)}}]$ as $\E[F(L)\1_G]$. Let $n\to\infty$. Bounded Lipschitz functions determine finite Borel measures on a metric space, so the identity extends to bounded Borel $F$.

\emph{Measurability.} $\Gamma_\D$ is a function of $\Gamma$. In the $n$-th coupling it agrees with the measurable $\Gamma^{(n)}_\D$ off an event of probability at most $\Pp[\cG_n^c]$. So for each Borel set $A$ the outer and inner measures of $\{\Gamma_\D\in A\}$ differ by at most $2\Pp[\cG_n^c]\to0$, and $\Gamma_\D$ is measurable for the completion of $\Pp$; the same holds for the events $E_s$ and $\Erel_s$. All statements are on $G$, and each $\cG_n$ is taken measurable. Where part (b) is applied to a joint function of $(L,\Gamma_\D)$ (Proposition~\ref{prop:value}), it extends from products by a monotone-class argument, using that $L\mapsto g_L$ is measurable (continuity of the normalized uniformizing map under kernel convergence, \cite[Theorem~1.8]{pommerenke-1992}). Events transferred from the lifted collection to a nested CLE$_\kappa$ in $\D$ are universally measurable, which is enough.
\end{proof}

\begin{remark}[The normalization $\varphi_n'(0)=1$]\label{rem:rotation}
It is inessential. Without it, $\varphi_n^{-1}\circ g_U=g_L\circ\mathcal R_n$ with $\mathcal R_n$ a rotation by an angle at most $\arcsin\theta_n$, and for Lipschitz $H$ the estimate in step (5) gives the same limit, by rotation invariance of CLE$_\kappa$ in $\D$.
\end{remark}

This is the restriction to the loops in $\cl D_L$ of the conditional statement left open in \cite{pei-2026-thermal}, proved by the route used there (nested CLE in $n\D$ and the coupling of \cite{mww-2015}), with non-crossing for the identification of loops.

\begin{proposition}[Plane fills inside $L$]\label{prop:C5}
Almost surely on $G$:
\begin{enumerate}[label=(\alph*)]
\item for every $\lambda\in\Gamma_L$, $g_L$ is injective on $\lambda_\D\cap\partial\D$; hence the conclusions of Lemma~\ref{lem:C3} hold with $U=D_L$ and $g=g_L$ for all loops of $\Gamma_L$ at once. In particular $\Fill(\lambda)=g_L(\Fill(\lambda_\D))$, $\partial\Fill(\lambda)\cap D_L=g_L(\partial\Fill(\lambda_\D)\cap\D)$, and $\lambda$ disconnects $0$ from $\infty$ if and only if $\lambda_\D$ does;
\item $\cC=g_L(\cC_\D)$ with fill inclusions preserved, where $\cC_\D$ is the set of loops of $\Gamma_\D$ that disconnect $0$ from $\infty$; and fill-maximal elements of $\cC$ exist.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Suppose $t\ne t'$ in $\lambda_\D\cap\partial\D$ have $g_L(t)=g_L(t')=z$, with $\lambda_\D(u)=t$ and $\lambda_\D(u')=t'$, so $u\ne u'$. On each of the two arcs between $u$ and $u'$, $\lambda_\D$ moves between distinct points, and by Lemma~\ref{lem:markov}(a) each arc contains times mapped into $\D$, where $g_L\circ\lambda_\D\in D_L\not\ni z$. So $z$ is a double point of $\lambda$. But $z\in\partial D_L\subset L$ and $L\ne\lambda$, which Corollary~\ref{cor:sixstrand}(b) excludes. The hypothesis on the interior is Lemma~\ref{lem:markov}(a).

(b) No loop passes through $0$ (\ref{P1}(b)). By (a) and Lemma~\ref{lem:C3}(iii), $\lambda\in\cC$ if and only if $\lambda_\D\in\cC_\D$, and by Lemma~\ref{lem:C3}(iv) fill inclusions correspond. If $\lambda\in\cC$, the loops $\mu\in\cC$ with $\Fill(\mu)\supset\Fill(\lambda)$ have diameter at least $\diam\lambda$ and meet $\cl Q_1$; by \ref{P1}(a) there are finitely many, so a maximal one exists.
\end{proof}

\subsection{Nested fills}

Let $\Omega_1$ be the intersection of the almost-sure events of \ref{P1}, Corollary~\ref{cor:sixstrand}, Input~\ref{inp:NC}, Lemma~\ref{lem:markov}, and, on $G$, the existence of $\lambda_1\in\Gamma_L$ with nonzero winding about $0$. The last event has full probability on $G$ by Lemma~\ref{lem:markov}: a nested CLE$_\kappa$ in $\D$ has a loop with nonzero winding about $0$ (\ref{P6}), and its image under $g_L$ has the same winding. So $\Pp[\Omega_1]=1$.

\begin{lemma}[No shared boundary]\label{lem:noshared}
On $\Omega_1$: if $\lambda\ne\mu$ are loops of $\Gamma$ and $\Omega$ is a component of $\hC\setminus\lambda$, then $\partial\Omega\not\subset\mu$.
\end{lemma}

\begin{proof}
Suppose $\partial\Omega\subset\mu$. $\Omega$ is simply connected (a complementary component of a continuum in $\hC$), and $\partial\Omega\subset\lambda$ is locally connected (Torhorst). Let $g:\D\to\Omega$ be conformal, with $g^{-1}(\infty)=0$ if $\infty\in\Omega$; it extends continuously to a map $\beta:\partial\D\to\partial\Omega$, onto \cite[Theorem~2.1]{pommerenke-1992}.

(i) \emph{$\beta$ is injective.} Let $\beta(t)=\beta(t')=z$ with $t\ne t'$. Join $t$ to $t'$ by a circular arc $c$ in $\D$ avoiding $0$. Then $J=g(c)\cup\{z\}$ is a Jordan curve in $\hC$ with $J\setminus\{z\}\subset\Omega$. The two components of $\D\setminus c$ are mapped into the two different components of $\hC\setminus J$ ($g$ is a local homeomorphism across $c$). $\beta$ is not constant on either arc of $\partial\D\setminus\{t,t'\}$ (a conformal map with constant boundary values on an arc is constant, by reflection). So both components of $\hC\setminus J$ contain points of $\partial\Omega\subset\lambda$, while $\lambda\cap J\subset\{z\}$. Hence $\lambda^{-1}(z)$ separates the circle into at least two non-empty open sets, so it has at least two points, and $z$ is a double point of $\lambda$. But $z\in\partial\Omega\subset\mu$, which Corollary~\ref{cor:sixstrand}(b) excludes.

(ii) \emph{$\lambda$ is a simple parametrization of $\partial\Omega$.} By (i) and \cite[Theorem~2.6]{pommerenke-1992}, $J_0=\partial\Omega$ is a Jordan curve. No point of $J_0\subset\mu$ is a double point of $\lambda$ (Corollary~\ref{cor:sixstrand}(b)). So $\lambda$ restricted to the closed set $\lambda^{-1}(J_0)$ is a continuous bijection onto $J_0$, hence a homeomorphism. A proper closed subset of the circle is not homeomorphic to a circle, so $\lambda^{-1}(J_0)$ is the whole circle.

(iii) \emph{The same for $\mu$.} Every point of $\lambda=J_0$ lies on $\mu$, so by Corollary~\ref{cor:sixstrand}(b), with the roles exchanged, no point of $J_0$ is a double point of $\mu$, and as in (ii) $\mu$ is a simple parametrization of $J_0$.

(iv) Two simple parametrizations of a Jordan curve differ by a homeomorphism of the circle, so every arc of $\lambda$ lies in $\mu=J_0$, with $\lambda\ne\mu$. This contradicts (NC1), which covers both orientations.
\end{proof}

\begin{lemma}[Nested fills]\label{lem:nested}
On $\Omega_1\cap G$:
\begin{enumerate}[label=(\alph*)]
\item for distinct $\lambda,\mu\in\cC$, either $\Fill(\lambda)\subsetneq\Fill(\mu)$ or $\Fill(\mu)\subsetneq\Fill(\lambda)$;
\item $\cC\ne\varnothing$, and $\cC$ has a unique fill-maximum $\gamma$;
\item for every compact connected $K$ with $0\in K\subset\cl Q_{1/2}$: $\partial\Fill(\gamma)\cap K=\varnothing$ if and only if some loop of $\Gamma_L$ shields $K$.
\end{enumerate}
In particular, on $\Omega_1$, $E_s=G\cap\{\text{no loop of }\Gamma_L\text{ shields }\cl B_s\}$, $\Ebox_s=G\cap\{\partial\Fill(\gamma)\cap\cl Q_s\ne\varnothing\}$, and $E_s\subset\Ebox_s\subset E_{\sqrt2s}$ for $s\le1/(10\sqrt2)$.
\end{lemma}

\begin{proof}
(a) By (NC2), $\mu\subset\cl Y$ for one component $Y$ of $\C\setminus\lambda$. If $Y$ is bounded, $\cl Y\subset\Fill(\lambda)$, so $U_\infty(\lambda)$ is a connected unbounded set avoiding $\mu$, and $\Fill(\mu)\subset\Fill(\lambda)$. Symmetrically, either $\Fill(\lambda)\subset\Fill(\mu)$ or $\lambda\subset\cl U_\infty(\mu)$. In the remaining case $\mu\subset\cl U_\infty(\lambda)$ and $\lambda\subset\cl U_\infty(\mu)$. Let $B_\lambda,B_\mu$ be the components of $\C\setminus\lambda$, $\C\setminus\mu$ containing $0$; they are bounded, as $0\in\Fill\setminus\text{loop}$. Then $\mu\cap B_\lambda=\varnothing$ (as $\cl U_\infty(\lambda)\subset U_\infty(\lambda)\cup\lambda$), so $B_\lambda\subset B_\mu$, and symmetrically $B_\mu\subset B_\lambda$. So $\Omega=B_\lambda=B_\mu$ and $\partial\Omega\subset\lambda\cap\mu$, contradicting Lemma~\ref{lem:noshared}. Hence the fills are nested. If $\Fill(\lambda)=\Fill(\mu)$, then $\partial U_\infty(\lambda)=\partial U_\infty(\mu)\subset\lambda\cap\mu$, contradicting Lemma~\ref{lem:noshared} for $\Omega=U_\infty(\lambda)\cup\{\infty\}$.

(b) $\lambda_1\in\cC$: it does not pass through $0$, and $0$ lies in a bounded component of $\C\setminus\lambda_1$. The loops $\mu\in\cC$ with $\Fill(\mu)\supset\Fill(\lambda_1)$ have $\diam\mu=\diam\Fill(\mu)\ge\diam\lambda_1$ and lie in $\cl Q_1$; there are finitely many (\ref{P1}(a)). By (a) the largest of them is the unique fill-maximum.

(c) ``$\Leftarrow$'': if $\lambda\in\Gamma_L$ shields $K$, then $0\in\inter\Fill(\lambda)$ and $0\notin\lambda$ (\ref{P1}(b)), so $\lambda\in\cC$, $\Fill(\lambda)\subset\Fill(\gamma)$ and $K\subset\inter\Fill(\gamma)$. ``$\Rightarrow$'': $0\in\Fill(\gamma)\setminus\gamma$ lies in a bounded component of $\C\setminus\gamma$, an open subset of $\Fill(\gamma)$, so $0\in\inter\Fill(\gamma)$. $K$ is connected, contains $0$ and misses $\partial\Fill(\gamma)\supset\partial(\inter\Fill(\gamma))$, so $K\subset\inter\Fill(\gamma)$, and $\gamma\in\Gamma_L$ shields $K$. The last sentence follows from (b), (c) and $\cl B_s\subset\cl Q_s\subset\cl B_{\sqrt2s}$.
\end{proof}

By Lemma~\ref{lem:C3}(iv) and Lemma~\ref{lem:markov}(b), the same holds for $\cC_\D$ of a nested CLE$_\kappa$ in $\D$: almost surely its fills are strictly nested and it has a unique fill-maximum $\gamma_{\max}$. This maximum is a first-level loop, since a loop nested inside a first-level loop $\nu$ has its fill inside $\Fill(\nu)$, and then $\nu\in\cC_\D$. By Proposition~\ref{prop:C5}(b), on $G$ the fill-maximum of $\cC$ is $\gamma=g_L(\gamma_{\max})$, a child of $L$, with $\partial\Fill(\gamma)\cap D_L=g_L(\partial\Fill(\gamma_{\max})\cap\D)$ and $\partial\Fill(\gamma)\subset g_L(\partial\Fill(\gamma_{\max}))$.

\subsection{The loop of Nolin, Qian, Sun and Zhuang}

For distinct loops $\lambda\ne\mu$, $\lambda$ is \emph{inside} $\mu$ if $\lambda\subset\cl Y$ for a bounded component $Y$ of $\C\setminus\mu$.

\begin{lemma}[Almost-sure facts in the disk]\label{lem:asdisk}
Let $\Gamma_\D$ be a nested CLE$_\kappa$ in $\D$, $\kappa=\kappa(q)$, $q\in[1,4)$. Almost surely:
\begin{enumerate}[label=(\roman*)]
\item no point of $\D$ lies on three loops, and no double point of a loop lies on another loop;
\item no point of $\partial\D$ lies on two loops, and no loop has a double point on $\partial\D$;
\item no loop maps a nondegenerate parameter interval into $\partial\D$, or into another loop;
\item for loops $\lambda\ne\mu$, neither $\lambda\cap\partial\D$ nor $\lambda\cap\mu$ contains a nondegenerate continuum;
\item no loop passes through $0$;
\item the fills of the loops of $\cC_\D$ are strictly nested, with a unique fill-maximum $\gamma_{\max}$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:markov}(b) the law of $\Gamma_\D$ given $G$ is that of CLE$_\kappa(\D)$, and $\Pp[G]>0$ (\ref{P5}); the events below are universally measurable. So it is enough to prove each item on $G$ for the lifted collection. $g_L$ is injective on $\D$ and lifts are unique, so distinct loops of $\Gamma_\D$ have distinct images, all in $\Gamma\setminus\{L\}$. (i) $g_L$ carries the configuration at $w\in\D$ to the same configuration at $g_L(w)$: Corollary~\ref{cor:sixstrand}(c), (b). (ii) If $p\in\partial\D$ lies on $\lambda_\D\ne\mu_\D$, then $g_L(p)\in\partial D_L\subset L$ lies on $\lambda$, $\mu$ and $L$, three distinct loops: Corollary~\ref{cor:sixstrand}(c). If $\lambda_\D(u)=\lambda_\D(u')=p$ with $u\ne u'$, then $g_L(p)\in L$ is a double point of $\lambda$ on $L$: Corollary~\ref{cor:sixstrand}(b). (iii) The first half is Lemma~\ref{lem:markov}(a); the second is (NC1) for CLE$_\kappa(\D)$. (iv) Let $C\subset\lambda\cap A$ be a nondegenerate continuum, with $A=\partial\D$ or $A=\mu$, and $P=\lambda^{-1}(C)$, closed in the circle. If $P$ contains an interval, (iii) fails. Otherwise $P$ is totally disconnected, and $\lambda|_P$ is a continuous surjection onto the nondegenerate continuum $C$, so it is not injective (an injective one would be a homeomorphism); then $\lambda$ has a double point on $C\subset A$, against (i) or (ii). (v) \ref{P1}(b) and $g_L(0)=0$. (vi) Lemma~\ref{lem:nested} and the paragraph after it.
\end{proof}

\begin{proposition}[The outermost loop is the fill-maximum]\label{prop:N1}
Almost surely:
\begin{enumerate}[label=(\alph*)]
\item for distinct $\lambda,\mu\in\cC_\D$: $\lambda$ is inside $\mu$ if and only if $\Fill(\lambda)\subsetneq\Fill(\mu)$;
\item ``inside'' is a strict total order on $\cC_\D$, whose greatest element is $\gamma_{\max}$, a first-level loop;
\item a loop of $\cC_\D$ that is inside no other loop of $\cC_\D$ is $\gamma_{\max}$.
\end{enumerate}
Hence the loop $\gamma$ of \cite{nqs-2023}, ``the outermost loop in CLE$_\kappa$ that disconnects $0$ from $\infty$'', is $\gamma_{\max}$, under every reading of ``outermost'' that refers to how the loops disconnecting $0$ are nested.
\end{proposition}

\begin{proof}
(a) ``$\Rightarrow$'': suppose $\lambda\subset\cl Y$ with $Y$ a bounded component of $\C\setminus\mu$. Then $\cl Y\subset Y\cup\mu\subset\Fill(\mu)$. $\Fill(\mu)$ is full, so $U_\infty(\mu)$ is connected, unbounded and avoids $\lambda$; hence $U_\infty(\mu)\subset U_\infty(\lambda)$ and $\Fill(\lambda)\subset\Fill(\mu)$. The inclusion is strict by Lemma~\ref{lem:asdisk}(vi). ``$\Leftarrow$'': suppose $\Fill(\lambda)\subsetneq\Fill(\mu)$, so $\lambda\subset\Fill(\mu)$. By (NC2), $\lambda\subset\cl Y$ for one component $Y$ of $\C\setminus\mu$. If $Y=U_\infty(\mu)$, then $\lambda\subset\cl U_\infty(\mu)\cap\Fill(\mu)=\partial U_\infty(\mu)\subset\mu$, contradicting Lemma~\ref{lem:asdisk}(iii). So $Y$ is bounded. (b) follows from (a) and Lemma~\ref{lem:asdisk}(vi), and (c) from (b): every other loop of $\cC_\D$ is inside the greatest element.
\end{proof}

\begin{remark}[The winding reading]
The loop ``surrounding'' $0$ in Sheffield's exploration, $L^0_1$ in the notation of \cite{ssw-2009}, is defined by winding. A loop with nonzero winding about $0$ has $0$ in a bounded complementary component, so $L^0_1\in\cC_\D$. If $0$ lies in a bounded component of winding zero of another first-level loop $\nu$, then $\nu\in\cC_\D$ and $\Fill(L^0_1)\subsetneq\Fill(\nu)$, so $L^0_1\ne\gamma_{\max}$. We do not prove that this occurs with positive probability. The stopping rule in the proof of \cite[Proposition~2.5]{nqs-2023} uses the outer boundary of the bubble (p.~17, ``$\bar e_\tau$ encircles $i$''), not the winding, consistently with Proposition~\ref{prop:N1}.
\end{remark}

\subsection{The value}

\begin{proposition}[The value]\label{prop:value}
For $\kappa\in(4,6]$ and $s\in(0,\frac1{10}]$, $\Pp[G]f(s/3)\le\Pp[\Erel_s]\le\Pp[G]f(4s)$. Hence, with Lemma~\ref{lem:A0}, $\Pp[E_s]=s^{\xi(\kappa)+o(1)}$ and $\Pp[\Erel_s]=s^{\xi(\kappa)+o(1)}$ as $s\downarrow0$.
\end{proposition}

\begin{proof}
Since $\cl B_s\subset D_L$ and $g_L(\partial\D)=\partial D_L$, $\{g_L(\partial\Fill\gamma^N_\D)\cap\cl B_s\ne\varnothing\}=\{\partial\Fill(\gamma^N_\D)\cap g_L^{-1}(\cl B_s)\ne\varnothing\}$. By Lemma~\ref{lem:markov}(b), on $G$, $\Pp[\Erel_s\mid L]=h(D_L)$, where $h(D)=\Pp[\partial\Fill(\gamma_\D)\cap g_D^{-1}(\cl B_s)\ne\varnothing]$ for a nested CLE$_\kappa$ in $\D$ and $\gamma_\D$ its loop of \cite{nqs-2023}.

\emph{Koebe.} $g_L^{-1}$ is univalent on $B(0,\frac12)\subset D_L$, with $(g_L^{-1})'(0)=1/\rho_L$ and $\rho_L\in[\frac12,\sqrt2]$. The growth theorem \cite[Theorem~2.6]{duren-1983}, applied to $2\rho_L\,g_L^{-1}(w/2)$, gives for $|w|<\frac12$
\[
 \frac{|w|}{\rho_L(1+2|w|)^2}\le|g_L^{-1}(w)|\le\frac{|w|}{\rho_L(1-2|w|)^2},
\]
as in \cite[(25)]{pei-2026-thermal}. For $s\le\frac1{10}$: $g_L^{-1}(\cl B_s)\subset\cl B(0,s/(\frac12\cdot0.64))\subset\cl B(0,4s)$; and $g_L^{-1}(B_s)$ is a Jordan domain containing $0$ whose boundary lies outside $B(0,s/(\sqrt2\cdot1.44))$, so $g_L^{-1}(\cl B_s)\supset\cl B(0,s/3)$. Monotonicity of $f$ gives $f(s/3)\le h(D_L)\le f(4s)$ on $G$; integrate over $G$.

\emph{Exponent.} $\Pp[G]\in(0,1]$ (\ref{P5}), so $\log\Pp[G]/\log s\to0$. Input~\ref{inp:nqsz} gives $\log f(cs)/\log s\to\xi(\kappa)$ for $c\in\{\frac13,4\}$. Lemma~\ref{lem:A0} gives $\Pp[G]f(s/3)\le\Pp[E_s]\le\Pp[G]f(4s)$.
\end{proof}

\begin{remark}[The chart]
The proof of \cite[Proposition~2.5]{nqs-2023} works in $(\Hb,i)$; the event is $\{R\le r\}$ with $R$ the distance from $i$ to the boundary of the domain of the stopping map \cite[p.~18]{nqs-2023}. The change of chart is harmless. With $c(z)=(z-i)/(z+i)$, which maps $(\Hb,i)$ to $(\D,0)$, $|z-i|\le s$ implies $|c(z)|\le s/(2-s)\le s$, and $|w|\le s/3$ implies $|c^{-1}(w)-i|=2|w|/|1-w|\le0.8s$. So $f_\D(s/3)\le f_\Hb(s)\le f_\D(s)$ for $s\le\frac12$, where $f_\Hb(s)$ is the probability that the outer boundary is within distance $s$ of $i$, and the limit in Input~\ref{inp:nqsz} does not depend on the chart. We use Input~\ref{inp:nqsz} as stated, in $\D$.
\end{remark}

\section{The lattice event and the continuum event}\label{sec:comparison}

This section proves the comparison used in Section~\ref{sec:assembly}. It plays the role of \cite[Lemma~2.3]{nqs-2023}, whose proof is only sketched there (p.~14). We avoid any continuity of the selection of $\Gamma_R$ by writing both events in terms of shields. A loop $\mu$ of $\omega$ \emph{shields} a compact set $K$ if $K\subset\inter\ff\mu$, and ``$\mu$ strictly inside $L_R$'' means $\mu\ne L_R$ and $\mu\subset\inter L_R$.

By (F5), $\ff\mu\subset\mu\cup\bigcup_{e\text{ bridge}}T_e$, where each tile $T_e$ is connected, has sup-diameter $1$ and meets $\mu$; and $\mu=\partial(\inter\mu)\subset\cl(\inter\mu)\subset\cl(\inter\ff\mu)$. Hence
\begin{equation}\label{eq:frontier-close}
 \ff\mu\subset\{x:d(x,\mu)\le1\}\qquad\text{and}\qquad\mu\subset\cl(\inter\ff\mu).
\end{equation}

\begin{lemma}[Shield form of the lattice event]\label{lem:shieldform}
$\Elat_R(\epsilon)$ is the event that $G_R$ holds, some loop strictly inside $L_R$ shields $\{0\}$, and no loop strictly inside $L_R$ shields $\cl Q_{\epsilon R}$.
\end{lemma}

\begin{proof}
$\Gamma_R$ exists if and only if $\cC(L_R)\ne\varnothing$ (Lemma~\ref{lem:selection}(a)), that is, if and only if some loop strictly inside $L_R$ shields $\{0\}$. Let $\Gamma_R$ exist. $\cl Q_{\epsilon R}$ is connected and contains $0\in\inter\ff\Gamma_R$, so $\ff\Gamma_R\cap\cl Q_{\epsilon R}=\varnothing$ if and only if $\Gamma_R$ shields $\cl Q_{\epsilon R}$. If some $\mu$ strictly inside $L_R$ shields $\cl Q_{\epsilon R}$, then $\mu\in\cC(L_R)$ and $F(\mu)\subset F(\Gamma_R)$ (Lemma~\ref{lem:selection}(a)); if $\mu\ne\Gamma_R$ the frontier loops are disjoint (F6a), so $\ff\mu\subset F(\Gamma_R)\setminus\ff\Gamma_R=\inter\ff\Gamma_R$ and $\inter\ff\mu\subset\inter\ff\Gamma_R$; so $\Gamma_R$ shields $\cl Q_{\epsilon R}$.
\end{proof}

\begin{proposition}[Lattice and continuum]\label{prop:S}
Let $q\in[1,4)$ and assume Input~\ref{inp:D1}. Let $0<\epsilon'<\epsilon<\epsilon''<\frac12$. Then
\[
 \Pp_*[\Ebox_{\epsilon'}]\le\liminf_{R\to\infty}\phi[\Elat_R(\epsilon)]\le\limsup_{R\to\infty}\phi[\Elat_R(\epsilon)]\le\Pp^*[\Ebox_{\epsilon''}],
\]
where $\Pp_*,\Pp^*$ are the inner and outer measures of the CLE law. Consequently, for $0<\epsilon'<\epsilon$ and $\sqrt2\,\epsilon<\epsilon''\le\frac1{10}$,
\[
 \Pp[E_{\epsilon'}]-o(1)\le\phi[\Elat_R(\epsilon)]\le\Pp[E_{\epsilon''}]+o(1)\qquad\text{as }R\to\infty.
\]
\end{proposition}

With matching shapes the statement is the expected one, $\epsilon'<\epsilon<\epsilon''$. With box against ball the upper bound needs $\epsilon''>\sqrt2\,\epsilon$: a frontier that meets the box only near a corner corresponds to an outer boundary at Euclidean distance about $\sqrt2\,\epsilon$ from $0$. Since $\Pp[E_s]=s^{\xi(\kappa)+o(1)}$ (Proposition~\ref{prop:value}), this is immaterial for exponents.

\emph{The route.} Both events say that some loop strictly inside the reference loop shields $0$ and that no loop strictly inside it shields the box (Lemmas~\ref{lem:shieldform} and~\ref{lem:nested}). A lattice shield gives a continuum shield, deterministically, by a witness path (Lemma~\ref{lem:S3}). A continuum shield gives a lattice shield unless a frontier loop has four crossings of an annulus from a small scale to a macroscopic one (Lemma~\ref{lem:S4}); that annulus is found with the Carathéodory kernel theorem and Wolff's length--area estimate applied to the exterior of the lattice frontier loop, and Corollary~\ref{cor:U3} bounds its probability. No bookkeeping of pockets and necks is needed: one short cross-cut near a boundary point of $U_\infty(\lambda)$ determines two arcs of the frontier loop, and both leave a macroscopic ball because each surrounds a point at macroscopic depth.

Throughout, $R_n\to\infty$ is arbitrary and we use the coupling of \ref{P2}. Lattice loops are scaled by $R_n^{-1}$, and $L_n=R_n^{-1}L_{R_n}$. For a loop $\lambda$ of $\Gamma$ of positive diameter in a bounded region and $n$ large, $\lambda_n=\pi_n(\lambda)$ is its matched lattice loop; there are an injective parametrization of $\lambda_n$ and $e_n\to0$ with $\sup_t|\lambda_n(t)-\lambda(t)|\le e_n$ (spherical and Euclidean distances are comparable on bounded regions). $\ff\lambda_n$ is the scaled frontier loop of $\lambda_n$. Let $\Omega_1'$ be the intersection of $\Omega_1$ with the almost-sure events of \ref{P2} and \ref{P3}; on $\Omega_1'\cap G$, $L_n=\pi_n(L)$ for $n\ge n_0$.

\begin{lemma}[Lattice shield gives continuum shield]\label{lem:S3}
Let the outcome be in $\Omega_1'\cap G$ and $s\in(0,\frac12)$. Suppose that for infinitely many $n$ some loop $\mu_n$ of $R_n^{-1}\Gamma(\omega_n)$ strictly inside $L_n$ shields $\cl Q_s$. Then there is $\lambda\in\Gamma_L$ with $\cl Q_s\cap U_\infty(\lambda)=\varnothing$. In particular $\lambda$ shields every compact subset of $Q_s$.
\end{lemma}

\begin{proof}
\emph{Step 1 (finitely many candidates).} By \eqref{eq:frontier-close}, $\ff\mu_n$ lies within sup-distance $1/R_n$ of $\mu_n$, and $\cl Q_s\subset\inter\ff\mu_n$, so $\diam\mu_n\ge2s-2/R_n$. Also $\mu_n\subset\inter L_n\subset\cl Q_2$. So for $n$ large $\mu_n$ has spherical diameter above the matching threshold \cite[App.~A, (39)]{pei-2026-thermal}, and $\mu_n=\pi_n(\lambda^{(n)})$ with $\lambda^{(n)}$ in the finite set $\{\lambda\in\Gamma:\diam\lambda\ge s,\ \lambda\cap\cl Q_3\ne\varnothing\}$ (\ref{P1}(a)). Pass to a subsequence along which $\lambda^{(n)}=\lambda$ is fixed; so $\mu_n=\lambda_n$.

\emph{Step 2 (witness path).} Suppose $x'\in\cl Q_s\cap U_\infty(\lambda)$. Let $\mathcal W$ be a path from $x'$ to $\infty$ in $U_\infty(\lambda)$ and $\varrho=\dist(\mathcal W,\lambda)>0$. For $n$ large, $e_n+2/R_n<\varrho$, so $\mathcal W$ avoids the Euclidean $2/R_n$-neighbourhood of $\lambda_n$, which contains $\ff\lambda_n$ by \eqref{eq:frontier-close}. $\mathcal W$ is connected and unbounded, so $\mathcal W\subset\ext\ff\lambda_n$ and $x'\notin\inter\ff\lambda_n$: a contradiction. So $\cl Q_s\subset\Fill(\lambda)$, and $Q_s\subset\inter\Fill(\lambda)$.

\emph{Step 3 ($\lambda\in\Gamma_L$).} $\lambda\ne L$, because $\pi_n$ is injective and $\lambda_n\ne L_n$. By Step~2 and \ref{P1}(b), $0$ lies in a bounded component $B$ of $\C\setminus\lambda$. Suppose $\lambda\not\subset\cl D_L$. By (NC2), $\lambda\subset\cl Y$ for a component $Y\ne D_L$ of $\C\setminus L$; so $\lambda\cap D_L=\varnothing$ and $D_L\subset B$. By (NC2) again, $L\subset\cl Z$ for a component $Z$ of $\C\setminus\lambda$. If $Z\ne B$, then $L\cap B=\varnothing$, so $B\subset D_L$, $B=D_L$ and $\partial D_L\subset\lambda$, contradicting Lemma~\ref{lem:noshared} (for the component $D_L$ of $\hC\setminus L$ and the loop $\lambda$). So $L\subset\cl B$, which is compact and disjoint from $U_\infty(\lambda)$. By Lemma~\ref{lem:noshared} (for the component $U_\infty(\lambda)\cup\{\infty\}$ of $\hC\setminus\lambda$ and the loop $L$) there is $p\in\partial U_\infty(\lambda)\setminus L$. Put $\theta_1=\dist(p,L)/4$, choose $p'\in U_\infty(\lambda)\cap B(p,\theta_1)$ and a path $\mathcal W$ from $p'$ to $\infty$ in $U_\infty(\lambda)$; then $\dist(\mathcal W,L)>0$. For $n$ large, $L_n$ is so close to $L$ that it avoids $\mathcal W$ and $B(p,2\theta_1)$, and $\lambda_n$ has a point $p_n$ with $|p_n-p|\le e_n<\theta_1$. Then $[p_n,p]\cup[p,p']\cup\mathcal W$ joins $p_n$ to $\infty$ off $L_n$, so $p_n\in\ext L_n$, contradicting $\lambda_n\subset\inter L_n$. Hence $\lambda\subset\cl D_L$.
\end{proof}

\begin{lemma}[Continuum shield gives lattice shield or four crossings]\label{lem:S4}
Let the outcome be in $\Omega_1'$, let $\lambda\in\Gamma$ be a loop of positive diameter with $\lambda\subset\cl Q_1$, and let $K$ be a compact set shielded by $\lambda$; put $\theta=\dist(K,\cl U_\infty(\lambda))/3>0$. Then for every $r\in(0,\theta/4)$ there is $n_1$ such that for every $n\ge n_1$ at least one of the following holds:
\begin{enumerate}[label=(\roman*)]
\item $\lambda_n$ shields $K$, that is, $K\subset\inter\ff\lambda_n$;
\item there is $z\in\partial U_\infty(\lambda)$ such that $\ff\lambda_n$ contains four pairwise disjoint arcs, each joining $\{|y-z|=r\}$ to $\{|y-z|=\theta\}$ inside the Euclidean annulus $\{r<|y-z|<\theta\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix $r$ and suppose that (i) and (ii) both fail for all $n$ in an infinite set $\mathcal N$. Write $J_n=\ff\lambda_n$, $E_n=\hC\setminus\cl(\inter J_n)$, $U=U_\infty(\lambda)\cup\{\infty\}$ and $\Delta=\{1<|w|\le\infty\}$. We use the following facts on conformal maps \cite{pommerenke-1992}: (K) the Carathéodory kernel theorem (Theorem~1.8); (C) a conformal map of $\D$ onto a domain extends continuously to $\cl\D$ if and only if the boundary is locally connected, and to a homeomorphism if the domain is a Jordan domain (Theorems~2.1 and~2.6); (T) the boundary of a complementary domain of a Peano continuum is locally connected (Torhorst). Wolff's length--area estimate (Proposition~2.2 there) is re-derived in Step~3.

\emph{Step 0 (a deep point outside the frontier).} For $n\in\mathcal N$ there is $y_n\in K\setminus\inter J_n\subset\cl(\ext J_n)$, hence $x_n\in\ext J_n$ with $|x_n-y_n|<\theta$. Then
\begin{equation}\label{eq:deep}
 \dist(x_n,\cl U_\infty(\lambda))\ge2\theta,\quad\text{and }x_n\text{ stays in a bounded set.}
\end{equation}

\emph{Step 1 (kernel convergence $E_n\to U$).} By \eqref{eq:frontier-close}, $J_n$ lies in the Euclidean $(e_n+2/R_n)$-neighbourhood of $\lambda$, and $\lambda_n\subset\cl(\inter J_n)$. (a) Let $Q'\subset U$ be compact and connected with $\infty\in Q'$. Then $\dist(Q'\cap\C,\lambda)>0$, so $Q'\cap J_n=\varnothing$ for $n$ large, and $Q'\subset E_n$. Every compact subset of $U$ lies in such a $Q'$. (b) Let $U'\ni\infty$ be a domain every compact subset of which lies in $E_n$ for all large $n$ of some subsequence. If $y=\lambda(u)\in U'$, a closed disc $\cl B(y,t)\subset U'$ lies in $E_n=\ext J_n$ for large $n$ but contains $\lambda_n(u)\in\cl(\inter J_n)$ for large $n$: impossible. So $U'\subset\hC\setminus\lambda$, and being connected with $\infty\in U'$, $U'\subset U$. So $U$ is the kernel of every subsequence of $(E_n)$ with respect to $\infty$. Let $\psi_n:\Delta\to E_n$ and $\psi:\Delta\to U$ be the conformal maps fixing $\infty$ with positive derivative there. By (K), applied to $\zeta\mapsto1/(\psi_n(1/\zeta)-q_n)$ with $q_n=\lambda_n(u_0)\to q=\lambda(u_0)$ ($q_n\notin E_n$, $q\notin U$), $\psi_n\to\psi$ uniformly on compact subsets of $\{1<|w|<\infty\}$. By (C), $\psi_n$ extends to a homeomorphism of the closures, and, $\partial U\subset\lambda$ being locally connected (T), $\psi$ extends continuously to $\{|w|\ge1\}$; let $\varpi$ be its modulus of continuity on $\{1\le|w|\le2\}$. The Jordan curves $\psi_n(\{|w|=\frac32\})$ converge uniformly, so there is $R_A<\infty$ with $\psi_n(\{1<|w|<\frac32\})\subset B(0,R_A)$ for all large $n$.

\emph{Step 2 ($x_n$ goes to the boundary in the uniformizing coordinate).} Put $w_n=\psi_n^{-1}(x_n)$. If $|w_n|\ge1+\eta'$ along a subsequence, then along a further one $w_n\to w\in\Delta$ and $x_n\to\psi(w)\in U$, contradicting \eqref{eq:deep}. So $|w_n|\to1$. Put $c_n=w_n/|w_n|$ and pass to a subsequence $\mathcal N'\subset\mathcal N$ with $c_n\to c\in\partial\D$. Define $z=\psi(c)\in\partial U_\infty(\lambda)$.

\emph{Step 3 (a short cross-cut near $z$).} Fix $\varrho\in(0,\frac14)$. For $t\in(\varrho,\sqrt\varrho)$ let $C(t)=\Delta\cap\partial B(c_n,t)$ and $\Lambda_n(t)$ the length of $\psi_n(C(t))$. By Cauchy--Schwarz, $\Lambda_n(t)^2\le2\pi t\int_{C(t)}|\psi_n'|^2|dw|$, so
\[
 \tfrac12\log(1/\varrho)\inf_{\varrho<t<\sqrt\varrho}\Lambda_n(t)^2\le\int_\varrho^{\sqrt\varrho}\Lambda_n(t)^2\frac{dt}t\le2\pi\,\mathrm{area}\,\psi_n(\Delta\cap B(c_n,\sqrt\varrho))\le2\pi^2R_A^2.
\]
So $\inf_t\Lambda_n(t)\le2\pi R_A(\log(1/\varrho))^{-1/2}$. Choose $t_n\in(\varrho,\sqrt\varrho)$ with $\Lambda_n(t_n)\le\ell(\varrho)=3\pi R_A(\log(1/\varrho))^{-1/2}$, and put $\chi_n=\psi_n(C(t_n))$. Since $\psi_n$ is a homeomorphism of the closures, $\chi_n$ is an open arc in $E_n$ whose two endpoints are distinct points of $J_n$; they divide $J_n$ into two arcs $J_n',J_n''$. $\chi_n$ separates $E_n$ into $V_n=\psi_n(\Delta\cap B(c_n,t_n))$ and $V_n^\infty\ni\infty$, with $\partial V_n=\cl\chi_n\cup J_n'$ and $\partial V_n^\infty=\cl\chi_n\cup J_n''$, both Jordan curves. For $n$ large, $|w_n-c_n|=|w_n|-1<\varrho<t_n$, so
\begin{equation}\label{eq:neck}
 x_n\in V_n=\inter(\cl\chi_n\cup J_n')\quad\text{and}\quad x_n\in\inter(\cl\chi_n\cup J_n''),
\end{equation}
the second because $V_n^\infty$ is the component of $\hC\setminus(\cl\chi_n\cup J_n'')$ containing $\infty$ and $x_n\notin\cl V_n^\infty$. \emph{Location:} $\chi_n$ contains $\psi_n((1+t_n)c_n)$, and $|\psi_n-\psi|\le\delta_n(\varrho)\to0$ uniformly on $\{1+\varrho\le|w|\le\frac32\}$. So
\[
 \cl\chi_n\subset\cl B(z,\varrho_n),\quad\varrho_n=\varpi(\sqrt\varrho+|c_n-c|)+\delta_n(\varrho)+\ell(\varrho),\quad\limsup_{n\in\mathcal N'}\varrho_n\le\varpi(\sqrt\varrho)+\ell(\varrho).
\]

\emph{Step 4 (four crossings).} Choose $\varrho$ so small that $\varpi(\sqrt\varrho)+\ell(\varrho)<r/4$, and $n\in\mathcal N'$ so large that $\varrho_n<r/2$. By \eqref{eq:deep}, $|x_n-z|\ge2\theta$. A Jordan curve contained in a disc has its interior in that disc, so by \eqref{eq:neck} neither $\cl\chi_n\cup J_n'$ nor $\cl\chi_n\cup J_n''$ lies in $B(z,2\theta)$. As $\cl\chi_n\subset B(z,r/2)$, each of the arcs $J_n',J_n''$ has both endpoints in $B(z,r/2)$ and a point outside $B(z,2\theta)$. Such an arc contains two disjoint sub-arcs joining $\{|y-z|=r\}$ to $\{|y-z|=\theta\}$ inside the annulus, one on the way out and one on the way back. $J_n'$ and $J_n''$ meet only at their endpoints, which lie in $B(z,r/2)$. So $J_n=\ff\lambda_n$ contains four pairwise disjoint such arcs: (ii) holds for this $n$, a contradiction.
\end{proof}

Nothing about the fine structure of $\lambda$ near $z$ is used: $z$ is a boundary point of $U_\infty(\lambda)$ near which the lattice frontier, a simple closed curve, has a neck, since a point at depth $2\theta$ in $\Fill(\lambda)$ lies outside it. If the neck is closed on the lattice by a bridge, the frontier loop passes across it, the deep points lie in $\inter\ff\lambda_n$, and Step~0 produces no $x_n$.

\begin{proof}[Proof of Proposition~\ref{prop:S}]
Fix $0<\epsilon'<\epsilon<\epsilon''<\frac12$ and $R_n\to\infty$, with the coupling of \ref{P2}. Events of $\omega_n$ are measurable and $\Pp[\omega_n\in A]=\phi[A]$.

\emph{Scales.} For $1\le a\le b/16$ let $\mathsf U_n(a,b)=\{\omega_n\in\mathsf U(R_n;a,b)\}$, the event that for some $z\in\cl Q_{R_n}$ the frontier loop of some loop of $\omega_n$ has at least four crossings of $A(z;a,b)$ (Corollary~\ref{cor:U3}); it is non-decreasing in $a$ and non-increasing in $b$. Choose $\beta_j\downarrow0$ and $\alpha_j\downarrow0$ with $\beta_j\le1$, $\alpha_j\le\beta_j/16$ and $C\alpha_j^{-2}(\alpha_j/\beta_j)^{2+c_3}\le1/j$, with $C,c_3$ of Corollary~\ref{cor:U3}. By Corollary~\ref{cor:U3} with $N=R_n$, $a=\alpha_jR_n$ and $b=\beta_jR_n$,
\begin{equation}\label{eq:scales}
 \phi[\mathsf U_n(\alpha_jR_n,\beta_jR_n)]\le1/j\qquad\text{for all $n$ with }\alpha_jR_n\ge1.
\end{equation}

\emph{Claim U.} Let the outcome be in $\Omega_1'\setminus\Ebox_{\epsilon''}$. Then there is $j_0$ such that for every $j\ge j_0$ there is $n_1(j)$ with $\omega_n\notin\Elat_{R_n}(\epsilon)\setminus\mathsf U_n(\alpha_jR_n,\beta_jR_n)$ for all $n\ge n_1(j)$.

\emph{Proof of Claim U.} If $G$ fails, $G_{R_n}$ fails for $n\ge n_0$ (\ref{P3}), and $\Elat\subset G_{R_n}$. Let $G$ hold. Then some $\lambda\in\Gamma_L$ shields $K=\cl Q_{\epsilon''}$; let $\theta$ be as in Lemma~\ref{lem:S4} for $(\lambda,K)$. \emph{$\lambda_n$ is strictly inside $L_n$ for $n$ large:} $\lambda\not\subset L$ by (NC1), and $\lambda\subset\cl D_L=D_L\cup\partial D_L$ with $\partial D_L\subset L$, so there is $x\in\lambda\cap D_L$. Join $x$ to $0$ by a path in $D_L$, at positive distance from $L$. For $n$ large the point of $\lambda_n$ within $e_n$ of $x$ is joined to $0$ off $L_n$, and $0\in\inter L_n$; so $\lambda_n$ meets $\inter L_n$, and, the two being disjoint Jordan curves, $\lambda_n\subset\inter L_n$. (This is the order-witness argument of \cite[proof of Lemma~3.3(2)]{pei-2026-thermal}, which does not use that the inner loop surrounds $0$.) \emph{Conclusion:} let $j_0$ be such that $\alpha_j<\theta/4$ and $\beta_j\le\theta/\sqrt2$ for $j\ge j_0$. Fix $j\ge j_0$ and let $n$ be large. If $\omega_n\in\Elat_{R_n}(\epsilon)$, then by Lemma~\ref{lem:shieldform} $\lambda_n$ does not shield $\cl Q_\epsilon$, so it does not shield $K\supset\cl Q_\epsilon$. By Lemma~\ref{lem:S4} with $r=\alpha_j$, there is $z\in\partial U_\infty(\lambda)\subset\cl Q_1$ such that $\ff\lambda_n$ has four pairwise disjoint arcs joining $\{|y-z|=\alpha_j\}$ to $\{|y-z|=\theta\}$. The first endpoint of such an arc lies in $\cl Q_{\alpha_j}(z)$ and the second outside $Q_{\theta/\sqrt2}(z)\supset Q_{\beta_j}(z)$, so each contains a crossing of the box annulus $A(z;\alpha_j,\beta_j)$. Scaling by $R_n$, $\omega_n\in\mathsf U_n(\alpha_jR_n,\beta_jR_n)$.

\emph{Claim L.} Let the outcome be in $\Omega_1'\cap\Ebox_{\epsilon'}$. Then $\omega_n\in\Elat_{R_n}(\epsilon)$ for all large $n$.

\emph{Proof of Claim L.} $G$ holds, so $G_{R_n}$ holds and $L_n=\pi_n(L)$ for $n\ge n_0$. \emph{Some loop strictly inside $L_n$ shields $\{0\}$:} let $\lambda_1\in\Gamma_L$ have nonzero winding about $0$. For $n$ large $\nu_n=\pi_n(\lambda_1)$ is strictly inside $L_n$ (the argument in Claim U applies to every loop of $\Gamma_L$), and $\wind(\nu_n,0)=\wind(\lambda_1,0)\ne0$ once $e_n<\dist(0,\lambda_1)$ (straight-line homotopy). So $0\in\inter\nu_n\subset\inter\ff\nu_n$ (F5). \emph{No loop strictly inside $L_n$ shields $\cl Q_\epsilon$, for $n$ large:} otherwise, by Lemma~\ref{lem:S3} with $s=\epsilon$, some $\lambda\in\Gamma_L$ has $\cl Q_\epsilon\subset\Fill(\lambda)$, hence shields $\cl Q_{\epsilon'}\subset Q_\epsilon$, contradicting $\Ebox_{\epsilon'}$. By Lemma~\ref{lem:shieldform}, $\omega_n\in\Elat_{R_n}(\epsilon)$.

\emph{Upper bound.} For each $j$ let $B_j=\limsup_n\{\omega_n\in\Elat_{R_n}(\epsilon)\setminus\mathsf U_n(\alpha_jR_n,\beta_jR_n)\}$, a measurable event. By the reverse Fatou lemma and \eqref{eq:scales},
\[
 \limsup_n\phi[\Elat_{R_n}(\epsilon)]\le\limsup_n\Pp[\omega_n\in\Elat_{R_n}(\epsilon)\setminus\mathsf U_n(\alpha_jR_n,\beta_jR_n)]+1/j\le\Pp[B_j]+1/j.
\]
By Claim U, $\limsup_jB_j\subset\Ebox_{\epsilon''}\cup(\Omega_1')^c$. By reverse Fatou again, $\limsup_j\Pp[B_j]\le\Pp[\limsup_jB_j]\le\Pp^*[\Ebox_{\epsilon''}]$. Let $j\to\infty$. No measurability of the random scales $\theta$, $j_0$, $n_1$ is needed.

\emph{Lower bound.} By Claim L, $\Omega_1'\cap\Ebox_{\epsilon'}\subset\liminf_n\{\omega_n\in\Elat_{R_n}(\epsilon)\}$, a measurable event. By Fatou's lemma, $\Pp_*[\Ebox_{\epsilon'}]\le\liminf_n\phi[\Elat_{R_n}(\epsilon)]$.

The sequence $R_n\to\infty$ was arbitrary, which gives the first display. For the second: by Lemma~\ref{lem:nested}, $E_{\epsilon'}\subset\Ebox_{\epsilon'}$ and $\Ebox_{\epsilon_1}\subset E_{\sqrt2\epsilon_1}\subset E_{\epsilon''}$ up to null sets, for any $\epsilon_1\in(\epsilon,\epsilon''/\sqrt2)$; $E_s$ is measurable for the completion (Lemma~\ref{lem:markov}), so $\Pp[E_{\epsilon'}]\le\Pp_*[\Ebox_{\epsilon'}]$ and $\Pp^*[\Ebox_{\epsilon_1}]\le\Pp[E_{\epsilon''}]$. Apply the first display with $(\epsilon',\epsilon,\epsilon_1)$.
\end{proof}

For $q=1$ the argument is that of \cite[pp.~13--14]{nqs-2023}, with their convergence event replaced by the matching coupling and their arm estimate by Corollary~\ref{cor:U3}; their boundary three-arm step has no counterpart, because the events are plane-intrinsic. Vertex pinches of the frontier trail (F2) play no role here: the four crossings of Lemma~\ref{lem:S4} are arcs of the frontier loop, a simple closed curve.

\section{Discussion}\label{sec:discussion}

\paragraph{What is proved and on what it rests.} Theorem~\ref{thm:main} and Corollaries~\ref{cor:dual}--\ref{cor:values} hold under Input~\ref{inp:D1}, Theorem~1.1(ii) of the AI-produced, unrefereed manuscripts \cite{openai-2026-223a,openai-2026-223f}, which we use as stated and have not checked. The other inputs are used as stated, with their hypotheses recorded where they enter:
\begin{itemize}
\item \cite[Proposition~2.5]{nqs-2023}, a preprint statement. We cite it as stated, and Proposition~\ref{prop:N1} shows that its loop is the fill-maximum. We do not address its proof, which identifies the loop with the stopping loop of an exploration; checking that identification at the level of the proof would need a further statement about the exploration branch.
\item \cite[Lemma~7.9]{dmt-2021}, proved there by reference, used under the reading (R-e) of Remark~\ref{rem:Re}. The reading is supported by the proofs it refers to, at the level of those sketches. Only (B-up) depends on it.
\item \cite[Corollary~6.7]{dmt-2021}, whose proof there is a sketch; no reading is needed. Both halves depend on it, through Proposition~\ref{prop:sixstrand}.
\item The non-crossing property of CLE$_\kappa$ \cite{gmq-2021}, asserted there with one-line reasons, with ``trace'' read as ``stay in the set''.
\item The statements of \cite{pei-2026-thermal} listed in Section~\ref{ssec:pei}, used at $q=1$ as explained in Remark~\ref{rem:qone}.
\end{itemize}
The dual forms of Lemmas~\ref{lem:bridges}--\ref{lem:pockets} and~\ref{lem:PS} are obtained by exchanging primal and dual and are not written out. The locators we give for standard facts of plane topology and conformal mapping (the $\theta$-curve, Jordan--Schoenflies and Janiszewski theorems, face tracing, Alexander duality, and the theorems of \cite{pommerenke-1992}) were not rechecked against the books.

\paragraph{What is not covered.}
\begin{itemize}
\item $q=4$. Lemma~\ref{lem:I3} and Proposition~\ref{prop:sixstrand} use the six-arm bounds of \cite{dmt-2021}, which need $q<4$.
\item A rate. Input~\ref{inp:nqsz} has none, so Theorem~\ref{thm:main} gives $(r/R)^{\xi(\kappa)+o(1)}$ only.
\item Vertex-disjoint arms. Our arms are edge-disjoint, the natural notion for bond FK by property (F3) of Lemma~\ref{lem:frontier}; the vertex-disjoint backbone event is not treated.
\item The polychromatic two-arm exponent. Remark~\ref{rem:mono} compares numbers only.
\end{itemize}

\appendix

\section{Proofs of the a-priori bounds}\label{app:apriori}

We use two further inputs, for $q\in[1,4]$ at $p=\pc$.

\begin{inp}[{Circuits, \cite[(1.2)]{dmt-2021}, from \cite{dst-2017}}]\label{inp:circ}
For a box $B=\Lam_r(x)$ let $\bar B=\Lam_{2r}(x)$ and $\mathrm{Circ}_B$ the event that there is an open circuit surrounding $B$ and contained in $\bar B$. There is $c_{\rm cir}>0$ such that for every domain $D$ and every $B$ with $\bar B\subset D$, $\phi^0_D[\mathrm{Circ}_B]\ge c_{\rm cir}$.
\end{inp}

\begin{inp}[{Crossings, \cite[Theorem~2.1]{duminil-copin-manolescu-2022}; mixing, \cite[(2.4)]{dmt-2021}}]\label{inp:rsw}
(a) For $\rho,\epsilon>0$ there is $c=c(\rho,\epsilon)>0$ such that for every $1\le n\le L(p)$, every graph $G$ containing $[-\epsilon n,(\rho+\epsilon)n]\times[-\epsilon n,(1+\epsilon)n]$ and every boundary condition $\zeta$, $c\le\phi^\zeta_{G,p}[\mathcal C([0,\rho n]\times[0,n])]\le1-c$, where $\mathcal C$ is the horizontal open crossing. (b) There is $c_{\rm mix}>0$ such that for every $R\ge1$, every $D\supset\Lam_R$, every boundary condition $\zeta$ on $D$ and every event $A$ depending on edges in $\Lam_{R/2}$, $c_{\rm mix}\phi^0_D[A]\le\phi^\zeta_D[A]\le c_{\rm mix}^{-1}\phi^0_D[A]$.
\end{inp}

\begin{proof}[Proof of Lemma~\ref{lem:Q}]
Monotonicity is \eqref{eq:monotone}. We use: (Circ) for every box $B=\Lam_t(y)$, the $\phi$-probability of an open circuit surrounding $B$ inside $\Lam_{2t}(y)$ is at least $c_{\rm cir}$, from Input~\ref{inp:circ} and $\phi\ge\phi^0_D$ on increasing events of a domain $D\supset\Lam_{2t}(y)$; (Cross) every rectangle of aspect ratio at most $20$ and height at least $1$ is crossed lengthwise by an open path with $\phi$-probability at least $c$, from Input~\ref{inp:rsw}(a) in a large box and the limit of $\phi^0_{\Lam_N}$ (rounding the corners to integers for side lengths at least $8$ changes the aspect ratio by a bounded factor; smaller rectangles by finite energy). The \emph{gluing step}, after \cite[App.~A, p.~48]{nqs-2023} with the edge form of Menger's theorem: if $U$ is a union of open paths and open circuits in which every single edge can be removed without disconnecting $A$ from $Z$ (a circuit minus one edge is still connected, and each layer is doubled), then by Lemma~\ref{lem:menger} there are two edge-disjoint open paths from $A$ to $Z$.

(Q-a) For $r\ge8$, two disjoint open lengthwise crossings of the rectangle $[r/2,Kr+1]\times[-r/4,r/4]$ and of its mirror image are two disjoint arms (FKG, Cross); for $r<8$, use finite energy on $\Lam_{8K+1}$.

(Q-b) Use $A_{11}(2r,R)$, an open circuit $\eta\subset\Lam_{4r}\setminus\Lam_{2r}$ surrounding $\Lam_{2r}$, and two disjoint open crossings from $\Lam_r$ to outside $\Lam_{4r}$ (rectangles $[r/2,5r]\times[-r/4,r/4]$ and mirror). The arms and the crossings meet $\eta$; removing one edge leaves $\eta$ connected, one arm and one crossing; gluing gives $A_{11}(r,R)$. All four events are increasing, so FKG applies.

(Q-c) Use $A_{11}(r,R/2)$, a circuit in $\Lam_{R/2}\setminus\Lam_{R/4}$, and two crossings from $\Lam_{R/4}$ to outside $\Lam_R$; the same.

(Q-d) Use $A_{11}(r,\rho)$, $A_{11}(\rho,R)$, circuits $\eta_1\subset\Lam_\rho\setminus\Lam_{\rho/2}$ and $\eta_2\subset\Lam_{2\rho}\setminus\Lam_\rho$, and two crossings from $\Lam_{\rho/2}$ to outside $\Lam_{2\rho}$; removing one edge leaves $\eta_1,\eta_2$ connected and one inner arm, one crossing and one outer arm.

(Q-e) Fix $M\ge8$, a power of $2$, such that Input~\ref{inp:mix} applies to ratios at least $M^2/2$, with the factor $(r/R)^{c_{\rm mix}}\le1$; then $\phi[A\cap B]\le2\phi[A]\phi[B]$. If $\rho\le M^2r$, then $\pi(r,\rho)\ge c_0(M^2)$ and $\pi(r,R)\le\pi(\rho,R)$; if $R\le M^2\rho$, then $\pi(\rho,R)\ge c_0(M^2)$ and $\pi(r,R)\le\pi(r,\rho)$. Otherwise $A_{11}(r,R)\subset A_{11}(r,\rho/M)\cap A_{11}(M\rho,R)$, events of the edges inside $\Lam_{\rho/M+1}$ and outside $\Lam_{M\rho-1}$; Input~\ref{inp:mix} in $\Lam_N$ with free boundary conditions and $N\to\infty$ (both are cylinder events) gives $\pi(r,R)\le2\pi(r,\rho/M)\pi(M\rho,R)$. Then $\log_2M$ applications of (Q-c) (outer radii at least $\rho/M\ge Mr\ge8r$) give $\pi(r,\rho/M)\le c_1^{-\log_2M}\pi(r,\rho)$, and $\log_2M$ applications of (Q-b) ($R\ge M^2\rho\ge8M\rho$) give $\pi(M\rho,R)\le c_1^{-\log_2M}\pi(\rho,R)$.

(Q-f) If $R\ge32r$, then $\pi(r',R')\le\pi(2r,R/2)\le c_1^{-2}\pi(r,R)$ by (Q-b) at outer radius $R$ and (Q-c) at inner radius $2r$; otherwise $\pi(r,R)\ge c_0(32)$.

(Q-g) $\Theta$ maps a dual arm across $(0;r,R)$ to a primal arm of $\Theta\omega$ across $(v;r,R)$, whose start is in $\Lam_{r+1/2}$ and whose end is outside $\Lam_{R-1/2}$. So $\pi_{00}(r,R)\le\pi(r+\frac12,R-\frac12)\le C\pi(r,R)$ by (Q-f) for $R\ge r+2$, and by (Q-a) otherwise; symmetrically for the other inequality.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:I11}]
Take $T=P$. By Lemma~\ref{lem:refloop} the conditional law on $G_\ell$ is $\phi^1_{G_\ell}$, and $A=A_{11}(\Lam_n\to V_\ell)$ is increasing and measurable on $G_\ell$ (truncate at the first visit to $V_\ell$).

\emph{Lower bound.} $\phi$ restricted to $\Lam_R$ is a mixture of measures $\phi^\zeta_{\Lam_R}\le\phi^1_{\Lam_R}$, and $\phi^1_{\Lam_R}$ restricted to $G_\ell$ is a mixture of measures $\phi^\zeta_{G_\ell}\le\phi^1_{G_\ell}$, as $G_\ell\subset\Lam_R$. So $\phi^1_{G_\ell}[A]\ge\phi[A]$. Every path from $\Lam_n$ to $\Z^2\setminus\Lam_R$ crosses $\ell$, hence visits $V_\ell$ (Section~\ref{ssec:loops}); so $A_{11}(n,R)\subset A$ and $\phi^1_{G_\ell}[A]\ge\pi(n,R)$.

\emph{Upper bound.} $A\subset A'=A_{11}(n,R/4-1)$, which is measurable on the edges of $\Lam_{R/4}$, and $G_\ell$ contains the edges of $\Lam_{R/2}$ (Lemma~\ref{lem:refloop}). By the domain Markov property, $\phi^1_{G_\ell}[A']\le\phi^1_{\Lam_{R/2}}[A']$, as $A'$ is increasing. Input~\ref{inp:rsw}(b) with $D=\Lam_{R/2}$ and $R/2$ in place of $R$ gives $\phi^1_{\Lam_{R/2}}[A']\le c_{\rm mix}^{-1}\phi^0_{\Lam_{R/2}}[A']$, and $\phi[A']$, a mixture of the $\phi^\zeta_{\Lam_{R/2}}[A']\ge c_{\rm mix}\phi^0_{\Lam_{R/2}}[A']$, is at least $c_{\rm mix}\phi^0_{\Lam_{R/2}}[A']$. So $\phi^1_{G_\ell}[A]\le c_{\rm mix}^{-2}\pi(n,R/4-1)\le C\pi(n,R)$ by (Q-f), applied three times.

For $T=D$ the law on $G_\ell$ is $\phi^0_{G_\ell}$ and $A_{00}(\Lam^*_n\to V^*_\ell)$ is decreasing; the same chain with the inequalities between boundary conditions reversed gives $c\,\pi_{00}(n,R)\le\cdot\le C\pi_{00}(n,R/4-1)$, and (Q-g) concludes. Averaging over $\ell$ gives the last statement.
\end{proof}

\section{Proofs of the plane-topology lemmas}\label{app:topology}

We use the Jordan curve theorem, the $\theta$-curve theorem (three internally disjoint arcs between two points bound three faces, each bounded by two of the arcs) and the Jordan--Schoenflies theorem \cite{thomassen-1992}, \cite[§§2.1--2.2]{mohar-thomassen-2001}, and Janiszewski's theorem \cite[§1.1]{pommerenke-1992}: if $A,B\subset S^2$ are closed, $A\cap B$ is connected, and neither separates $p$ from $q$, then $A\cup B$ does not separate $p$ from $q$.

\begin{proof}[Proof of Lemma~\ref{lem:strip}]
(i) The map $\theta\mapsto\tanh\theta$ sends $\Sigma_s$ onto $[s_1,s_2]\times(-1,1)$ inside the closed rectangle, and $\alpha$ becomes an arc joining the two vertical sides through the interior. By the $\theta$-curve theorem the open rectangle minus $\alpha$ has exactly two components, each bounded by $\alpha$ and one of the two boundary arcs between the endpoints of $\alpha$. Adding the two half-lines of each boundary line gives (i), and $\alpha$ lies in the closure of both components. (ii) $\{s_1\}\times(\theta(e_\alpha),\infty)$, where $e_\alpha$ is the left endpoint, is connected, avoids $\alpha$ and contains far-up points, so it lies in $B^+(\alpha)$; likewise $\{s_1\}\times(-\infty,\theta(e_\alpha))\subset B^-(\alpha)$. A disjoint cross-cut $\beta$ lies in one component. If $\beta\subset B^+(\alpha)$, its left endpoint is on the upper half-line, so $\theta(e_\beta)>\theta(e_\alpha)$; if $\beta\subset B^-(\alpha)$, then $\theta(e_\beta)<\theta(e_\alpha)$. The same holds on the right line. So $\lhd$ is the order of the left (or right) endpoints, which is total. (iii) $\tau$ is an isometry preserving the vertical direction, and $\theta(e_{\tau\alpha})=\theta(e_\alpha)+2\pi$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sectors}]
(a) In the compactified strip, $\tilde c_i$ is a cross-cut of the closed rectangle, and by the $\theta$-curve theorem it splits the open rectangle into $U^\pm(\tilde c_i)=B^\pm(\tilde c_i)\cap(\text{open strip})$, with $U^+(\tilde c_i)$ bounded by $\tilde c_i$ and the upper boundary arc. The closure of $U^+(\tilde c_i)$ is a closed disc (Schoenflies), and $\tilde c_{i+1}\subset B^+(\tilde c_i)$ is a cross-cut of it with both endpoints on the upper arc. By the $\theta$-curve theorem again, $U^+(\tilde c_i)\setminus\tilde c_{i+1}$ has exactly two components: $U^+(\tilde c_{i+1})$, and the interior of the Jordan curve formed by $\tilde c_{i+1}$ and the part of $\partial U^+(\tilde c_i)$ that contains $\tilde c_i$, which is $J_i$. So $\inter J_i=U^+(\tilde c_i)\setminus(\tilde c_{i+1}\cup U^+(\tilde c_{i+1}))=U^+(\tilde c_i)\cap U^-(\tilde c_{i+1})=G_i$.

(b) The lifts of all $c_j$ form a locally finite family, totally ordered by $\lhd$ (Lemma~\ref{lem:strip}). Every point of the open strip off the lifts has a highest lift below it (it lies above a down-closed set of lifts, which has a maximum because only finitely many lifts meet a bounded set), so it lies in exactly one $\tau^kG_i$. Since $J\ge2$, $\tilde c_{i+1}\lhd\tau\tilde c_i$, so the closed disc $G_i\cup J_i$ is disjoint from its translates, and $P$ is injective on it. So the $P(G_i)$ are connected, open, pairwise disjoint, and cover $A\setminus\bigcup c_j$: they are its components. $\cl S_i=P(G_i\cup J_i)$ is a closed disc with boundary $P(J_i)=c_i\cup O_i\cup c_{i+1}\cup I_i$. The order of the $I_i$ is the order of the left endpoints of the lifts (Lemma~\ref{lem:strip}(ii)).

(c) A lift $\tilde\kappa$ is a cross-cut of $\Sigma$ disjoint from all lifts of the $c_j$. Without its endpoints it is a connected subset of the open strip off the lifts, so it lies in one $\tau^kG_i$; take the lift with $k=0$. Then $\tilde c_i\lhd\tilde\kappa\lhd\tilde c_{i+1}$, and Lemma~\ref{lem:strip}(ii) puts its left endpoint strictly between those of $\tilde c_i$ and $\tilde c_{i+1}$, and the same on the right.

(d) Lift $\kappa_j$ into $G_{i(j)}$, so $\tilde c_{i(j)}\lhd\tilde\kappa_j\lhd\tilde c_{i(j)+1}$. If $i(j)<i(k)$ in one period, then $\tilde\kappa_j\lhd\tilde c_{i(j)+1}\trianglelefteq\tilde c_{i(k)}\lhd\tilde\kappa_k$ by transitivity, and $\tilde\kappa_k\lhd\tau\tilde\kappa_j$ by Lemma~\ref{lem:strip}(iii).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:mainparts}]
Fix $i$ and write $S=S_i$, $c=c_i$, $c'=c_{i+1}$, $I=I_i$, $O=O_i$. $\cl S$ is a closed disc (Lemma~\ref{lem:sectors}(b)). By (g1) the set $\bigcup\mathcal J\cap S$ consists of finitely many pairwise disjoint pieces: returns (arcs with interior in $S$ and both endpoints in $\inter I$, or both in $\inter O$) and closed curves in $S$; there is no crossing in $S$.

\emph{Sides.} Each interior point $y$ of $c$ has a neighbourhood $N$ with $N\cap S$ connected and $N\cap\bigcup\mathcal J\subset c$ ($\cl S$ is a disc with $c$ on its boundary, and the other pieces are closed and miss $y$). Along the connected set $\inter c$ these sets chain, so they lie in one component $D$ of $S\setminus\bigcup\mathcal J$. Define $D'$ in the same way from $c'$. We show $D=D'$; fix $y\in\inter c$ and $y'\in\inter c'$.

\emph{Returns.} Induction on the number of returns. Let $\varrho$ be a return, with endpoints $u,v\in\inter I$, say. By the $\theta$-curve theorem applied to $\partial S\cup\varrho$, $S\setminus\varrho$ has two components: $B$, bounded by $\varrho$ and the sub-arc $[u,v]$ of $I$, and $S'$, bounded by $\varrho$ and $\partial S\setminus(u,v)$. $\cl S'$ is a closed disc whose boundary contains $c$ and $c'$; $\cl B\cap\partial S=[u,v]$ is disjoint from $c\cup c'$, so points of $S$ close to $y$ or $y'$ lie in $S'$. Every other piece is connected and misses $\varrho$, so it lies in $B$ or in $S'$; those in $S'$ are closed curves or returns with both endpoints on $I'=(I\setminus(u,v))\cup\varrho$ or both on $O$. Since $S'\setminus\bigcup\mathcal J\subset S\setminus\bigcup\mathcal J$, it suffices to prove the claim in $S'$ with the boundary arcs $c,O,c',I'$, where there are fewer returns.

\emph{Closed curves.} Now assume there are no returns. Let $\lambda_1,\ldots,\lambda_k$ be the closed curves in $S$ that are not inside another one, and $Z_l=\lambda_l\cup\inter\lambda_l$. The $Z_l$ are pairwise disjoint closed discs contained in $S$ ($\R^2\setminus S$ is connected, unbounded and misses $\lambda_l$), and $\bigcup\mathcal J\cap S\subset\bigcup Z_l$. Let $K_0=S^2\setminus S$, a closed connected set. Take $p,p'\in S$ close to $y,y'$ and outside all $Z_l$. Neither $K_0$ nor any $Z_l$ separates $p$ from $p'$ in $S^2$ ($S$ is connected, and $S^2\setminus Z_l$ is connected), and $(K_0\cup Z_1\cup\cdots\cup Z_{l-1})\cap Z_l=\varnothing$ is connected. By Janiszewski's theorem, applied $k$ times, $K_0\cup\bigcup Z_l$ does not separate $p$ from $p'$. So $p$ and $p'$ lie in one component of $S\setminus\bigcup Z_l\subset S\setminus\bigcup\mathcal J$, and $D=D'$. Finally $S\setminus\bigcup\mathcal J$ is a union of components of $A\setminus\bigcup\mathcal J$, because the $c_j$ lie in $\bigcup\mathcal J$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:lastexit}]
Let $K_j^+$ be $K_j$ from its last point in $\cl Q_{a'}$ to its end. The lifts $\tilde K_j^+$ are cross-cuts of $[a',b]\times\R$ with the same right endpoints as $\tilde K_j$; by Lemma~\ref{lem:strip}(ii), used in $[a,b]\times\R$ and in $[a',b]\times\R$, they are ordered as the $\tilde K_j$. Next, $\tilde K_j^\flat\subset\tilde K_j^+$ are cross-cuts of $[a',b']\times\R$ with the same left endpoints as $\tilde K_j^+$; by Lemma~\ref{lem:strip}(ii), used twice again, they are ordered as the $\tilde K_j^+$. The last sentence follows from Lemma~\ref{lem:sectors}(c)--(d).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:latticearms}]
Along an axis-parallel unit edge the norm $\|\cdot\|$ is monotone. A primal edge's moving coordinate runs between consecutive integers and passes $0$ only at an endpoint. A dual edge's moving coordinate may pass $0$, but then it stays at most $\frac12$ in absolute value, which is at most the absolute value of the fixed (half-integer) coordinate, so the norm is constant there. Constant pieces of the norm therefore occur only at integer or half-integer values, never at $s$ or $s'$. This gives (i) and (ii). For (iii): interior vertices of a primal arm have norm in $[n_1+1,n_2]$, and dual ones in $[n_1+\frac12,n_2-\frac12]$; the start has norm at most $n_1$ (primal) or $n_1-\frac12$ (dual), and the end at least $n_2+1$ or $n_2+\frac12$. So only the first edge passes norm $s$ and only the last passes $s'$, each once, and the points between have norm in $(s,s')$.
\end{proof}

\paragraph{Acknowledgment and AI assistance.}
Under the author's direction, AI assistants (Anthropic's Claude) developed the arguments, drafted this paper, searched for precedents, and ran the computational checks.

\end{document}